\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{45ed712465a1a240084bd46a2aec24c09e311364bb443734bd422a5c820acc09}
\newcommand{\revB}{3835055160ebf2b5c95756adbcdb23a0044bb9ad3ceb07ccaac1a1fb9e510231}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fnrm}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\adj}[1]{#1^{\mathsf H}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\lb}{\log_2}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\Ug}[1]{\mathrm U(#1)}

\newcommand{\ent}[1]{S(#1)}
\newcommand{\shan}[1]{H(#1)}
\newcommand{\hb}[1]{h(#1)}
\newcommand{\Hb}[1]{H_2(#1)}
\newcommand{\qent}[2]{h_{#1}(#2)}
\newcommand{\fent}[2]{f_{#1}(#2)}

\newcommand{\Cf}[1]{\Omega_{#1}}
\newcommand{\glue}[2]{#1\sqcup #2}
\newcommand{\mtz}[2]{M_{#1}(#2)}
\newcommand{\rs}[2]{\rho_{#1}(#2)}
\newcommand{\avE}[1]{E(#1)}
\newcommand{\tens}[1]{{\textstyle\bigotimes}#1}
\newcommand{\perm}[1]{P_{#1}}
\newcommand{\choi}[1]{\Gamma(#1)}
\newcommand{\dsum}[2]{#1\sqcup #2}
\newcommand{\eU}[1]{e(#1)}
\newcommand{\psr}[1]{\psi_{#1}}
\newcommand{\eperm}[1]{\Pi_{#1}}
\newcommand{\bv}[1]{e_{#1}}
\newcommand{\lone}[1]{\lVert #1\rVert_1}
\newcommand{\Bopb}{\mathcal B_{\mathrm{opb}}}
\newcommand{\Bad}{\mathcal B_{\mathrm{ad}}}
\newcommand{\Bloc}{\mathcal B_{\mathrm{loc}}}
\newcommand{\Cq}{1.29\cdot10^{8}}
\newcommand{\Cr}{4.27\cdot10^{11}}
\newcommand{\revP}{main}

\newcommand{\slice}[2]{#1(#2,\cdot)}
\newcommand{\postv}[3]{#1^{#2}_{#3}}
\newcommand{\prob}[3]{p^{#2}_{#3}(#1)}
\newcommand{\nv}[1]{\widehat{#1}}

\newcommand{\ovl}[2]{O_{#1#2}}
\newcommand{\relent}[2]{D(#1\,\Vert\,#2)}
\newcommand{\aff}[2]{F(#1,#2)}
\newcommand{\dH}[2]{d_{\mathrm H}(#1,#2)}

\newcommand{\SR}[3]{\operatorname{SR}_{#1}(#2)\le #3}
\DeclareMathOperator{\pcf}{pc}
\newcommand{\pc}[2]{\pcf(#1,#2)}

\newcommand{\PX}{\mathsf X}
\newcommand{\PZ}{\mathsf Z}
\newcommand{\jwf}[2]{J_{#1,#2}}
\newcommand{\jw}[1]{\gamma_{#1}}
\newcommand{\rv}[1]{\varepsilon(#1)}
\newcommand{\rw}[1]{w_{\pm}(#1)}
\newcommand{\sgm}[1]{\mathcal E(#1)}
\newcommand{\amp}[1]{a(#1)}
\newcommand{\msq}[1]{m(#1)}
\newcommand{\blkop}[1]{B(#1)}
\newcommand{\blkU}[1]{U(#1)}
\newcommand{\qe}{\vartheta}
\DeclareMathOperator{\ctrl}{ctrl}
\DeclareMathOperator{\tgt}{tgt}
\newcommand{\DU}{\mathbf U}
\newcommand{\DW}{\mathbf W}
\newcommand{\DY}{\mathbf Y}
\newcommand{\bw}[2]{\beta_{#1}(#2)}
\newcommand{\dev}[1]{\Delta(#1)}
\newcommand{\dfc}[1]{\delta(#1)}
\newcommand{\Mtwo}{M_2}
\newcommand{\Mfour}{M_4}
\newcommand{\Ex}[2]{\mathbb E_{#1}[#2]}
\newcommand{\gm}[2]{g_{#1}(#2)}

\title{Mean cut entropy, approximate tensor rank, and the cost of product-unitary decompositions}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Mean cut entropy and product-unitary decompositions}

\hypersetup{
  pdftitle={Mean cut entropy, approximate tensor rank, and the cost of product-unitary decompositions},
  pdfauthor={Yifeng Li},
  pdfsubject={We relate the mean cut entropy of a pure state, the mean of the von Neumann entropies of its reduced states over all 2\textasciicircum n sets of sites, to its approximation by sums of product vectors. For a fixed bound on the site dimensions, sublinear mean cut entropy is equivalent to approximation with vanishing error by sums of 2\textasciicircum o(n) product vectors. For a unit vector psi on n sites of dimensions at most d>=2 with mean cut entropy E in bits there is an orthonormal product basis, in which the basis of each site depends only on the outcomes at the earlier sites, with measurement entropy at most 500(1+(1+4 ln d)/ln 2) E log2(2+n/E). The antisymmetric state on r\textasciicircum 2 qubits laid out by permutation matrices has every cut entropy at most log2 binom(2r,r) and measurement entropy at least log2 r! in every orthonormal product basis, so that for no constant c does every state have measurement entropy at most cE in some orthonormal product basis, even among the states with 500E/n<=1/2. For every n an (n+1)-qubit state with every cut entropy at most one bit has measurement entropy 1 in an adaptive orthonormal product basis and at least n/2 in every product of fixed local orthonormal bases. For a unitary U on n qudits of dimension q>=2, let e(U) be the mean over sets of inputs of the least entropy of a reduced Choi state over sets of outputs. One permutation pairing inputs with outputs makes the entropy across every paired cut at most 312 e(U). One permutation of tensor factors, chosen before the tolerance, permits for every epsilon in (0,1) an approximation of U within normalised distance epsilon, the Frobenius norm divided by q\textasciicircum(n/2), by a linear combination of M products of one-site unitaries with coefficients c of equal modulus and cost log2(1+M+||c||\_1)<=1.29*10\textasciicircum 8 q log2 q (1+Lambda/epsilon\textasciicircum 2+log2(1/epsilon)), where Lambda=e(U) log2(2+n/e(U)). For every r>=2\textasciicircum 40 there is a unitary U on r\textasciicircum 10(r\textasciicircum 2+1) qubits with r/2\textasciicircum 40<=e(U)<=32r for which every approximation within normalised distance 1/3, even with its own permutation of the qubits in each term, has cost at least (r log2 r)/32, while some approximation with one permutation has cost at most 4.27*10\textasciicircum 11 r log2 r. The results are formalised in Lean 4.},
  pdfkeywords={mean cut entropy, orthonormal product basis, measurement entropy, approximate tensor rank, operator entanglement, Choi state, linear combination of unitaries, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We relate the mean cut entropy of a pure state, the mean of the von Neumann entropies of its reduced
states over all $2^n$ sets of sites, to its approximation by sums of product vectors. For a fixed
bound on the site dimensions, sublinear mean cut entropy is equivalent to approximation with
vanishing error by sums of $2^{o(n)}$ product vectors. For a unit vector
$\psi$ on $n$ sites of dimensions at most $d\ge2$ with mean cut entropy $E$ in bits there is an
orthonormal product basis, in which the basis of each site depends only on the outcomes at the
earlier sites, with measurement entropy at most $500(1+(1+4\ln d)/\ln2)\,E\lb(2+n/E)$. The antisymmetric state on $r^2$
qubits laid out by permutation matrices has every cut entropy at most $\lb\binom{2r}r$ and
measurement entropy at least $\lb r!$ in every orthonormal product basis, so that for no constant $c$
does every state have measurement entropy at most $cE$ in some orthonormal product basis, even among
the states with $500E/n\le1/2$. For every $n$ an $(n+1)$-qubit state with every cut entropy at most
one bit has measurement entropy $1$ in an adaptive orthonormal product basis and at least $n/2$ in
every product of fixed local orthonormal bases.

For a unitary $U$ on $n$ qudits of dimension $q\ge2$, let $e(U)$ be the mean over sets of inputs of
the least entropy of a reduced Choi state over sets of outputs. One permutation pairing inputs with
outputs makes the entropy across every paired cut at most $312\,e(U)$. One permutation of tensor
factors, chosen before the tolerance, permits for every $\varepsilon\in(0,1)$ an approximation of $U$
within normalised distance $\varepsilon$, the Frobenius norm divided by $q^{n/2}$, by a linear
combination of $M$ products of one-site unitaries with coefficients $c$ of equal modulus and cost
$\lb(1+M+\lVert c\rVert_1)\le\Cq\,q\lb q\,(1+\Lambda/\varepsilon^2+\lb(1/\varepsilon))$, where
$\Lambda=e(U)\lb(2+n/e(U))$. For every $r\ge2^{40}$ there is a unitary $U$ on $r^{10}(r^2+1)$ qubits
with $r/2^{40}\le e(U)\le32r$ for which every approximation within normalised distance $1/3$, even
with its own permutation of the qubits in each term, has cost at least $(r\lb r)/32$, while some
approximation with one permutation has cost at most $\Cr\,r\lb r$. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Entanglement averaged over all cuts}\label{sec:intro-context}

Let $\psi$ be a unit vector in $\C^{D_0}\otimes\dots\otimes\C^{D_{n-1}}$, written as a function on the
configurations $\Omega=\prod_{i\in\nset n}\nset{D_i}$ (\cref{sec:defs}). For every set $A$ of sites the
von Neumann entropy $\ent{\rs A\psi}$ in bits of the reduced state measures the entanglement of $\psi$
across the cut between $A$ and its complement. This paper studies the mean cut entropy
\[
\avE\psi=\frac1{2^n}\sum_{A\subseteq\nset n}\ent{\rs A\psi},
\]
the mean over a set $A$ drawn uniformly from all $2^n$ subsets, for the fixed state $\psi$. Yu, Hu and
Zhang define a combinatorial entropy of fully entangled pure states from the entropies of their
reduced states \cite[Definition~1, eq.~(3), p.~1]{YuHuZhang2007}. Liu, Knörzer, Wang and Tura define the generalized
concentratable entanglement $C^{(K)}(s)$ of an $n$-qubit pure state as the mean over the subsets of $s$
of the Tsallis entropies of order $K$ of the reduced states, and note that as $K\to1$ it becomes the
mean of the von Neumann entropies \cite[Definition~1, eqs.~(1)--(2), pp.~1--2]{LiuKnorzerWangTura2025}. Hastings proves an area law for
the entanglement entropy in gapped one-dimensional quantum systems \cite[abstract]{Hastings2007}: it
bounds the entropies of blocks of consecutive sites in the fixed order of the chain, while the mean cut
entropy averages over all $2^n$ subsets of the sites. At most $n(n+1)/2+1$ of these subsets are blocks
$\{i\in\nset n:a\le i<b\}$ with $a,b\in\nset{n+1}$, and the share of the other subsets among all $2^n$
tends to $1$ as $n\to\infty$.

We compare $\avE\psi$ with two measures of product-decomposition complexity: the least measurement
entropy in a product basis, and the approximate tensor rank at a specified accuracy, the least number
of product vectors whose sum approximates $\psi$ to that accuracy. A product vector is
$\tens w=w_0\otimes\dots\otimes w_{n-1}$ for a family $w$ of vectors $w_i$ on $\nset{D_i}$. For an
orthonormal product basis $u=(u(x))_{x\in\Omega}$, a family of such families whose products
$\tens{u(x)}$ are orthonormal, we write
\[
H_u(\psi)=\shan{x\mapsto\abs{\ip{\tens{u(x)}}\psi}^2}
\]
for the measurement entropy of $\psi$ in $u$, the Shannon entropy in bits of the squared absolute
values of its coordinates. Three classes of bases are compared. $\Bopb$ is the set of all orthonormal
product bases, and $\Bad\subseteq\Bopb$ the set of adaptive ones, in which the vector $u(x)_i$ at site
$i$ depends only on $x_0,\dots,x_i$ and, for fixed $x_0,\dots,x_{i-1}$, the vectors $u(x)_i$ form an
orthonormal basis of site $i$. $\Bloc$ is the set of bases $u(x)_i=b_i(x_i)$ formed from one orthonormal
basis $b_i$ of each site $i$. Bennett et al.\ exhibit orthogonal product vectors on two
three-dimensional sites that local operations and classical communication cannot reliably distinguish
\cite[abstract, p.~1]{BennettEtAl1999}. Bravyi defines, for $\Psi\in(\C^d)^{\otimes n}$, the quantity
$S[\Psi]$ as the infimum of this measurement entropy over the bases $B_1\otimes\dots\otimes B_n$ formed
from one orthonormal basis $B_i$ of $\C^d$ for each party \cite[eq.~(2), p.~1]{Bravyi2003}, that is,
over the bases in $\Bloc$; for two parties he proves that this infimum equals the von Neumann entropy of
the reduced state \cite[Section~II, eq.~(6), p.~2]{Bravyi2003}, and for $n$ parties that it is at least
the entropy of the reduced state of every group of parties \cite[Section~III, eq.~(8), p.~3]{Bravyi2003}.
Chernyavskiy defines the same minimum over local unitaries \cite[eq.~(2), p.~3]{Chernyavskiy2009} and
shows that for bipartite states it equals the entropy of the reduced state
\cite[Theorem~II.7, p.~5]{Chernyavskiy2009}. Jiang, Chen and Ye define a quantity $\mathrm{EMB}(\psi)$
as the least Shannon entropy of the outcome distribution of local orthogonal measurements made one party
after another, the basis of party $j$ being chosen after the outcomes of parties $1,\dots,j-1$ are
known; the minimum is also taken over the orders of the parties
\cite[Definition~1, eq.~(7) and the paragraph after it, p.~2]{JiangChenYe2011}. They show that
$\mathrm{EMB}$ is an upper bound of the logarithmic geometric measure $-\lb\max_v\abs{\ip v\psi}^2$, $v$
ranging over unit product vectors, as they use it \cite[Section~3.2 and eq.~(10), p.~3]{JiangChenYe2011}. Wei and Goldbart
define the maximal overlap $\Lambda_{\max}$ \cite[eq.~(7), p.~2]{WeiGoldbart2003} and take
$1-\Lambda_{\max}^2$ as their measure \cite[p.~2]{WeiGoldbart2003}; Vedral and Plenio define a measure
of entanglement as the least distance $D(\rho\,\Vert\,\sigma)$ to a disentangled state $\sigma$
\cite[eq.~(7), p.~8]{VedralPlenio1998} and, for $D$ the quantum relative entropy, call it the relative
entropy of entanglement \cite[pp.~11--12]{VedralPlenio1998}. Eisert and Briegel define the Schmidt
measure of $\psi$ as $\lb R$, where $R$ is the tensor rank of $\psi$, the least number of product vectors
whose sum is $\psi$ \cite[eq.~(1) and the sentence after it, p.~1]{EisertBriegel2001}. Averages over all
$2^n$ subsets of the sites also occur in the product test: Harrow and Montanaro show that its acceptance
probability on $\rho$ is the average of the purities $\tr\rho_S^2$ over all subsets $S\subseteq\nset n$
\cite[Lemma~2, p.~7]{HarrowMontanaro2013}.

The adaptive bases can be much better than the bases in $\Bloc$. By
\cref{thm:fixed-bases}, for every $n\in\N$ the unit vector
$\varphi_n=(\bv0\otimes\bv0^{\otimes n}+\bv1\otimes h_0^{\otimes n})/\sqrt2$ on $n+1$ qubits, where
$h_0=(\bv0+\bv1)/\sqrt2$, has $\ent{\rs A{\varphi_n}}\le1$ for every set $A$ of sites, hence
$\avE{\varphi_n}\le1$, measurement entropy $1$ in a basis in $\Bad$ and measurement entropy at least
$n/2$ in every basis in $\Bloc$.
Rossetti, Mancini, Winter and Schindler compare the observational entropies of a state for classes of
local measurements, among them local projective measurements
\cite[eq.~(39), p.~10]{RossettiManciniWinterSchindler2026}, and ask whether pure states of several
parties can separate these classes \cite[Section~XI, p.~23]{RossettiManciniWinterSchindler2026}; for
$\varphi_1$ they report the value of its gap for local projective measurements, about $0.601$ bits,
given by their result for bipartite pure states \cite[Theorem~20, p.~11, and the example after
Propositions~30 and~31, p.~21]{RossettiManciniWinterSchindler2026}. The equal mixture
$\rho_*=\frac12\bigl(\bv0\adj{\bv0}\otimes\bv0\adj{\bv0}+\bv1\adj{\bv1}\otimes h_0\adj{h_0}\bigr)$ is
diagonal in the conditional product basis and in no product of fixed local bases
\cite[Proposition~8 and the example after Definition~9, p.~3]{GroismanKenigsbergMor2007}, its least
entropy increase under dephasing in a product of local bases is $1/2$
\cite[Lemma~2, p.~6, and eq.~(14), p.~7]{GharibianEtAl2011Quantumness}, and so is its gap for local
projective measurements \cite[Propositions~30 and~31 and the example after them,
p.~21]{RossettiManciniWinterSchindler2026}. \Cref{sec:fixed-bases} compares the two kinds of local
bases for $\varphi_n$.

For a unitary $U$ on $n$ qudits of dimension $q$ the same questions are asked of its Choi vector
$\choi U$, a unit vector on the $n$ inputs and the $n$ outputs (\cref{sec:defs}). After pairing inputs
with outputs, product vectors on the $n$ paired sites correspond to products
$\tens V=V_0\otimes\dots\otimes V_{n-1}$ of one-site operators. For matrices $A,B$ on $\nset q^n$ we call
$\fnrm{A-B}/\sqrt{q^n}$ their normalised distance; it equals $\nrm{\choi A-\choi B}$ (\cref{lem:choi}(a)).
For a set $A$ of qudits, the entropy $\ent{\rs{\dsum AA}{\choi U}}$ of the reduced Choi state on the
inputs and outputs in $A$ is the operator entanglement entropy of $U$ across the cut $A\mid A^c$. This is
the operator entanglement of $U$ of Zanardi \cite[p.~1]{Zanardi2001} measured by the von Neumann entropy,
whereas his measure is the linear entropy $1-\tr\rho_U^2$ of the reduced state of the operator vector
\cite[eq.~(5), p.~2]{Zanardi2001}; it is the Schmidt strength of $U$ for the bipartition $A\mid A^c$
\cite[eq.~(2.14), p.~4]{NielsenEtAl2003}. Harrow and Montanaro apply the product test to two copies of
the Choi vector and show that it accepts with probability $1-\Theta(\varepsilon)$, where $1-\varepsilon$
is the largest squared normalised overlap of $U$ with a product of one-site unitaries
\cite[Theorem~19, p.~24]{HarrowMontanaro2013}; the sites are fixed there. We write
\[
\eU U=\frac1{2^n}\sum_{I\subseteq\nset n}\min_{J\subseteq\nset n}\ent{\rs{\dsum IJ}{\choi U}}
\]
for the average over the sets $I$ of inputs of the least entropy of the reduced Choi state on the
inputs in $I$ and the outputs in some set $J$, the average least Choi entropy of $U$; the set $J$ may
differ from $I$ and even have another size. We write $\perm\pi$ for the permutation operator of
$\pi\in\Sym(\nset n)$ (\cref{sec:defs}). For a linear combination $\sum_{a\in\nset M}c_aW_a$ of $M$
unitaries we call $\lone c=\sum_a\abs{c_a}$ its coefficient $\ell_1$ norm and $\lb(1+M+\lone c)$ its
cost. Wang, Roy, Maskey and Ramachandran call the square of the coefficient $\ell_1$ norm the sampling
overhead \cite[p.~1]{WangRoyMaskeyRamachandran2026}. For decompositions of a state into stabilizer
states the least value of $\lone c^2$ is the stabilizer extent
\cite[Definition~3, p.~5]{BravyiBrowneCalpinCampbellGossetHoward2019}, and for a unitary on two parties
written as a real combination of products $V_i\otimes W_i$ of unitaries Harrow and Lowe minimise
$2\lone c^2-\nrm c_2^2$, the product extent
\cite[Section~3.1, eq.~(17), p.~11, and Definition~3.3, p.~12]{HarrowLowe2025}.

\subsection{Main results}\label{sec:intro-results}

\Cref{thm:basis} bounds the least measurement entropy over adaptive orthonormal product bases by the
mean cut entropy.

\begin{theorem}\label{thm:basis}
Let $d,n\in\N$ with $d\ge2$, let $D\colon\nset n\to\N$ satisfy $1\le D_i\le d$ for all $i$, and let
$\psi$ be a vector on the sites $\nset n$ with site dimensions $D$ and $\ip\psi\psi=1$. Put
\[
\alpha=\min\Bigl(1-\frac1d,\ \frac{500\,\avE\psi}n\Bigr),
\]
with $500\,\avE\psi/n=0$ when $n=0$. Then there is $u\in\Bad$ with
$H_u(\psi)\le n\bigl(\Hb\alpha+\alpha\lb(d-1)\bigr)$.
\end{theorem}

Here $\Hb\alpha$ is the binary entropy of $\alpha$ in bits, and the bound holds in particular for a basis
in $\Bopb$. Every orthonormal product basis $u$ satisfies $H_u(\psi)\le n\lb d$, and if
$500\,\avE\psi/n\ge1-1/d$, the bound of \cref{thm:basis} equals $n\lb d$, so the theorem is trivially
true in that range.
The sites need not be numbered: for a finite set $\iota$ with $\card\iota\ge1$ and a vector $\psi$ on the
sites $\iota$ with all site dimensions $d$ and $\ip\psi\psi=1$, there is $u\in\Bopb$ on the sites
$\iota$ with
$H_u(\psi)\le\card\iota\bigl(\Hb\alpha+\alpha\lb(d-1)\bigr)$, where
$\alpha=\min(1-1/d,\,500\,\avE\psi/\card\iota)$.
Under the hypotheses of \cref{thm:basis} there is also $u\in\Bad$ with
$H_u(\psi)\le500\bigl(1+(1+4\ln d)/\ln2\bigr)\avE\psi\lb\bigl(2+n/\avE\psi\bigr)$, the right-hand side
being $0$ when $\avE\psi=0$.
If $\avE\psi\ge n/2000$, this right-hand side is at least $n\lb d$ and bounds $H_u(\psi)$ for every
orthonormal product basis $u$, so the bound is trivially true in that range.
The basis of \cref{thm:basis} belongs to the adaptive measurement class of Jiang, Chen and Ye
\cite[Definition~1, eq.~(7), p.~2]{JiangChenYe2011}, for the order $0,1,\dots,n-1$ of the sites, so the
infimum of $H_u(\psi)$ over $u\in\Bad$, their $\mathrm{EMB}(\psi)$ with this order of the parties fixed,
is at most $n\bigl(\Hb\alpha+\alpha\lb(d-1)\bigr)$.

\Cref{thm:sublinear} characterises sublinear mean cut entropy by approximation with few product
vectors, and gives the two bounds at fixed $n$ from which the characterisation follows.

\begin{theorem}\label{thm:sublinear}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $d\ge2$. For every $n\in\N$ let $D_n\colon\nset n\to\N$ satisfy $1\le D_n(i)\le d$ for all
  $i$, and let $\psi_n$ be a vector on the sites $\nset n$ with site dimensions $D_n$ and
  $\ip{\psi_n}{\psi_n}=1$. Then $\avE{\psi_n}/n\to0$ as $n\to\infty$ if and only if there are
  $K_n\in\N$ and families $u_{n,k}=(u_{n,k,i})_{i\in\nset n}$ of vectors $u_{n,k,i}$ on
  $\nset{D_n(i)}$ ($n\in\N$, $k\in\nset{K_n}$) such that
  \[
  \Bigl\lVert\psi_n-\sum_{k\in\nset{K_n}}\tens{u_{n,k}}\Bigr\rVert\to0\qquad\text{and}\qquad
  \frac{\lb K_n}n\to0.
  \]
\item Let $d\ge2$ and $n\in\N$ with $n\ge1$, let $D\colon\nset n\to\N$ satisfy $1\le D_i\le d$ for all
  $i$, let $\psi$ be a vector on the sites $\nset n$ with site dimensions $D$ and $\ip\psi\psi=1$, and
  let $t\in\R$ with $t>0$. Put $\alpha=\min(1-1/d,\,500\,\avE\psi/n)$. Then there are $K\in\N$ and
  families $w_0,\dots,w_{K-1}$ of vectors $w_{k,i}$ on $\nset{D_i}$ with $K\le2^t$ and
  \[
  \Bigl\lVert\psi-\sum_{k\in\nset K}\tens{w_k}\Bigr\rVert^2\le\frac{n\bigl(\Hb\alpha+\alpha\lb(d-1)\bigr)}t.
  \]
\item Let $n,K\in\N$, let $D\colon\nset n\to\N$ satisfy $1\le D_i\le d$ for all $i$, let $\psi$ be a
  vector on the sites $\nset n$ with site dimensions $D$ and $\ip\psi\psi=1$, let $u_0,\dots,u_{K-1}$
  be families of vectors $u_{k,i}$ on $\nset{D_i}$, and put
  $\varepsilon=\nrm{\psi-\sum_{k\in\nset K}\tens{u_k}}$. Then
  $\ent{\rs A\psi}\le1+\lb K+\varepsilon^2\min(\card A,n-\card A)\lb d$ for every $A\subseteq\nset n$, and
  \[
  \avE\psi\le1+\lb K+\varepsilon^2\lb d\cdot\frac1{2^n}\sum_{A\subseteq\nset n}\min(\card A,n-\card A).
  \]
\end{enumerate}
\end{theorem}

The product vectors are not normalised, $K=0$ and $K_n=0$ are allowed, and the quotients by $n$ are
$0$ at $n=0$ by the convention $x/0=0$. Part (b) is trivially true when its right-hand side is at least
$1$, since $K=0$ gives the squared error $\ip\psi\psi=1$. Every $\psi$ as in (c) has
$\ent{\rs A\psi}\le\min(\card A,n-\card A)\lb d$ for every $A\subseteq\nset n$ and
$\avE\psi\le\lb d\cdot2^{-n}\sum_A\min(\card A,n-\card A)$; when $\varepsilon\ge1$ these right-hand sides
are at most those of the two bounds of (c), so both bounds of (c) are trivially true in that range.
\Cref{thm:sublinear} concerns the approximate tensor rank at an accuracy that tends to $0$.
Florido-Llinàs, Alhambra, Trivedi, Schuch, Pérez-García and Cirac call a state an MPS under
permutations if across every bipartition it is close to a state of bounded Schmidt rank
\cite[Definition~1, p.~3]{FloridoLlinasEtAl2025}, and ask whether some family of such states has
border rank increasing with the system size \cite[Section~IX, p.~9]{FloridoLlinasEtAl2025}. For exact
bounded Schmidt rank \cref{thm:basis,thm:sublinear} give the following. Let $n,d,\chi\in\N$ with $n\ge1$
and $d\ge2$, let $D$ and $\psi$ be as in \cref{thm:sublinear}(b), and assume $\rank\rs A\psi\le\chi$ for
every $A\subseteq\nset n$. Then $\avE\psi\le\lb\chi$, and for every $t\in\R$ with $t>0$ there are
$K\in\N$ with $K\le2^t$ and families $w_0,\dots,w_{K-1}$ of vectors $w_{k,i}$ on $\nset{D_i}$ with
$\nrm{\psi-\sum_{k\in\nset K}\tens{w_k}}^2\le n\bigl(\Hb\beta+\beta\lb(d-1)\bigr)/t$, where
$\beta=\min(1-1/d,\,500\lb\chi/n)$.

\Cref{thm:antisym} concerns a family which shows, even for qubits, that the measurement entropy is not
bounded by a constant multiple of the mean cut entropy. For a permutation $\sigma$ of $\nset r$ let
$\eperm\sigma\colon\nset r\times\nset r\to\nset2$ be its permutation matrix read as a configuration,
$\eperm\sigma(i,j)=\ind{\sigma(i)=j}$, and for a configuration $x$ let $\bv x$ be the standard basis
vector with $\bv x(y)=\ind{x=y}$. The state $\psr r$ of \cref{def:antisym-state} is the antisymmetric
state on $r$ sites of dimension $r$, laid out on the $r^2$ qubits $\nset r\times\nset r$ by permutation
matrices: $\psr r=(r!)^{-1/2}\sum_{\sigma}\sgn\sigma\,\bv{\eperm\sigma}$.

\begin{theorem}\label{thm:antisym}
Consider, for $r\in\N$, the site set $\nset r\times\nset r$ with all site dimensions $2$.
\begin{enumerate}[label=(\alph*)]
\item Let $r\ge1$. Then:
  \begin{enumerate}[label=(\roman*)]
  \item $\ip{\psr r}{\psr r}=1$;
  \item $\ent{\rs A{\psr r}}\le\lb\min\bigl(r!,\binom{2r}r\bigr)$ for every $A\subseteq\nset r\times\nset r$;
  \item $\abs{\ip{\tens u}{\psr r}}^2\le1/r!$ for every family $u=(u_p)_{p\in\nset r\times\nset r}$ of
    vectors $u_p$ on $\nset2$ with $\prod_{p}\sum_{k\in\nset2}\abs{u_p(k)}^2=1$;
  \item $\lb r!\le H_u(\psr r)$ for every orthonormal product basis $u$ on the sites
    $\nset r\times\nset r$;
  \item $H_u(\psr r)=\lb r!$ for some orthonormal product basis $u$ on these sites.
  \end{enumerate}
\item For every $r\in\N$, $\avE{\psr r}\le\lb\binom{2r}r$ and $\lb\binom{2r}r\le2r$.
\item For every $c\in\R$ there is $r\in\N$ with $r\ge1$ such that
  $c\,\bigl(\avE{\psr r}+1\bigr)<H_u(\psr r)$ for every orthonormal product basis $u$ on the sites
  $\nset r\times\nset r$.
\end{enumerate}
\end{theorem}

For $r\le3$ every unit vector $\psi$ on $r^2$ qubits has $\ent{\rs A\psi}\le\lb\binom{2r}r$ for every
$A$, and for $r=1$ every unit vector on one qubit satisfies (a)(ii), (a)(iii) and (a)(iv).
\Cref{sec:antisym} proves (a)(i) to (a)(iv); the other parts follow from them.

\begin{proof}[Proof of \cref{thm:antisym}(a)(v), (b) and (c)]
(a)(v) Let $u(x)_p$ be the standard basis vector with entry $1$ at $x_p$. Then $\tens{u(x)}=\bv x$, so
$u$ is an orthonormal product basis and $\ip{\tens{u(x)}}{\psr r}=\psr r(x)$. Here
$\psr r(x)=\pm(r!)^{-1/2}$ if $x=\eperm\sigma$ for some $\sigma$, distinct $\sigma$ giving distinct
configurations $\eperm\sigma$, and $\psr r(x)=0$ otherwise. So exactly $r!$ squared coordinates are
nonzero, each equal to $1/r!$, and $H_u(\psr r)=r!\,\eta(1/r!)/\ln2=\lb r!$.

(b) By \cref{lem:antisym-rank}(e), $\ent{\rs A{\psr r}}\le\lb\min\bigl(r!,\binom{2r}r\bigr)\le\lb\binom{2r}r$ for every $A$, and an average of
numbers that are at most $b$ is at most $b$. Since $1\le\binom{2r}r\le2^{2r}$ and $\lb$ is increasing on
$(0,\infty)$, $\lb\binom{2r}r\le2r$.

(c) We use $r\ln r-r\ln3\le\ln r!$ for $r\ge1$, which follows from $r^r\le3^r\,r!$; the latter holds
because $r^r/r!\le e^r$ (one term of the series of $e^r$) and $e<3$. Let $N\in\N$ with $N>3\abs c$ and
$r=3\cdot2^N$. With $\ln r=\ln3+N\ln2$ this bound gives $rN\le\lb r!$. Let $E=\avE{\psr r}$. Every entropy
in the mean is nonnegative, so $E\ge0$, and $E\le2r$ by (b), so $E+1\le3r$. For every orthonormal product
basis $u$, by (a)(iv),
\[
c\,(E+1)\le\abs c\,(E+1)\le3\abs c\,r<Nr\le\lb r!\le H_u(\psr r);
\]
$N=\lceil3\abs c\rceil+1$ proves (c). With $N=\lceil3\abs c\rceil+11$ instead, $r\ge2000$, so
$500E/r^2\le1000/r\le1/2$ and, as above, $c\,E\le2\abs c\,r<Nr\le H_u(\psr r)$ for every $u$; moreover
$E>0$, since $E=0$ would give, by \cref{thm:basis} transported to the sites $\nset r\times\nset r$ along a
bijection with $\nset{r^2}$, as after that theorem, a basis $u$ with $H_u(\psr r)\le0<\lb r!$, against
(a)(iv). So for every $c\in\R$ there is $r\ge2000$ such that, on the sites $\nset r\times\nset r$ with all
site dimensions $2$, $500\,\avE{\psr r}/r^2\le1/2$, $\avE{\psr r}>0$ and $c\,\avE{\psr r}<H_u(\psr r)$ for
every orthonormal product basis $u$: in the bound after \cref{thm:basis}, the factor
$\lb(2+n/\avE\psi)$ cannot be replaced by a constant.
\end{proof}

For the state $(n!)^{-1/2}\sum_\sigma\sgn\sigma\,\lvert\sigma(1),\dots,\sigma(n)\rangle$ on $n$ sites of
dimension $n$, Bravyi proves that its squared overlap with every unit product vector is at most $1/n!$
\cite[Section~IV, eq.~(11), p.~3]{Bravyi2003}, notes that this remains valid when the factors of the
product vector are taken from a space $\C^D$ containing $\C^n$ \cite[Section~VII, p.~6]{Bravyi2003},
and proves that the least measurement entropy over products of one orthonormal basis per site is
$\lb n!$ \cite[Section~IV, eq.~(10), p.~3]{Bravyi2003}; for a binary encoding of the state on $2^p$ sites
into $p\,2^p$ qubits he proves the measurement entropy $\lb((2^p)!)$ over products of one orthonormal
basis per qubit \cite[Section~V, eq.~(13), pp.~3--4]{Bravyi2003}. In \cref{thm:antisym} the state is
written on $r^2$ qubits, each row of qubits being one site of dimension $2^r$ that contains $\C^r$
through the vectors with a single entry $1$; parts (a)(iii) and (a)(iv) are Bravyi's overlap bound for
this encoding and its consequence for the measurement entropy, which holds over all orthonormal
product bases because every squared coefficient is at most $1/r!$, and we credit both to him. Hayashi,
Markham, Murao, Owari and Virmani prove that for antisymmetric basis states of $n\le d$ qudits the
logarithmic geometric measure, the relative entropy of entanglement and the logarithmic global
robustness all equal $\lb n!$ \cite[Corollary~2, eq.~(49), p.~10]{HayashiEtAl2008}. Bhargava and Tengse
bound the rank of the coefficient matrix of a polynomial across any partition of its variables by the
dimension of its space of partial derivatives \cite[Definition~2.5 and Observation~2.7, p.~10:6]{BhargavaTengse2024},
and give that dimension for the $r\times r$ symbolic determinant as $\binom{2r}r$
\cite[Section~4, p.~10:11]{BhargavaTengse2024}. The rank bound behind (a)(ii), applied with Bravyi's overlap bound,
gives the separation (c) against \cref{thm:basis}.

The layout by permutation matrices is due to Lê, Cai, Wu and Scarani: they define the $m^2$-qubit
determinant state as the sum over all bit strings $x$ of $\det(\{x\})\,\lvert x\rangle$, where $\{x\}$ is
the $m\times m$ matrix with entries in $\{0,1\}$ given by $x$ \cite[eq.~(7), p.~3]{LeCaiWuScarani2013},
and write it as a signed sum over permutations $\sigma$ of products in which the qubits at the positions
$(i,\sigma(i))$ are in the state $\lvert1\rangle$ and all other qubits in the state $\lvert+\rangle$
\cite[eq.~(15), p.~4]{LeCaiWuScarani2013}; they assert that this expansion is minimal
\cite[p.~4]{LeCaiWuScarani2013}. With $\lvert+\rangle$ normalised to $a=(\bv0+\bv1)/\sqrt2$ and $T$ the
$2\times2$ matrix with the columns $T\bv0=a$ and $T\bv1=\bv1$, this signed sum is
$\sqrt{r!}\,(T\otimes\dots\otimes T)\psr r$, and their determinant state
$\sum_x\det(\{x\})\,\bv x$ is $(\sqrt2)^{r^2-r}\sqrt{r!}\,(T\otimes\dots\otimes T)\psr r$.

For unitaries the first step is one pairing of inputs with outputs that serves all cuts at once.

\begin{theorem}\label{cor:relabelling-choi}
Let $n\in\N$, $q\ge2$ and $U\in\Ug{\nset q^n}$. There is $\sigma\in\Sym(\nset n)$ such that for every
$K\subseteq\nset n$
\[
\ent{\rs{\dsum K{\sigma(K)}}{\choi U}}\le312\cdot\frac{1}{2^n}\sum_{I\subseteq\nset n}
\min_{J\subseteq\nset n}\ent{\rs{\dsum IJ}{\choi U}}=312\,\eU U.
\]
\end{theorem}
Every $K\subseteq\nset n$ and every $\sigma\in\Sym(\nset n)$ have $\ent{\rs{\dsum K{\sigma(K)}}{\choi U}}\le2\card K\lb q\le2n\lb q$, so if $\eU U\ge n\lb q/156$, the bound holds for every $\sigma\in\Sym(\nset n)$ and is trivially true in that range.

\Cref{thm:coefficient-cost} bounds the cost of an approximation at a prescribed accuracy by an entropy
scale, and \cref{thm:unitary} is the analogue of \cref{thm:sublinear}. In both, the inputs and outputs
are paired by one permutation of tensor factors, applied in front of the whole combination; in
\cref{thm:coefficient-cost} it is chosen before the accuracy.

\begin{theorem}\label{thm:coefficient-cost}
Let $q,n\in\N$ with $q\ge2$, let $U\in\Ug{\nset q^n}$, and put
$\Lambda=\eU U\lb\bigl(2+n/\eU U\bigr)$, where $\Lambda=0$ if $\eU U=0$. There is a permutation
$\pi\in\Sym(\nset n)$ such that for every real $\varepsilon$ with $0<\varepsilon<1$ there are
$M\in\N$, $c\colon\nset M\to\C$ with $\abs{c_a}=\abs{c_b}$ for all $a,b\in\nset M$, and unitaries
$V_{a,i}\in\Ug{\nset q}$ ($a\in\nset M$, $i\in\nset n$) with
\[
\frac{\fnrm{U-\perm\pi\sum_{a\in\nset M}c_a\tens{V_a}}}{\sqrt{q^n}}\le\varepsilon
\qquad\text{and}\qquad
\lb\Bigl(1+M+\sum_{a\in\nset M}\abs{c_a}\Bigr)\le\Cq\,q\lb q
\Bigl(1+\frac{\Lambda}{\varepsilon^2}+\lb\frac1\varepsilon\Bigr).
\]
\end{theorem}

The case $n=0$, in which $U$ is a $1\times1$ matrix, is included, and when $\eU U=0$ the term
$\Lambda/\varepsilon^2$ vanishes.

\begin{corollary}\label{cor:coefficient-cost}
Let $q,n\in\N$ with $q\ge2$, let $U\in\Ug{\nset q^n}$, and let $\Lambda$ be as in
\cref{thm:coefficient-cost}.
\begin{enumerate}[label=(\alph*)]
\item There is $\pi\in\Sym(\nset n)$ such that for every real $\varepsilon$ with $0<\varepsilon<1$ there
  are $M$, $c$ with $\abs{c_a}=\abs{c_b}$ for all $a,b$ and unitaries $V_{a,i}\in\Ug{\nset q}$ with
  normalised distance $\fnrm{U-\perm\pi\sum_ac_a\tens{V_a}}/\sqrt{q^n}\le\varepsilon$ and
  \[
  \lb\Bigl(1+M+\sum_{a\in\nset M}\abs{c_a}\Bigr)\le C_{q,\varepsilon}\,(1+\Lambda),\qquad
  C_{q,\varepsilon}=\frac{\Cq\,q\lb q}{\varepsilon^2}.
  \]
\item If $n\ge1$, there is $\pi\in\Sym(\nset n)$ such that for every real $\varepsilon$ with
  $0<\varepsilon<1$ there are $M\in\N$, $t\in\R$ and unitaries $V_{a,i}\in\Ug{\nset q}$ with $M>0$, $t>0$,
  $1-\varepsilon\le Mt$, $\fnrm{U-\perm\pi\sum_{a\in\nset M}t\,\tens{V_a}}/\sqrt{q^n}\le\varepsilon$ and
  $\lb(1+M+Mt)\le1.38\cdot10^8\,q\lb q\,(1+\Lambda/\varepsilon^2+\lb(1/\varepsilon))$.
\item $\eU U=0$ if and only if $U=\perm\pi\,(c\tens V)$ for some $\pi\in\Sym(\nset n)$, $c\in\C$ with
  $\abs c=1$ and unitaries $V_i\in\Ug{\nset q}$ ($i\in\nset n$). In that case there are $\pi$, $c\colon\nset1\to\C$
  and unitaries $V_{0,i}$ with $\fnrm{U-\perm\pi\sum_{a\in\nset1}c_a\tens{V_a}}=0$ and
  $\lb(1+1+\sum_a\abs{c_a})=\lb3$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Take $\pi$ and, for each $\varepsilon$, the data of \cref{thm:coefficient-cost}. Since $\eU U\ge0$
(\cref{sec:unitary-bounds}), $\Lambda\ge0$. With $t=1/\varepsilon>1$, $\ln t\le t-1$ and $1/\ln2<1.4427$
give $1+\lb t\le1+1.4427(t-1)<t^2$, as $t^2-1-1.4427(t-1)=(t-1)(t-0.4427)>0$; so
$1+\Lambda/\varepsilon^2+\lb(1/\varepsilon)\le\varepsilon^{-2}(1+\Lambda)$.

(b) Take $\pi$ and, for each $\varepsilon$, the data $M$, $c$, $V$ of \cref{thm:coefficient-cost}. Since
$\fnrm U=\sqrt{q^n}$ and $\fnrm{\perm\pi\sum_ac_a\tens{V_a}}\le\sqrt{q^n}\sum_a\abs{c_a}$ for unitary
factors, the triangle inequality gives $\sum_a\abs{c_a}\ge1-\varepsilon>0$, hence $M>0$. Put
$t=\abs{c_0}$, so that $\abs{c_a}=t$ for every $a$, $\sum_a\abs{c_a}=Mt$ and $t>0$, and replace $V_{a,0}$
by $(c_a/t)V_{a,0}$, which is unitary as $\abs{c_a/t}=1$; site $0$ exists as $n\ge1$. Then
$c_a\tens{V_a}=t\tens{V'_a}$, and both bounds carry over, the second as $\Cq\le1.38\cdot10^8$.

(c) If $U=\perm\pi(c\tens V)$, then for every $I$ the set $J=\pi(I)$ gives
$\ent{\rs{\dsum I{\pi(I)}}{\choi U}}=\ent{\rs{\dsum II}{\choi{c\tens V}}}$ (\cref{lem:relabel-pair}), and
the matricisation of $\choi{c\tens V}$ across $\dsum II$ has rank at most $1$ (\cref{lem:choi}(b)), so
this entropy is $0$; as all entropies are nonnegative, $\eU U=0$. Conversely, let $\eU U=0$. For
$n=0$ take $c$ the sole entry of $U$, which has $\abs c=1$ since $U$ is unitary. For $n\ge1$,
\cref{prop:expansion} gives $\sigma$, $U'$ with $\perm\sigma U'=U$, $H$ with
$0\le H\le n\,\fent{q^2}0=0$, the matrices $W_{x,i}$ with $\fnrm{W_{x,i}}^2=q$ and the numbers $d_x$; for
$\tau=\ln(3/2)$ its set $L$ has $\card L\le3/2$ and error at most $\sqrt{H/\tau}=0$, so
$U'=\sum_{x\in L}d_x\tens{W_x}$. The set $L$ is nonempty, since $U'\ne0$ is unitary, and has
cardinality at most $3/2$, hence one: $U'=d_x\tens{W_x}$. Then
$1=U'\adj{U'}=\abs{d_x}^2\bigotimes_iW_{x,i}\adj{W_{x,i}}$, and taking traces, with
$\tr(W_{x,i}\adj{W_{x,i}})=\fnrm{W_{x,i}}^2=q$, gives $\abs{d_x}^2q^n=q^n$, so $\abs{d_x}=1$ and
$\bigotimes_iG_i=1$ for $G_i=W_{x,i}\adj{W_{x,i}}$. Comparing the entries of $\bigotimes_iG_i$ at pairs of
configurations that differ at most at site $i$ shows that the diagonal entries of every $G_j$ are
nonzero, that the off-diagonal entries of $G_i$ vanish and that the diagonal entries of $G_i$ are all
equal; as $\tr G_i=q$, $G_i=1$. So every $W_{x,i}$ is unitary and $U=\perm\sigma(d_x\tens{W_x})$. In
that case one term, $c_0=c$ and $V_0=V$, gives error $0$ and $\lb(1+1+1)=\lb3$.
\end{proof}

\begin{theorem}\label{thm:unitary}
Let $q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $q\ge1$, let $n,M\in\N$, $U\in\Ug{\nset q^n}$, $\pi\in\Sym(\nset n)$, $c\colon\nset M\to\C$ and
  $V_{a,i}\in\C^{\nset q\times\nset q}$ for $a\in\nset M$ and $i\in\nset n$, and let
  $\delta=\fnrm{U-\perm\pi\sum_{a\in\nset M}c_a\tens{V_a}}/\sqrt{q^n}$. Then for every $I\subseteq\nset n$
  \[
  \min_{J\subseteq\nset n}\ent{\rs{\dsum IJ}{\choi U}}\le1+\lb M+\delta^2\cdot2\card I\lb q,
  \]
  and
  \[
  \eU U\le1+\lb M+\delta^2\lb q\cdot\frac1{2^n}\sum_{I\subseteq\nset n}2\min(\card I,n-\card I).
  \]
\item Let $q\ge2$, and let $U_n\in\Ug{\nset q^n}$ for every $n\in\N$. Then $\eU{U_n}/n\to0$ as
  $n\to\infty$ if and only if there are permutations $\pi_n\in\Sym(\nset n)$, $M_n\in\N$, $c_{n,a}\in\C$
  with $\abs{c_{n,a}}=\abs{c_{n,b}}$ for all $n,a,b$ and unitaries $V_{n,a,i}\in\Ug{\nset q}$ ($n\in\N$,
  $a\in\nset{M_n}$, $i\in\nset n$) such that
  \[
  \frac{\fnrm{U_n-\perm{\pi_n}\sum_{a\in\nset{M_n}}c_{n,a}\tens{V_{n,a}}}}{\sqrt{q^n}}\to0
  \qquad\text{and}\qquad
  \frac{\lb\bigl(1+M_n+\sum_{a\in\nset{M_n}}\abs{c_{n,a}}\bigr)}n\to0.
  \]
\end{enumerate}
\end{theorem}

The quotients by $n$ are $0$ at $n=0$. Part (a) uses neither the unitarity of the $V_{a,i}$ nor a
condition on the coefficients. Every $U$ as in (a) has
$\min_J\ent{\rs{\dsum IJ}{\choi U}}\le\min(\card I,n-\card I)\lb q$ for every $I\subseteq\nset n$ and
$\eU U\le\lb q\cdot2^{-n}\sum_I\min(\card I,n-\card I)$; when $\delta\ge1/\sqrt2$ these right-hand sides
are at most those of the two bounds of (a), so both bounds of (a) are trivially true in that range.
\Cref{sec:unitary-proof} proves (a), and (b) with the forward direction from
\cref{thm:coefficient-cost} and the converse from (a).

Part (a) of \cref{thm:cost} bounds from below the coefficient $\ell_1$ norm of the approximations within normalised
distance $1/3$ of a unitary whose operator entanglement entropy across every cut $A\mid A^c$ is at most
$6r+20\lb r+12$, even when every term of the combination carries its own permutation of the qubits.
Part (b) bounds from above the cost of such an approximation, with one permutation, for every unitary
with this entropy bound, and part (c) shows that no bound of the cost that is linear in $\eU U$ holds at
this accuracy. For $r\in\N$ we write
\[
L(r)=\frac{(r!)^{1/16}}{2^{r+1}r^5}.
\]

\needspace{0.5\textheight}
\begin{theorem}\label{thm:cost}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $r\in\N$ with $r\ge2$ and $n=r^{10}(r^2+1)$. There is a unitary $U\in\Ug{\nset2^n}$ such that:
  \begin{enumerate}[label=(\roman*)]
  \item $\ent{\rs{\dsum AA}{\choi U}}\le6r+20\lb r+12$ for every $A\subseteq\nset n$;
  \item for every $m\in\N$, all $\pi_j\in\Sym(\nset n)$, $c_j\in\C$ and $V_{j,i}\in\Ug{\nset2}$
    ($j\in\nset m$, $i\in\nset n$) with
    \[
    \frac{\fnrm{U-\sum_{j\in\nset m}c_j\,\perm{\pi_j}\tens{V_j}}}{\sqrt{2^n}}\le\frac13,
    \]
    we have
    \[
    L(r)\le\frac{(r!)^{1/8}}{2r^5\binom{2r}r^{3/8}}\le\lone c.
    \]
  \end{enumerate}
\item Let $r$ and $n$ be as in (a). For every $U\in\Ug{\nset2^n}$ that satisfies (i) of (a) there are
  $\pi\in\Sym(\nset n)$, $M\in\N$, $c\colon\nset M\to\C$ with $\abs{c_a}=\abs{c_b}$ for all
  $a,b\in\nset M$, and $V_{a,i}\in\Ug{\nset2}$ ($a\in\nset M$, $i\in\nset n$) with
  \[
  \frac{\fnrm{U-\perm\pi\sum_{a\in\nset M}c_a\tens{V_a}}}{\sqrt{2^n}}\le\frac13
  \qquad\text{and}\qquad
  \lb\Bigl(1+M+\sum_{a\in\nset M}\abs{c_a}\Bigr)\le\Cr\,r\lb r.
  \]
\item There is no $K\in\R$ such that for every $n\in\N$ and every $U\in\Ug{\nset2^n}$ there are $m\in\N$,
  $\pi_j\in\Sym(\nset n)$, $c_j\in\C$ and $V_{j,i}\in\Ug{\nset2}$ ($j\in\nset m$, $i\in\nset n$) with
  \[
  \frac{\fnrm{U-\sum_{j\in\nset m}c_j\,\perm{\pi_j}\tens{V_j}}}{\sqrt{2^n}}\le\frac13
  \qquad\text{and}\qquad
  \lb\Bigl(1+\sum_{j\in\nset m}\abs{c_j}\Bigr)\le K\bigl(1+\eU U\bigr).
  \]
  In particular there is no $K\in\R$ such that for every $n\in\N$ and every $U\in\Ug{\nset2^n}$ there
  are $\pi\in\Sym(\nset n)$, $M\in\N$, $c\colon\nset M\to\C$ and $V_{a,i}\in\Ug{\nset2}$ with
  $\fnrm{U-\perm\pi\sum_{a\in\nset M}c_a\tens{V_a}}/\sqrt{2^n}\le1/3$ and
  $\lb(1+M+\sum_a\abs{c_a})\le K(1+\eU U)$.
\end{enumerate}
\end{theorem}

For all $n,q,m\in\N$ with $q\ge1$, every $U\in\Ug{\nset q^n}$ and every $\varepsilon\in\R$, every
combination $\sum_{j\in\nset m}c_j\perm{\pi_j}\tens{V_j}$ with $\pi_j\in\Sym(\nset n)$ and
$V_{j,i}\in\Ug{\nset q}$ within normalised distance $\varepsilon$ of $U$ has
$\sum_j\abs{c_j}\ge1-\varepsilon$, so the bounds of (a)(ii) have content only for those $r$ for which
they exceed $2/3$.
There are matrices $U_r\in\C^{\nset2^{n_r}\times\nset2^{n_r}}$, $n_r=r^{10}(r^2+1)$, for $r\in\N$, such
that for every $r\ge2$ the matrix $U_r$ is unitary and every combination as in (a)(ii) within normalised
distance $1/3$ of $U_r$ has $\lone c\ge(r!)^{1/8}/\bigl(2r^5\binom{2r}r^{3/8}\bigr)$, and such that for every
real $\gamma<1/8$ there is $r_0\in\N$ for which every such combination for $U_r$ with $r\ge r_0$ has
$\lb\lone c\ge\gamma\,r\lb r$.
For every $r\ge2^{40}$ and $n=r^{10}(r^2+1)$ there is a $U\in\Ug{\nset2^n}$ that satisfies (a)(i), and so
the conclusion of (b), has $r/2^{40}\le\eU U\le32r$, and for which every combination as in (a)(ii), with
$m$ terms, has $\lb\lone c\ge(r\lb r)/32$ and $\lb(1+m+\lone c)\ge(r\lb r)/32$ (\cref{sec:cost-overlap}).

\Cref{thm:cost}(a) is not the first lower bound on the coefficient $\ell_1$ norm of a decomposition into
products of one-qubit unitaries. Wang, Roy, Maskey and Ramachandran show that for a diagonal unitary
the least sampling overhead of a decomposition into arbitrary products of one-qubit unitaries equals
its least overhead over products of diagonal one-qubit unitaries
\cite[Theorem~E(ii), p.~13]{WangRoyMaskeyRamachandran2026}, and that for the squaring phase $f_m$ of
Fourier arithmetic on $m\ge2$ qubits this overhead is at least $2^{\lfloor(m-1)/2\rfloor}$, the best
bound that a single cut gives, together with a larger exponential bound that exceeds the cut bound for
$m\ge6$ \cite[Theorem~G, p.~15]{WangRoyMaskeyRamachandran2026}. Their cut bound
\cite[Lemma~6.1, p.~14]{WangRoyMaskeyRamachandran2026} bounds the overhead of a diagonal unitary from
below through the trace norm of the matrix of its diagonal entries across a bipartition of the qubits.
It concerns exact decompositions of a diagonal unitary into products of one-qubit unitaries; the
witness of \cref{thm:cost}(a) bounds the cost of approximate decompositions over a larger set of terms,
products of one-qubit unitaries composed with a permutation of the qubits.

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:prelim} fixes the conventions and collects the standard facts used later, the bound
$\ent{M\adj M}\le1+\lb K+\fnrm{M-N}^2\lb\card\kappa$ for $M\in\C^{\kappa\times\kappa'}$ with $\fnrm M=1$ and
$N$ of rank at most $K$ (\cref{lem:rank-entropy}), the Holevo bound on the mean squared Hellinger distance
of an ensemble (\cref{lem:holevo}), and strong subadditivity, due to Lieb and Ruskai
\cite{LiebRuskai1973}, with its consequences for the mean cut entropy (\cref{lem:ssa,lem:site-entropy}).

\paragraph{Phase measurements read coherence.} The core of \cref{thm:basis} is \cref{prop:one-site}: for a
unit vector $\psi$ there are an orthonormal basis of site $0$ and an outcome $z_1$ such that $1-p_{z_1}$ is
at most $500$ times the expected drop of the mean cut entropy caused by measuring site $0$. Averaging over
all cuts turns the drop into a sum of Holevo quantities (\cref{lem:peel}). The Schmidt vectors across
site $0$, in decreasing order of the Schmidt coefficients, are grouped in consecutive pairs
(\cref{lem:pairing}). For two Schmidt branches and a cut $A$, either the reduced states on $A^c$ are far
apart, in which case the Schmidt-basis measurement separates them on $A^c$, or they are close on $A^c$, in
which case a phase measurement detects their cross term on $A$ (\cref{lem:uhlmann,lem:two-vector}). The
lower bound is first summed over five candidate measurements and over each cut together with its
complement; only then is one measurement chosen, so that it is the same for all cuts.

\paragraph{One outcome controls the measurement tree.} \Cref{sec:basis} measures site $0$ in the basis of
\cref{prop:one-site}, applies the induction hypothesis to the normalised post-measurement vectors and glues
the bases, so that the basis of each later site depends on the earlier outcomes. The truncated $d$-ary
entropy is monotone and concave (\cref{lem:fd}), so the bound on one outcome probability and the
induction hypothesis combine into the bound for the whole tree (\cref{prop:product-basis}).
\Cref{sec:approx} proves \cref{thm:sublinear} by a threshold on the coefficients in this basis and,
conversely, by \cref{lem:rank-entropy}.

\paragraph{The determinant state.} For a cut $A$ of the $r^2$ qubits, \cref{sec:antisym} decomposes the
symmetric group into classes on which a splicing operation acts (\cref{lem:class-a,lem:class}), so that
the matricisation of $\psr r$ along $A$ has rank at most $\binom{2r}r$ (\cref{lem:antisym-rank}). The
overlap of $\psr r$ with a product vector is a determinant divided by $\sqrt{r!}$, which Hadamard's
inequality bounds (\cref{lem:antisym-overlap,lem:antisym-coefficient}).

\paragraph{Minimisers form an approximate homomorphism.} \Cref{sec:choi} pairs input $i$ with output $i$,
which turns a Choi vector into a vector on $n$ sites of dimension $q^2$. The quantity $\eU U$ lets every
set $I$ of inputs choose its own set $m(I)$ of outputs, and \cref{sec:relabel} shows that one permutation
serves all sets at once (\cref{cor:relabelling-choi}), using only seven inequalities satisfied by the
entropies of Choi vectors (\cref{lem:choi-axioms}). They make $m(I\triangle J)$ close to
$m(I)\triangle m(J)$ for most pairs, and the Fourier analysis of the linearity test makes $m$ close to an
exact homomorphism of the Boolean cube (\cref{lem:walsh}). A coordinate of such a homomorphism may be the
parity of several sites; the entropies force it to nearly preserve cardinalities, and a parity map that
nearly preserves cardinalities is close to $K\mapsto\sigma(K)$ for a permutation $\sigma$
(\cref{lem:parity,prop:relabelling}).

\paragraph{Overlap, rounding and sampling.} \Cref{sec:unitary} applies \cref{prop:product-basis} to the
permuted Choi vector (\cref{prop:expansion}). A heavy basis vector is the pair vector of a product of
$q\times q$ matrices $W_i$ with $\fnrm{W_i}^2=q$ whose squared normalised overlap with the unitary is at
least $e^{-\tau}$; then $\sum_i(1-q^{-1}\sum_ks_{ik})\le\tau/2$ for the singular values $s_{ik}$ of $W_i$
(\cref{lem:product-operator} and the proof of \cref{prop:large-overlap}). Such a product is approximated by $\exp(T)$ times a convex combination of
products of unitaries (\cref{prop:large-overlap}): the logarithms of the singular values are rounded to a
grid, finite Poisson weights on a cyclic group replace the product of the singular values by a
combination of products of diagonal unitaries, the common offset of the exponents is assigned to
site zero so that the characters factorise over the sites, and a bound on the fourth moment controls the error. The combinations are shortened by
sampling (\cref{lem:sampling}), the Hilbert-space variance identity for independent samples; Bravyi,
Browne, Calpin, Campbell, Gosset and Howard use such sampling in the proof of their Lemma~6, which is
stated for stabilizer states \cite[Lemma~6, pp.~30--31]{BravyiBrowneCalpinCampbellGossetHoward2019}.
\Cref{lem:entropy-conversion} converts the entropy bound of \cref{prop:expansion} into the scale
$\Lambda$.

\paragraph{Variance, degree and the number of blocks.} \Cref{sec:cost-entropy} constructs the unitary $\DU$
of \cref{thm:cost}(a) from Jordan--Wigner operators on target qubits, controlled by $K$ blocks of $r^2$
control qubits whose sign matrices give normalised determinants as amplitudes
(\cref{def:determinant-unitary,lem:construction}). The normalisation $\msq c^{-1/2}$, with $\msq c$ the
mean of the squared normalised determinants of the blocks, is replaced by the linear polynomial
$(3-\msq c)/2$ where $\msq c>0$, and the configurations with $\msq c=0$, on which $\DU$ acts as the
identity, are counted separately (\cref{lem:norms}). The error is quadratic in $\msq c-1$, a mean of $K$
independent centred deviations, so moments of random sign determinants up to order eight bound the
distance of $\DU$ from the approximant $\DY$ by a quantity that decreases in $K$
(\cref{lem:sign-det,lem:construction-moments,lem:norms}), while the degree one keeps the operator Schmidt
rank of $\DY$ across every cut polynomial in $K$ and $\binom{2r}r$ (\cref{lem:construction-rank}). The
choice $K=r^{10}$ balances the two (\cref{prop:cut-entropy}).

\paragraph{A permutation in each term.} \Cref{sec:cost-overlap} uses $\DW$ as a witness: its pairing with
$\DU$ is at least $\tfrac56\,2^n$, and its pairing with every product of one-qubit unitaries composed
with any permutation of the qubits is at most $2^nr^52^r(r!)^{-1/16}$
(\cref{lem:overlap-product,lem:overlap-few,lem:overlap-many,lem:overlap-all}). Permutations that move few
qubits reduce to $2^b$ products with one determinant per block, $b$ the number of moved qubits; those that
move many give a cut across which the permuted product has a flat singular-value spectrum. Since the bound
holds for every permutation, it holds term by term in a combination whose terms carry different
permutations. Part (b) of \cref{thm:cost} is \cref{thm:coefficient-cost} at $q=2$ and $\varepsilon=1/3$,
since (a)(i) bounds $\eU U$ (take $J=I$ in each minimum), and part (c) applies an assumed bound
$K(1+\eU U)$ to the witness for $r$ a large power of $2$, where $(r!)^{1/16}$ outgrows $2^{O(r)}$.

\paragraph{A control qubit and fixed bases.} \Cref{sec:fixed-bases} writes $\varphi_n$ as a sum of two
product vectors and computes its inner product with every product vector (proof of
\cref{thm:fixed-bases}). In the conditional basis only two outcomes have nonzero probability. For a
product of fixed local bases the outcome distribution at the targets is the equal mixture of two
product distributions, one from $\bv0$ and one from $h_0$ at every target; at each target their binary
entropies have sum at least one bit (\cref{lem:binary-entropy}), since $\bv0$ and $h_0$ belong to mutually
unbiased bases, and concavity of the entropy gives the bound $n/2$.

\paragraph{Formal verification.} Every numbered definition, lemma, proposition, theorem and corollary is
formalised in Lean~4 with Mathlib: in batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0077}{\texttt{B0077}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:basis,thm:sublinear,thm:antisym} and \cref{thm:cost}(a) contain the results \texttt{R0166},
\texttt{R0167}, \texttt{R0168} and \texttt{R0170}; in batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0150}{\texttt{B0150}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the same repository,
where \cref{thm:coefficient-cost,thm:cost} contain three of the four conjuncts of the result
\texttt{R0365} and \cref{thm:fixed-bases} contains the result \texttt{R0366}; in the Lake project
\href{https://github.com/yifen9/math/tree/\revP/papers/P0019/lean}{\texttt{papers/P0019/lean}} of
\cite{li2026math}, which depends on batch \texttt{B0077}, restates \texttt{R0166} to \texttt{R0170} and
proves the other parts of the theorems and the corollaries that rest on that batch; and in the Lake
project
\href{https://github.com/yifen9/math/tree/\revP/papers/P0019/lean-cost}{\texttt{papers/P0019/lean-cost}}
of \cite{li2026math}, which depends on batch \texttt{B0150} alone, restates \texttt{R0365} and
\texttt{R0366} and proves the parts and corollaries of
\cref{thm:coefficient-cost,thm:unitary,thm:cost,thm:fixed-bases} that use them. \Cref{app:lean} lists the
declarations of every numbered definition, lemma, proposition, theorem and corollary.

\section{Notation and preliminaries}\label{sec:prelim}

\subsection{Notation and definitions}\label{sec:defs}

This subsection fixes the conventions and the notation of the paper: norms and entropies of vectors
and matrices, reduced states and the mean cut entropy of a vector on finitely many sites, product
vectors and the three classes of product bases, product and permutation operators, and Choi vectors.
Further objects are defined where they are first used.

\label{sec:conventions}
The natural numbers $\N$ contain $0$, and for $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; sites,
coordinates and indices are numbered from $0$. For $a,b\in\N$, $a\tm b=\max(a-b,0)$ is truncated
subtraction; where $b\le a$ is evident we write $a-b$. Natural numbers that occur in real or complex
expressions are cast to $\R$ or $\C$. Division by zero gives zero: $x/0=0$ and $0^{-1}=0$ for real and
complex $x$. The square root of a real number $t$ is $\sqrt t$ for $t\ge0$ and $0$ for $t<0$. For
$x>0$ and $y\in\R$, $x^y=\exp(y\ln x)$. We also write $x^{1/2}=\sqrt x$ for $x\ge0$, and use $0^0=1$
for natural powers. The natural logarithm is extended to $\R$ by $\ln0=0$ and $\ln x=\ln\abs x$ for
$x\ne0$, and $\lb x=\ln x/\ln2$, so that $\lb0=0$. For real $t$ we put $\eta(t)=-t\ln t$, so
$\eta(0)=0$, and for real $p$ the binary entropy in nats is
\[
\hb p=-p\ln p-(1-p)\ln(1-p)=\eta(p)+\eta(1-p);
\]
the binary entropy in bits is $\Hb p=\hb p/\ln2$. The von Neumann entropy $S$ and the Shannon
entropy $H$ defined below, the measurement entropy $H_u$, the mean cut entropy $E$ and the
quantity $\eU U$ of \cref{sec:intro-context} are in bits. The functions $\eta$ and $h$, the $q$-ary entropy
$h_q$ and the truncated $d$-ary entropy $f_d$ of \cref{def:truncated-entropy}, the relative entropy
$D$ defined below and sums of values of $\eta$ without the factor $1/\ln2$ are in nats; among
the latter are the auxiliary sums $H_n$ in the proof of \cref{thm:sublinear} and $H$ and $H_n$ in
\cref{sec:unitary}. For a statement $\Phi$, $\ind\Phi$ is $1$ if $\Phi$ holds and
$0$ otherwise. The cardinality of a finite set $A$ is $\card A$. For a finite set $X$, $\Sym(X)$ is
the group of permutations of $X$, with $(\sigma\tau)(x)=\sigma(\tau(x))$, and $\sgn\sigma\in\{1,-1\}$
is the sign of $\sigma$.

Vectors and matrices are complex unless said otherwise and are indexed by finite sets: a vector on
a finite set $\kappa$ is a function $v\colon\kappa\to\C$, and a matrix $M\in\C^{\kappa\times\mu}$ is a
function $\kappa\times\mu\to\C$, with entries $M_{xy}=M(x,y)$; no ordering of the index sets is
used. Matrices are multiplied as usual, $1$ is the identity matrix, $\tr$ is the trace and
$\diag(s)$ the diagonal matrix with diagonal $s$. The complex conjugate of $z$ is $\conj z$, the
conjugate transpose of $M$ is $\adj M$, $(\adj M)_{yx}=\conj{M_{xy}}$, and
\[
\ip ab=\sum_{k\in\kappa}\conj{a_k}\,b_k
\]
is the inner product of vectors on $\kappa$, conjugate-linear in the first argument. A square matrix
$M$ is Hermitian if $\adj M=M$, positive semidefinite if it is Hermitian and $\ip v{Mv}$ is a
nonnegative real number for every vector $v$, and positive definite if moreover $\ip v{Mv}>0$ for
$v\ne0$. The unitary group is $\Ug\kappa=\{U\in\C^{\kappa\times\kappa}:\adj UU=1\text{ and }U\adj U=1\}$.
A Hermitian matrix $X\in\C^{\kappa\times\kappa}$ has real eigenvalues $\lambda_k(X)$, $k\in\kappa$,
listed with multiplicity, and a unitary $U_X\in\Ug\kappa$ whose column $k$ is an eigenvector for
$\lambda_k(X)$, so that $X=U_X\diag(\lambda(X))\adj{U_X}$; both are fixed once and for all for every
Hermitian $X$, as the choices made in Mathlib. For a Hermitian $X$ and $f\colon\R\to\R$ we put
\[
f(X)=U_X\diag\bigl(f(\lambda_k(X))\bigr)_{k\in\kappa}\adj{U_X};
\]
in particular $\sqrt X$ and $\ln X$ are defined for every Hermitian $X$.

\label{sec:defs-entropies}
The \emph{Euclidean norm} of a vector $v$ on $\kappa$ and the \emph{Frobenius norm} of a matrix
$M\in\C^{\kappa\times\mu}$ are $\nrm v=(\sum_k\abs{v_k}^2)^{1/2}$ and
$\fnrm M=(\sum_{x,y}\abs{M_{xy}}^2)^{1/2}$. The \emph{von Neumann entropy} of
$X\in\C^{\kappa\times\kappa}$ is $\ent X=\sum_k\eta(\lambda_k(X))/\ln2$ if $X$ is Hermitian and
$\ent X=0$ otherwise, and the \emph{Shannon entropy} of a function $p\colon\kappa\to\R$ is
$\shan p=\sum_k\eta(p_k)/\ln2$; no normalisation of $p$ is assumed. For Hermitian
$\rho,\sigma\in\C^{\kappa\times\kappa}$ with eigenvalues $\lambda_j=\lambda_j(\rho)$ and
$\mu_l=\lambda_l(\sigma)$, the \emph{eigenvector overlaps} are $\ovl jl=\abs{(\adj{U_\rho}U_\sigma)_{jl}}^2$,
and we put, in nats,
\[
\relent\rho\sigma=\sum_{j,l\in\kappa}\ovl jl\,\lambda_j(\ln\lambda_j-\ln\mu_l),\qquad
\aff\rho\sigma=\sum_{j,l\in\kappa}\ovl jl\sqrt{\lambda_j}\sqrt{\mu_l},\qquad
\dH\rho\sigma=\fnrm{\sqrt\rho-\sqrt\sigma},
\]
the \emph{relative entropy}, the \emph{affinity} and the \emph{Hellinger distance}. Since $\ln$ is
defined on all of $\R$, $\relent\rho\sigma$ is a real number, equal to
$-\sum_j\eta(\lambda_j)-\operatorname{Re}\tr(\rho\ln\sigma)=\operatorname{Re}\tr\bigl(\rho(\ln\rho-\ln\sigma)\bigr)$.
For positive semidefinite $\rho,\sigma$ of trace $1$ with
$\operatorname{supp}\rho\subseteq\operatorname{supp}\sigma$ the quantum relative entropy is
$\tr\rho(\ln\rho-\ln\sigma)$, the logarithms being taken on the supports; the expression
$\relent\rho\sigma$ is used for all Hermitian $\rho,\sigma$ only as an algebraic convention.

\label{sec:defs-states}
A \emph{site set} is a finite set $\iota$ together with \emph{site dimensions} $D\colon\iota\to\N$;
site $i$ carries the index set $\nset{D_i}$, and $D_i=1$ and $D_i=0$ are allowed. For $P\subseteq\iota$
a \emph{configuration} on $P$ is a family $y=(y_i)_{i\in P}$ with $y_i\in\nset{D_i}$; $\Cf P$ is the
finite set of configurations on $P$, and $\Omega=\Cf\iota=\prod_{i\in\iota}\nset{D_i}$. For
$A\subseteq\iota$, $A^c=\iota\setminus A$, $y\in\Cf A$ and $z\in\Cf{A^c}$, the configuration
$\glue yz\in\Omega$ agrees with $y$ on $A$ and with $z$ on $A^c$. A \emph{vector on the sites} is a
function $\psi\colon\Omega\to\C$, not assumed to be normalised. For $A\subseteq\iota$ its
\emph{matricisation} along $A$ is $\mtz A\psi\in\C^{\Cf A\times\Cf{A^c}}$,
$\mtz A\psi_{yz}=\psi(\glue yz)$, and its \emph{reduced state} on $A$ is
$\rs A\psi\in\C^{\Cf A\times\Cf A}$,
\[
\rs A\psi_{xx'}=\sum_{z\in\Cf{A^c}}\psi(\glue xz)\,\conj{\psi(\glue{x'}z)}.
\]
The \emph{mean cut entropy} of $\psi$ is
\[
\avE\psi=\frac{1}{2^{\card\iota}}\sum_{A\subseteq\iota}\ent{\rs A\psi},
\]
the mean of $\ent{\rs A\psi}$ for the fixed vector $\psi$ when $A$ is uniformly distributed over the
$2^{\card\iota}$ subsets of $\iota$.

For a family $u=(u_i)_{i\in\iota}$ of vectors $u_i$ on $\nset{D_i}$, the \emph{product vector}
$\tens u$ is the vector on the sites with $(\tens u)(x)=\prod_iu_i(x_i)$. A family
$u=(u(x))_{x\in\Omega}$ of such families is an \emph{orthonormal product basis}, $u\in\Bopb$, if
$\ip{\tens{u(x)}}{\tens{u(y)}}=\ind{x=y}$ for all $x,y\in\Omega$, and the \emph{measurement entropy}
of a vector $\psi$ in $u$ is $H_u(\psi)=\shan{x\mapsto\abs{\ip{\tens{u(x)}}{\psi}}^2}$. For
$\iota=\nset n$, a basis $u\in\Bopb$ is \emph{adaptive}, $u\in\Bad$, if (i) $u(x)_i=u(y)_i$ for all
$x,y\in\Omega$ and $i\in\nset n$ with $x_j=y_j$ for every $j\le i$, and (ii)
$\ip{u(x[i\mapsto a])_i}{u(x[i\mapsto b])_i}=\ind{a=b}$ for all $x\in\Omega$, $i\in\nset n$ and
$a,b\in\nset{D_i}$, where $x[i\mapsto a]$ agrees with $x$ at every site other than $i$ and has the
value $a$ at $i$: the vector at site $i$ depends only on the values at the sites $0,\dots,i$, and for
fixed values at the sites $0,\dots,i-1$ the $D_i$ vectors at site $i$ are orthonormal. A basis
$u\in\Bloc$ is formed from one orthonormal basis $(b_i(k))_{k\in\nset{D_i}}$ of each site,
$u(x)_i=b_i(x_i)$.

\label{sec:defs-operators}
For $n,q\in\N$, operators on $n$ qudits of dimension $q$ are the matrices in
$\C^{\nset q^n\times\nset q^n}$, where $\nset q^n$ is the set of functions $\nset n\to\nset q$. For
$V_0,\dots,V_{n-1}\in\C^{\nset q\times\nset q}$ the \emph{product operator}
$\tens V=V_0\otimes\dots\otimes V_{n-1}$ has the entries $(\tens V)(y,x)=\prod_iV_i(y_i,x_i)$, and
for $\pi\in\Sym(\nset n)$ the \emph{permutation operator} is $\perm\pi(y,x)=\ind{x=y\circ\pi}$.
Expanding products entrywise gives $\adj{(\tens V)}=\tens{(\adj{V_i})_i}$,
$(\tens V)(\tens{V'})=\tens{(V_iV'_i)_i}$, $\tens{(1)_i}=1$,
$\tens{(\diag(s_i))_i}=\diag\bigl(x\mapsto\prod_is_i(x_i)\bigr)$,
$\tens{(c_iV_i)_i}=(\prod_ic_i)\tens V$ for $c\in\C^{\nset n}$, and
$\tens{(\sum_{c\in\kappa}V_{i,c})_i}=\sum_{b\colon\nset n\to\kappa}\tens{(V_{i,b(i)})_i}$; in particular
$\tens V\in\Ug{\nset q^n}$ if every $V_i$ is unitary. Every unitary $W$ has $\abs{W(a,b)}\le1$ for all
$a,b$, since its columns are unit vectors (\cref{sec:matrix}).
The site set $\nset n\sqcup\nset n$ consists of the \emph{inputs} $\mathrm{inl}(i)$ and the
\emph{outputs} $\mathrm{inr}(i)$, all of dimension $q$, and the \emph{Choi vector} of
$U\in\C^{\nset q^n\times\nset q^n}$ is the vector on these $2n$ sites with
\[
\choi U(w)=\frac{U(w\circ\mathrm{inr},\,w\circ\mathrm{inl})}{\sqrt{q^n}}.
\]
For $I,J\subseteq\nset n$ we write $\dsum IJ=\{\mathrm{inl}(i):i\in I\}\cup\{\mathrm{inr}(j):j\in J\}$,
so that $\rs{\dsum IJ}{\choi U}$ is the reduced state of the Choi vector on the inputs in $I$ and the
outputs in $J$.

\subsection{Matrix functions, entropy and rank}\label{sec:matrix}

The following facts of matrix analysis are standard; we state them in the form in which the later
proofs use them, and refer to them as \cref{sec:matrix}. For $X\in\C^{\kappa\times\kappa}$ and a
bijection $e\colon\mu\to\kappa$, $X_{e,e}\in\C^{\mu\times\mu}$ is the matrix with entries
$(X_{e,e})_{ab}=X_{e(a)e(b)}$, and $X^{\mathsf T}$ is the transpose of $X$. For $p=\sum_ip_iX^i\in\R[X]$ and
a square complex matrix $B$, $p(B)=\sum_ip_iB^i$.

\label{sec:matrix-cfc}
Let $A\in\C^{\kappa\times\kappa}$ be Hermitian, $u_k$ the column
$k$ of $U_A$, and $f,g\colon\R\to\R$. Then $\adj{U_A}U_A=U_A\adj{U_A}=1$,
$\adj{U_A}AU_A=\diag(\lambda(A))$ and $\ip{u_k}{Au_j}=\ind{k=j}\lambda_k(A)$; $f(A)$ is Hermitian,
$f(A)g(A)=(x\mapsto f(x)g(x))(A)$, $\tr f(A)=\sum_kf(\lambda_k(A))$, and $f(A)=g(A)$ if $f$ and $g$
agree at the eigenvalues of $A$; $(x\mapsto x)(A)=A$, $(x\mapsto x^k)(A)=A^k$,
$(x\mapsto p(x))(A)=p(A)$ for $p\in\R[X]$, and $f\mapsto f(A)$ is additive over finite sums and
homogeneous for real scalars. For every finite $s\subset\R$ there is
$p\in\R[X]$ with $p=f$ on $s$, and then $f(A)=p(A)$ if every eigenvalue of $A$ lies in $s$. Finally
$\operatorname{Re}\tr A=\sum_k\lambda_k(A)$.

\label{sec:matrix-entropy}
For Hermitian $X\in\C^{\kappa\times\kappa}$ and every bijection $e\colon\mu\to\kappa$,
$\ent{X_{e,e}}=\ent X$; $\sum_kf(\lambda_k(X^{\mathsf T}))=\sum_kf(\lambda_k(X))$ for every
$f\colon\R\to\R$, so $\ent{X^{\mathsf T}}=\ent X$; and $\ent{M\adj M}=\ent{\adj MM}$ for every
$M\in\C^{\kappa\times\mu}$. A positive semidefinite $\rho$ of trace $1$ has $\ent\rho\ge0$. If
$p\colon\kappa\to\R$ is nonnegative with sum $1$ and at most $N$ nonzero values, then
$\sum_k\eta(p_k)\le\ln N$; hence $\ent\rho\le\lb R$ for every positive semidefinite $\rho$ of trace $1$
and rank at most $R$. For a finite set $P$,
$\ent{\card P^{-1}\cdot1}=\lb\card P$.

For $M,X,Y,Z\in\C^{\kappa\times\kappa'}$: $\fnrm M\ge0$,
$\fnrm M^2=\sum_{x,y}\abs{M_{xy}}^2=\operatorname{Re}\tr(\adj MM)$, $\fnrm{\adj M}=\fnrm M$,
$\fnrm{X+Y}\le\fnrm X+\fnrm Y$, $\fnrm{X-Y}=\fnrm{Y-X}$ and $\fnrm{X-Z}\le\fnrm{X-Y}+\fnrm{Y-Z}$. For
$Y\in\C^{\kappa\times\kappa'}$ and $Z\in\C^{\kappa'\times\kappa}$, $\abs{\tr(YZ)}\le\fnrm Y\fnrm Z$ (the
Cauchy--Schwarz inequality). If $\adj WW=1$, then $\sum_j\abs{W_{jl}}^2=1$ for every column $l$.

\label{sec:matrix-reduced}
Let $(\iota,D)$ be a site set, $\psi,u,v$ vectors on the sites and
$A\subseteq\iota$; note that $\mtz{A^c}\psi\in\C^{\Cf{A^c}\times\Cf A}$.
\begin{enumerate}[label=(\alph*)]
\item $\rs A\psi=\mtz A\psi\adj{\mtz A\psi}$ is positive semidefinite with trace $\ip\psi\psi$, a real
  number; $\fnrm{\mtz A\psi}=\nrm\psi$, and $\psi\mapsto\mtz A\psi$ is linear.
\item $\mtz{A^c}\psi=\mtz A\psi^{\mathsf T}$ and $\ent{\rs{A^c}\psi}=\ent{\rs A\psi}$. If $\ip\psi\psi=1$,
  then $\ent{\rs A\psi}\ge0$, $\ent{\rs A\psi}=0$ if $\card{\Cf{A^c}}=1$, and
  $\ent{\rs\iota\psi}=\ent{\rs\emptyset\psi}=0$.
\item If $P=P_1\cup P_2$ with $P_1\cap P_2=\emptyset$, then $y\mapsto(y|_{P_1},y|_{P_2})$ is a bijection
  $\Cf P\to\Cf{P_1}\times\Cf{P_2}$. If $g_A\colon\Cf A\to P'$ and $g_B\colon\Cf{A^c}\to Q$ are bijections and
  $\Psi\in\C^{P'\times Q}$ has $\Psi(g_A(x),g_B(z))=\psi(\glue xz)$, then $\rs A\psi=(\Psi\adj\Psi)_{g_A,g_A}$.
\item (Parseval) If $(u_x)_{x\in\kappa}$ are vectors on $\kappa$ with $\ip{u_x}{u_y}=\ind{x=y}$, then
  $\sum_x\abs{\ip{u_x}\varphi}^2=\ip\varphi\varphi$ for every vector $\varphi$ on $\kappa$.
\item $\ip{\tens w}{\tens{w'}}=\prod_i\ip{w_i}{w'_i}$ for families $w,w'$ of vectors $w_i,w'_i$ on
  $\nset{D_i}$; in particular $\ip{\tens w}{\tens w}=\prod_i\sum_k\abs{w_i(k)}^2$.
\item For $a,b,c\in\C$,
  $\rs A{au+bv}=\abs a^2\rs Au+\abs b^2\rs Av+a\conj b\,\mtz Au\adj{\mtz Av}+\conj ab\,\mtz Av\adj{\mtz Au}$,
  $\rs A{cu}=\abs c^2\rs Au$, and $\rs{A^c}v=(\adj{\mtz Av}\mtz Av)^{\mathsf T}$.
\item If $D_i=q$ for all $i$ and $\ip\psi\psi=1$, then $\ent{\rs A\psi}\le\card A\lb q$.
\end{enumerate}

\label{sec:matrix-det}\label{sec:matrix-svd}
Hadamard's inequality states that
$\abs{\det W}^2\le\prod_i\sum_k\abs{W_{ik}}^2$ for $W\in\C^{\nset r\times\nset r}$. Every $W\in\C^{\nset q\times\nset q}$ has a
singular value decomposition $W=A\diag(s)\adj B$ with $A,B\in\Ug{\nset q}$, $s_k\ge0$ and
$\sum_ks_k^2=\sum_{i,j}\abs{W_{ij}}^2$.

\label{sec:matrix-rank}
\begin{lemma}\label{lem:rank-entropy}
Let $\kappa,\kappa'$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item Let $M,N\in\C^{\kappa\times\kappa'}$ with $\tr(M\adj M)=1$, and $K\in\N$ with $\rank N\le K$. Then
  \[
  \ent{M\adj M}\le1+\lb K+\fnrm{M-N}^2\lb\card\kappa.
  \]
\item Let $(\iota,D)$ be a site set, $\psi$ a vector on the sites with $\ip\psi\psi=1$, $K\in\N$,
  $u_0,\dots,u_{K-1}$ families $u_k=(u_{k,i})_{i\in\iota}$ of vectors $u_{k,i}$ on $\nset{D_i}$, and
  $A\subseteq\iota$. Then
  \[
  \ent{\rs A\psi}\le1+\lb K+\Bigl\lVert\psi-\sum_{k\in\nset K}\tens{u_k}\Bigr\rVert^2\lb\card{\Cf A}.
  \]
  Here $\mtz A{\sum_k\tens{u_k}}=LR$ with $L_{yk}=\prod_{i\in A}u_{k,i}(y_i)$ and
  $R_{kz}=\prod_{i\notin A}u_{k,i}(z_i)$, and $\rank\mtz A{\sum_k\tens{u_k}}\le K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The idea is to read $M$ in an eigenbasis of $N\adj N$: there at most $K$ rows carry the range of
$N$, the remaining rows of $M$ carry mass at most $\fnrm{M-N}^2$, and the entropy is bounded by that of
the diagonal. We use three elementary facts. First, if $U\adj U=1$, then
$\fnrm{\adj UY}^2=\operatorname{Re}\tr(\adj YU\adj UY)=\fnrm Y^2$ for every $Y\in\C^{\kappa\times\kappa'}$,
and $\operatorname{Re}(W\adj W)_{jj}=\sum_w\abs{W_{jw}}^2$ for every $W\in\C^{\kappa\times\kappa'}$.
Second, for positive semidefinite $X\in\C^{\kappa\times\kappa}$,
$\sum_k\eta(\lambda_k(X))\le\sum_j\eta(\operatorname{Re}X_{jj})$: the diagonal of
$X=U_X\diag(\lambda(X))\adj{U_X}$ gives $\operatorname{Re}X_{jj}=\sum_k\abs{(U_X)_{jk}}^2\lambda_k(X)$,
the matrix $(\abs{(U_X)_{jk}}^2)_{j,k}$ is doubly stochastic since $U_X$ and $\adj{U_X}$ are unitary,
and Jensen's inequality for the concave $\eta$ in each row, summed over $j$ with the column sums
equal to $1$, gives the inequality. Third, for a finite set $S$ and nonnegative $p_k$ ($k\in S$)
with $P=\sum_{k\in S}p_k$, $\sum_{k\in S}\eta(p_k)\le\eta(P)+P\ln\card S$: if $S=\emptyset$ both sides
vanish, and otherwise Jensen's inequality with the weights $1/\card S$ gives
$\sum_{k\in S}\eta(p_k)\le\card S\,\eta(P/\card S)=\eta(P)+P\ln\card S$.

Let $U=U_{N\adj N}$ and $X=\adj UM$. Then $\adj XX=\adj MM$, so $\ent{M\adj M}=\ent{X\adj X}$
(\cref{sec:matrix}). With $p_j=\operatorname{Re}(X\adj X)_{jj}=\sum_w\abs{X_{jw}}^2\ge0$, the second
fact gives $\ln2\cdot\ent{X\adj X}\le\sum_j\eta(p_j)$, and $\sum_jp_j=\fnrm X^2=\operatorname{Re}\tr(M\adj M)=1$.
Let $T=\{j\in\kappa:\lambda_j(N\adj N)\ne0\}$; then $\card T=\rank(N\adj N)=\rank N\le K$. For $j\notin T$
the row $j$ of $\adj UN$ vanishes, since $(\adj UN)\adj{(\adj UN)}=\diag(\lambda(N\adj N))$ and its
diagonal entries are the squared row norms. Hence for $j\notin T$ the row $j$ of $X$ equals the row
$j$ of $\adj U(M-N)$, so $P_2=\sum_{j\notin T}p_j\le\fnrm{\adj U(M-N)}^2=\fnrm{M-N}^2$; moreover
$0\le P_2\le1$ and $\sum_{j\in T}p_j=1-P_2$. The third fact for $T$ and for its complement $T'$ gives
\[
\sum_j\eta(p_j)\le\hb{P_2}+(1-P_2)\ln\card T+P_2\ln\card{T'}
\le\ln2+\ln K+\fnrm{M-N}^2\ln\card\kappa,
\]
using $\hb{P_2}=\eta(1-P_2)+\eta(P_2)\le\ln2$ and $0\le\ln\card T\le\ln K$ when $T\ne\emptyset$ (the
term vanishes otherwise). Dividing by $\ln2$ gives (a).

The middle expression of this display gives more. For every $R\in\N$ with $\rank N\le R$ there is a
real $p$ with $0\le p\le\fnrm{M-N}^2$ and
$\ent{M\adj M}\le\Hb p+(1-p)\lb R+p\lb(\card\kappa-R)$: enlarge $T$ to a set of $R$ coordinates when
$R<\card\kappa$, so that $\card{T'}=\card\kappa-R$, take all of $\kappa$ when $R\ge\card\kappa$, so that
$p=0$, and let $p$ be the mass outside that set. The additive constant $1$ of (a) cannot be lowered: for
every real $c<1$ there are $D\in\N$ and $M,N\in\C^{\nset D\times\nset D}$ with $\tr(M\adj M)=1$,
$\rank N\le1$, $\fnrm{M-N}^2=1/2$ and $\ent{M\adj M}=1+\frac12\lb(D-1)$, so that
$\lb1+\fnrm{M-N}^2\lb D+c<\ent{M\adj M}$; take $M\adj M$ diagonal with the entry $1/2$ once and
$1/(2(D-1))$ elsewhere, and $N$ the part of $M$ at the first entry.

(b) Apply (a) to $M=\mtz A\psi$ and $N=\mtz A{\sum_k\tens{u_k}}$, whose rows are indexed by $\Cf A$.
By \cref{sec:matrix}, $M\adj M=\rs A\psi$, $\tr(M\adj M)=\ip\psi\psi=1$ and, by linearity of the
matricisation, $\fnrm{M-N}=\nrm{\psi-\sum_k\tens{u_k}}$. Evaluating $\sum_k\tens{u_k}$ at $\glue yz$
gives $N=LR$, and $L$ has $K$ columns, so $\rank N\le K$.
\end{proof}

\subsection{Fidelity-type quantities}\label{sec:fidelity}

This subsection proves three inequalities for the eigenvector overlaps, affinities and Hellinger
distances of \cref{sec:defs}: the contraction inequality (\cref{lem:contraction}), the cross-term
inequality (\cref{lem:uhlmann}) and the Holevo inequality (\cref{lem:holevo}). They enter the
two-vector estimate \cref{lem:two-vector} and, through it, the one-site measurement inequality
\cref{prop:one-site}. Throughout, $\kappa$ is a finite set, and for Hermitian
$\rho,\sigma\in\C^{\kappa\times\kappa}$ the numbers $\lambda_j$, $\mu_l$ and $\ovl jl$ are those of
\cref{sec:defs}.

\begin{lemma}\label{lem:contraction}
A matrix $K\in\C^{\kappa\times\kappa}$ is a \emph{contraction} if $\nrm{Kv}\le\nrm v$ and
$\nrm{\adj Kv}\le\nrm v$ for every vector $v$ on $\kappa$. Let $K$ be a contraction,
$\tau_0,\dots,\tau_3\in\C^{\kappa\times\kappa}$ positive semidefinite with $\tr\tau_k=1$,
$\sigma\in\C^{\kappa\times\kappa}$ Hermitian, and $X\in\C^{\kappa\times\kappa}$ with
$2X=(\tau_0-\tau_2)-\mathrm i(\tau_1-\tau_3)$. Then
\[
\abs{\tr(KX)}\le\sum_{k=0}^3\dH{\tau_k}\sigma.
\]
\end{lemma}

\begin{proof}
For every $Z$ with rows indexed by $\kappa$, $\fnrm{KZ}\le\fnrm Z$, column by column; for every $Z$
with columns indexed by $\kappa$, $\fnrm{ZK}=\fnrm{\adj K\adj Z}\le\fnrm{\adj Z}=\fnrm Z$ by the same bound
for $\adj K$.

We first show $\abs{\tr(K(\rho-\sigma'))}\le2\dH\rho{\sigma'}$ for positive semidefinite
$\rho,\sigma'$ whose eigenvalues sum to $1$. Let $a=\sqrt\rho$ and $b=\sqrt{\sigma'}$. Then $aa=\rho$,
$bb=\sigma'$ and $\fnrm a^2=\sum_j\lambda_j(\rho)=1=\fnrm b^2$, so $\fnrm{a+b}\le2$. Since
$(a-b)(a+b)+(a+b)(a-b)=2(aa-bb)$,
\[
\tr(K(\rho-\sigma'))=\tfrac12\tr(K(a-b)(a+b))+\tfrac12\tr(K(a+b)(a-b)).
\]
By cyclicity and the Cauchy--Schwarz inequality for traces (\cref{sec:matrix}),
$\abs{\tr(K(a-b)(a+b))}=\abs{\tr((a+b)K(a-b))}\le\fnrm{(a+b)K}\fnrm{a-b}\le2\fnrm{a-b}$, and likewise
$\abs{\tr(K(a+b)(a-b))}\le\fnrm{K(a+b)}\fnrm{a-b}\le2\fnrm{a-b}$; and $\fnrm{a-b}=\dH\rho{\sigma'}$.

Now $\sum_j\lambda_j(\tau_k)=\operatorname{Re}\tr\tau_k=1$ (\cref{sec:matrix}), and this bound applied to
$2\tr(KX)=\tr(K(\tau_0-\tau_2))-\mathrm i\tr(K(\tau_1-\tau_3))$ gives
$\abs{\tr(KX)}\le\dH{\tau_0}{\tau_2}+\dH{\tau_1}{\tau_3}$. The Hellinger distance is the Frobenius
distance of the square roots, so it is symmetric and satisfies the triangle inequality; passing
through $\sigma$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:uhlmann}
Let $\alpha,\beta$ be finite sets. For all $M_1,M_2\in\C^{\alpha\times\beta}$ there is a contraction
$K\in\C^{\alpha\times\alpha}$ with
\[
\tr\bigl(KM_1\adj{M_2}\bigr)=\tr\Bigl(\sqrt{\adj{M_2}M_2}\,\sqrt{\adj{M_1}M_1}\Bigr).
\]
\end{lemma}

\begin{proof}
Let $g\colon\R\to\R$ be $g(x)=x^{-1/2}$ for $x>0$ and $g(x)=0$ for $x\le0$; then
$g(x)\,x\,g(x)=\ind{x>0}$ for real $x$, and $x\,g(x)=\sqrt x$ for $x\ge0$. For $M\in\C^{\alpha\times\beta}$
put $H=\adj MM$ and $G=Mg(H)$. Since $H$ is positive semidefinite, the functional calculus
(\cref{sec:matrix}) gives $\adj GG=g(H)Hg(H)=(x\mapsto\ind{x>0})(H)$ and $\adj MG=Hg(H)=\sqrt H$. With
$y=\adj{U_H}w$, $\ip w{\adj GGw}=\sum_k\ind{\lambda_k(H)>0}\abs{y_k}^2\le\nrm w^2$, so $\nrm{Gw}\le\nrm w$
for every vector $w$ on $\beta$. Then also $\nrm{\adj Gv}\le\nrm v$ for every $v$ on $\alpha$: for
$u=\adj Gv$, $\nrm u^2=\operatorname{Re}\ip v{Gu}\le\nrm v\nrm{Gu}\le\nrm v\nrm u$.

Let $H_i=\adj{M_i}M_i$, $G_i=M_ig(H_i)$ and $K=G_2\adj{G_1}$. For every $v$,
$\nrm{Kv}=\nrm{G_2(\adj{G_1}v)}\le\nrm{\adj{G_1}v}\le\nrm v$, and symmetrically
$\nrm{\adj Kv}=\nrm{G_1(\adj{G_2}v)}\le\nrm v$; so $K$ is a contraction. As
$\adj{G_1}M_1=g(H_1)H_1=\sqrt{H_1}$ and $\adj{M_2}G_2=\sqrt{H_2}$, cyclicity of the trace gives
\[
\tr(KM_1\adj{M_2})=\tr\bigl(G_2(\adj{G_1}M_1)\adj{M_2}\bigr)=\tr\bigl(\adj{M_2}G_2\sqrt{H_1}\bigr)
=\tr\bigl(\sqrt{H_2}\sqrt{H_1}\bigr).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:holevo}
Let $Z$ be a finite set, $\rho_z\in\C^{\kappa\times\kappa}$ ($z\in Z$) positive semidefinite with
$\tr\rho_z=1$, $p\colon Z\to\R$ with $p_z\ge0$ for all $z$ and $\sum_zp_z=1$, and
$\sigma\in\C^{\kappa\times\kappa}$ Hermitian with $\sum_zp_z\rho_z=\sigma$. Then
\[
\sum_zp_z\dH{\rho_z}\sigma^2\le\ln2\Bigl(\ent\sigma-\sum_zp_z\ent{\rho_z}\Bigr).
\]
\end{lemma}

\begin{proof}
We use the following consequences of the spectral decompositions of two Hermitian matrices
$\rho,\sigma'$, applied to the unitary $W=\adj{U_\rho}U_{\sigma'}$, for which $\ovl jl=\abs{W_{jl}}^2$
and $\adj{U_{\sigma'}}f(\rho)U_{\sigma'}=\adj W\diag(f(\lambda_j))W$. The overlaps are nonnegative with
all row and column sums $1$; $\tr(f(\rho)g(\sigma'))=\sum_{j,l}\ovl jlf(\lambda_j)g(\mu_l)$ for
$f,g\colon\R\to\R$; and $(\adj{U_{\sigma'}}\rho U_{\sigma'})_{ll}=\sum_j\ovl jl\lambda_j$. For positive
semidefinite $\rho,\sigma'$ the first two give $\fnrm{\sqrt\rho}^2=\sum_j\lambda_j$ and
$\dH\rho{\sigma'}^2=\sum_j\lambda_j+\sum_l\mu_l-2\aff\rho{\sigma'}$. Finally, for real $c,a,b\ge0$ such
that $b=0$ implies $ca=0$, $2ca-2c\sqrt a\sqrt b\le ca(\ln a-\ln b)$: both sides vanish if $a=0$, or if
$b=0$ and hence $c=0$, and for $a,b>0$ this is $\ln x\le x-1$ at $x=\sqrt b/\sqrt a$, multiplied by $ca$.
Hence, if $\sum_j\lambda_j=\sum_l\mu_l=1$ and $\ovl jl\lambda_j=0$ whenever $\mu_l=0$, then
$\dH\rho{\sigma'}^2=2-2\aff\rho{\sigma'}=\sum_{j,l}(2\ovl jl\lambda_j-2\ovl jl\sqrt{\lambda_j}\sqrt{\mu_l})
\le\relent\rho{\sigma'}$, by the scalar inequality with $c=\ovl jl$, $a=\lambda_j$, $b=\mu_l$ for each term.

The matrix $\sigma=\sum_zp_z\rho_z$ is positive semidefinite, and $\sum_j\lambda_j(\rho_z)=\operatorname{Re}\tr\rho_z=1$
(\cref{sec:matrix}). Let $\mu_l=\lambda_l(\sigma)$, let $\ovl jl^z$ be the eigenvector overlaps of $\rho_z$
and $\sigma$, and put $d_z(l)=\sum_j\ovl jl^z\lambda_j(\rho_z)\ge0$. Then
$\mu_l=(\adj{U_\sigma}\sigma U_\sigma)_{ll}=\sum_zp_zd_z(l)$. If $p_z>0$ and $\mu_l=0$, then $d_z(l)=0$, as
all terms of the sum are nonnegative, so $\ovl jl^z\lambda_j(\rho_z)=0$ for every $j$. By the row sums,
$\sum_l\mu_l=\sum_zp_z\sum_j\lambda_j(\rho_z)=1$. Hence, for $p_z>0$,
$\dH{\rho_z}\sigma^2\le\relent{\rho_z}\sigma$, and by the row sums again
\[
\relent{\rho_z}\sigma=\sum_j\lambda_j(\rho_z)\ln\lambda_j(\rho_z)-\sum_ld_z(l)\ln\mu_l.
\]
Averaging with the weights $p_z$, where $\sum_zp_zd_z(l)=\mu_l$, gives
$\sum_zp_z\dH{\rho_z}\sigma^2\le\sum_l\eta(\mu_l)-\sum_zp_z\sum_j\eta(\lambda_j(\rho_z))$, and
$\sum_k\eta(\lambda_k(Y))=\ln2\cdot\ent Y$ for Hermitian $Y$.
\end{proof}

\subsection{Strong subadditivity}\label{sec:ssa}

This subsection states strong subadditivity of the von Neumann entropy for positive semidefinite
Gram matrices (\cref{lem:ssa}); Lieb and Ruskai prove strong subadditivity of the quantum entropy
\cite{LiebRuskai1973}. \Cref{lem:site-entropy} translates it into inequalities between the entropies
of reduced states of a vector on sites; it is used for the entropy axioms of Choi states in
\cref{lem:choi-axioms}.

\begin{lemma}\label{lem:ssa}
Let $\alpha,\beta,\gamma,\delta$ be finite sets with $\alpha$ and $\gamma$ nonempty. For a finite set
$\kappa$ and $X\in\C^{(\kappa\times\gamma)\times(\kappa\times\gamma)}$ the partial trace over $\gamma$ is
$\operatorname{Tr}_\gamma X\in\C^{\kappa\times\kappa}$, $(\operatorname{Tr}_\gamma X)_{ij}=\sum_{c\in\gamma}X_{(i,c),(j,c)}$,
and for $\rho\in\C^{((\alpha\times\beta)\times\gamma)\times((\alpha\times\beta)\times\gamma)}$ the partial trace over
$\alpha$ is $\operatorname{Tr}_\alpha\rho\in\C^{(\beta\times\gamma)\times(\beta\times\gamma)}$,
$(\operatorname{Tr}_\alpha\rho)_{(b,c),(b',c')}=\sum_{a\in\alpha}\rho_{((a,b),c),((a,b'),c')}$; thus
$\operatorname{Tr}_\gamma\rho\in\C^{(\alpha\times\beta)\times(\alpha\times\beta)}$ and
$\operatorname{Tr}_\gamma\operatorname{Tr}_\alpha\rho\in\C^{\beta\times\beta}$. Let
$N\in\C^{((\alpha\times\beta)\times\gamma)\times\delta}$ and $\rho=N\adj N$.
Then
\[
\ent\rho+\ent{\operatorname{Tr}_\gamma\operatorname{Tr}_\alpha\rho}\le\ent{\operatorname{Tr}_\gamma\rho}+\ent{\operatorname{Tr}_\alpha\rho}.
\]
\end{lemma}

\begin{lemma}\label{lem:site-entropy}
Let $(\iota,D)$ be a site set with $D_i>0$ for every $i$, let $\psi$ be a vector on the sites and
$T_1,T_2\subseteq\iota$.
\begin{enumerate}[label=(\alph*)]
\item $\ent{\rs{T_1\cup T_2}\psi}+\ent{\rs{T_1\cap T_2}\psi}\le\ent{\rs{T_1}\psi}+\ent{\rs{T_2}\psi}$ and
  $\ent{\rs{T_1\setminus T_2}\psi}+\ent{\rs{T_2\setminus T_1}\psi}\le\ent{\rs{T_1}\psi}+\ent{\rs{T_2}\psi}$.
\item If $\ip\psi\psi=1$, then $\ent{\rs{T_1\cup T_2}\psi}\le\ent{\rs{T_1}\psi}+\ent{\rs{T_2}\psi}$, and, if $T_1\cap T_2=\emptyset$,
  $\ent{\rs{T_1}\psi}\le\ent{\rs{T_1\cup T_2}\psi}+\ent{\rs{T_2}\psi}$.
\item If $\ip\psi\psi=1$, then
  $\ent{\rs{T_1\mathbin\triangle T_2}\psi}\le\ent{\rs{T_1}\psi}+\ent{\rs{T_2}\psi}$ and
  $\ent{\rs{T_1}\psi}\le2\avE\psi$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $\alpha=\Cf{T_1\setminus T_2}$, $\beta=\Cf{T_1\cap T_2}$, $\gamma=\Cf{T_2\setminus T_1}$ and
$\delta=\Cf{(T_1\cup T_2)^c}$; $\alpha$ and $\gamma$ are nonempty since $D_i>0$. Through the gluing bijection
$((\alpha\times\beta)\times\gamma)\times\delta\to\Omega$ (\cref{sec:matrix}), $\psi$ becomes a matrix
$N\in\C^{((\alpha\times\beta)\times\gamma)\times\delta}$. Directly from the definition of the partial traces, for
$\rho=N\adj N$ the matrices $\rho$, $\operatorname{Tr}_\gamma\rho$, $\operatorname{Tr}_\alpha\rho$ and
$\operatorname{Tr}_\gamma\operatorname{Tr}_\alpha\rho$ are the Gram matrices $M\adj M$ of the reshapings $M$ of $N$
whose rows are the configurations on $T_1\cup T_2$, $T_1$, $T_2$ and $T_1\cap T_2$; up to the relabelling of
rows and columns by gluing bijections, which does not change the entropy (\cref{sec:matrix}), these are the
corresponding reduced states of $\psi$, and \cref{lem:ssa} gives the first inequality. The second is the first
for $T_1$ and $T_2^c$, since $T_1\cup T_2^c=(T_2\setminus T_1)^c$ and $T_1\cap T_2^c=T_1\setminus T_2$, combined
with the equality of the entropies on a set and on its complement (\cref{sec:matrix}).

(b) The first inequality follows from the first of (a) and $\ent{\rs{T_1\cap T_2}\psi}\ge0$. For disjoint
$T_1,T_2$, apply it to $T_2$ and $(T_1\cup T_2)^c$, whose union is $T_1^c$, and pass to complements.

(c) Since $T_1\mathbin\triangle T_2=(T_1\setminus T_2)\cup(T_2\setminus T_1)$, the first inequality
follows from the first of (b) and the second of (a). Applied to $B$ and $T_1\mathbin\triangle B$, whose
symmetric difference is $T_1$, it gives
$\ent{\rs{T_1}\psi}\le\ent{\rs B\psi}+\ent{\rs{T_1\mathbin\triangle B}\psi}$ for every
$B\subseteq\iota$; averaging over the $2^{\card\iota}$ sets $B$, and using that
$B\mapsto T_1\mathbin\triangle B$ is a bijection of the subsets of $\iota$, gives
$\ent{\rs{T_1}\psi}\le2\avE\psi$.
\end{proof}

\section{One-site measurement and adaptive approximation}\label{sec:measurement}\label{sec:adaptive}

The first four subsections prove the inequality on which the proof of \cref{thm:basis} rests
(\cref{prop:one-site}): for a unit vector $\psi$ on the sites $\nset{m+1}$ there is an orthonormal
basis of site $0$ such that the probability of one outcome is close to $1$ unless measuring site $0$
in this basis lowers the mean cut entropy, in expectation over the outcomes, by a
fixed fraction of the deficit.

\subsection{Peeling off site 0}\label{sec:measurement-peel}

\label{sec:defs-measurement}
\begin{definition}\label{def:measurement}
Let $m\in\N$ and let $D\colon\nset{m+1}\to\N$ be site dimensions on $\nset{m+1}$; the sites
$1,\dots,m$ form the site set $\nset m$ with dimensions $i\mapsto D_{i+1}$, with configurations
$\Omega'=\prod_{i\in\nset m}\nset{D_{i+1}}$. For $x\in\nset{D_0}$ and $w\in\Omega'$, $(x,w)\in\Omega$ is
the configuration with value $x$ at site $0$ and value $w_i$ at site $i+1$. Let $\psi$ be a vector
on the sites $\nset{m+1}$.
\begin{enumerate}[label=(\alph*)]
\item For $x\in\nset{D_0}$, the \emph{slice} $\slice\psi x$ is the vector $w\mapsto\psi(x,w)$ on
  $\Omega'$.
\item For $B\in\C^{\nset{D_0}\times\nset{D_0}}$ and $z\in\nset{D_0}$, the
  \emph{post-measurement vector} is the vector on $\Omega'$
  \[
  \postv\psi Bz(w)=\sum_{x\in\nset{D_0}}\conj{B_{xz}}\,\psi(x,w),
  \]
  and the \emph{outcome weight} is the real number $\prob\psi Bz$, the real part of
  $\ip{\postv\psi Bz}{\postv\psi Bz}$. Outcome weights are nonnegative, and if $\ip\psi\psi=1$
  and $B\adj B=1$ they sum to $1$ (\cref{lem:peel}(c)), so that they are outcome probabilities.
\item For a finite set $\kappa$ and a vector $y$ on $\kappa$, the \emph{normalised vector} is
  $\nv y=t^{-1}y$ with $t=\sqrt{\operatorname{Re}\ip yy}$; thus $\nv y=0$ if $y=0$.
\end{enumerate}
\end{definition}

Vectors on $\Omega'$ are vectors on the site set $\nset m$ with site dimensions $i\mapsto D_{i+1}$, and
their reduced states, configurations $\Cf A$ and mean cut entropy refer to this site set. For
$A\subseteq\nset m$ we write $A+1=\{i+1:i\in A\}\subseteq\nset{m+1}$, and $r_A\colon\Cf{A+1}\to\Cf A$ is
the map with $r_A(y)_i=y_{i+1}$; here $\Cf{A+1}$ refers to the site set $\nset{m+1}$ with dimensions
$D$. For a vector $y$ on a site set and a set $A$ of its sites, the \emph{normalised reduced state} is
$\widehat\rho_A(y)=(\operatorname{Re}\ip yy)^{-1}\rs Ay$, with $0^{-1}=0$, so that
$\widehat\rho_A(0)=0$.

\begin{lemma}\label{lem:peel}
Let $m\in\N$, $D\colon\nset{m+1}\to\N$ and let $\psi$ be a vector on the sites $\nset{m+1}$.
\begin{enumerate}[label=(\alph*)]
\item For every $A\subseteq\nset m$ the map $r_A$ is a bijection, and for all $y,y'\in\Cf{A+1}$
  \[
  \rs{A+1}\psi_{yy'}=\sum_{x\in\nset{D_0}}\rs A{\slice\psi x}_{r_A(y)\,r_A(y')}.
  \]
\item $\displaystyle\avE\psi=\frac1{2^m}\sum_{A\subseteq\nset m}\ent{\rs{A+1}\psi}$.
\item If $B\in\C^{\nset{D_0}\times\nset{D_0}}$ satisfies $B\adj B=1$, then for every
  $A\subseteq\nset m$
  \[
  \sum_{z\in\nset{D_0}}\rs A{\postv\psi Bz}=\sum_{x\in\nset{D_0}}\rs A{\slice\psi x}.
  \]
  Moreover $\sum_{x\in\nset{D_0}}\ip{\slice\psi x}{\slice\psi x}=\ip\psi\psi$, and if $\ip\psi\psi=1$
  and $B\adj B=1$, then $\sum_{z\in\nset{D_0}}\prob\psi Bz=1$.
\item For every site set $(\iota,D')$, every vector $y$ on its sites and every $A\subseteq\iota$, $\rs A{\nv y}=\widehat\rho_A(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $0\notin A+1$ and $i+1\in A+1$ if and only if $i\in A$, $r_A$ is a bijection, and the
complement of $A+1$ consists of $0$ and the sites $i+1$ with $i\notin A$. So the sum over its
configurations in the definition of $\rs{A+1}\psi_{yy'}$ is a sum over $x\in\nset{D_0}$ and
$v\in\Cf{\nset m\setminus A}$ of $\psi(x,\glue{r_A(y)}v)\,\conj{\psi(x,\glue{r_A(y')}v)}$, which is the
right side.

(b) The subsets of $\nset{m+1}$ are the sets $A+1$ and their complements, each once. Complementary
reduced states have the same entropy (\cref{sec:matrix}), so every $A\subseteq\nset m$ contributes
$2\ent{\rs{A+1}\psi}$ to the $2^{m+1}$ terms of $\avE\psi$.

(c) In the entry $(y,y')$ of the left side, $\sum_z\conj{B_{xz}}B_{x'z}=(B\adj B)_{x'x}=\ind{x=x'}$
collapses the sum over $z$ to the entry of the right side. The second identity splits the sum over
$\Omega=\nset{D_0}\times\Omega'$; the third is the trace of the first with $A=\emptyset$, together with the second and $\ip\psi\psi=1$,
since $\prob\psi Bz$ is the real part of $\ip{\postv\psi Bz}{\postv\psi Bz}=\tr\rs\emptyset{\postv\psi Bz}$ (\cref{sec:matrix}).

(d) Let $t=\sqrt{\operatorname{Re}\ip yy}$. Then $\rs A{t^{-1}y}=t^{-2}\rs Ay$ (\cref{sec:matrix}), and
$t^{-2}=(\operatorname{Re}\ip yy)^{-1}$ because $\operatorname{Re}\ip yy\ge0$.
\end{proof}

\subsection{Two orthonormal vectors}\label{sec:measurement-pair}

In the core of the proof, \cref{lem:two-vector}, two orthonormal vectors $v_1,v_2$ with weights
$s^2,t^2$ are measured in one of five bases of $\C^2$. We first obtain a lower bound summed over five
candidate measurements and complementary cuts. Averaging over cuts then selects one measurement for
the pair, independent of the cut.

\begin{definition}\label{def:measurement-pair}
Let $s,t\in\R$. Let $\beta$ range over the five-element set $\{\ast,0,1,2,3\}$, and put
\[
C_\ast(s,t)=1,\qquad
C_k(s,t)=\begin{pmatrix}t&s\\ i^k s&-i^k t\end{pmatrix}\quad(k\in\nset4),
\]
matrices in $\C^{\nset2\times\nset2}$ with rows and columns indexed by $\nset2$, and
\[
w^{s,t}_\ast=(s^2,\,t^2),\qquad w^{s,t}_k=(2s^2t^2,\,s^4+t^4)\quad(k\in\nset4),
\]
functions on $\nset2$. Let $(\iota,D)$ be a site set and $v_1,v_2$ vectors on its sites. For
$C\in\C^{\nset2\times\nset2}$ and $a\in\nset2$ the \emph{outcome vector} is
\[
o_a(C)=\conj{C_{0a}}\,s\,v_1+\conj{C_{1a}}\,t\,v_2,
\]
and for $A\subseteq\iota$ the \emph{mixture} is $\sigma_A=s^2\rs A{v_1}+t^2\rs A{v_2}$. For
$A\subseteq\iota$ put, with $o_a=o_a(C_\beta(s,t))$,
\begin{align*}
\theta_\beta(A)&=\sum_{a\in\nset2}w^{s,t}_\beta(a)\,\dH{\widehat\rho_A(o_a)}{\sigma_A}^2,\\
\chi_\beta(A)&=\ent{\sigma_A}-\sum_{a\in\nset2}w^{s,t}_\beta(a)\,\ent{\widehat\rho_A(o_a)}.
\end{align*}
The Hellinger distance is defined because $\widehat\rho_A(o_a)$ and $\sigma_A$ are positive
semidefinite (\cref{lem:two-vector}(a)). When the data have to be named we write
$\theta^{s,t}_\beta(v_1,v_2;A)$ and $\chi^{s,t}_\beta(v_1,v_2;A)$.
\end{definition}

\begin{lemma}\label{lem:two-vector}
Let $(\iota,D)$ be a site set and let $s,t\in\R$.
\begin{enumerate}[label=(\alph*)]
\item For all vectors $y,u$ on the sites, every $c\in\C$ and every $A\subseteq\iota$:
  $\ip yy=\operatorname{Re}\ip yy\ge0$; $\widehat\rho_A(y)$ is positive semidefinite; if $\operatorname{Re}\ip yy\ne0$, then $\tr\widehat\rho_A(y)=1$ and
  $(\operatorname{Re}\ip yy)\,\widehat\rho_A(y)=\rs Ay$; $\ip{cu}{cu}=\abs c^2\operatorname{Re}\ip uu$;
  if $c\ne0$, then $\widehat\rho_A(cu)=\widehat\rho_A(u)$; if $\ip uu=1$, then
  $\widehat\rho_A(u)=\rs Au$. For all $v_1,v_2$ the mixture $\sigma_A$ is positive semidefinite.
\item For every $\beta$ and $a\in\nset2$, $w^{s,t}_\beta(a)\ge0$, and $w^{s,t}_\beta(a)>0$ if $s>0$
  and $t>0$. If $s^2+t^2=1$, then $C_\beta(s,t)\adj{C_\beta(s,t)}=1$,
  $\sum_{a\in\nset2}w^{s,t}_\beta(a)=1$, and there is $a\in\nset2$ with
  $s^2-t^2\le w^{s,t}_\beta(a)$. For all vectors $v_1,v_2$ on the sites, every $\beta$ and every
  $A\subseteq\iota$, $\theta_\beta(A)\ge0$.
\item For all vectors $v_1,v_2$, every $C\in\C^{\nset2\times\nset2}$ with $C\adj C=1$ and every
  $A\subseteq\iota$, $\sum_{a\in\nset2}\rs A{o_a(C)}=\sigma_A$. Moreover
  $o_0(C_\ast(s,t))=s\,v_1$ and $o_1(C_\ast(s,t))=t\,v_2$.
\item Let $v_1,v_2$ satisfy $\ip{v_1}{v_1}=\ip{v_2}{v_2}=1$ and $\ip{v_2}{v_1}=0$. Then for every
  $\beta$ and $a$, $\ip{o_a}{o_a}=w^{s,t}_\beta(a)$ with $o_a=o_a(C_\beta(s,t))$. If moreover $s>0$
  and $t>0$, then for every $k\in\nset4$ and $A\subseteq\iota$, with $M_j=\mtz A{v_j}$,
  \[
  \widehat\rho_A\bigl(o_0(C_k(s,t))\bigr)=\tfrac12\rs A{v_1}+\tfrac12\rs A{v_2}
  +\tfrac{i^k}2\,M_1\adj{M_2}+\tfrac{\conj{i^k}}2\,M_2\adj{M_1}.
  \]
\item For all vectors $v,w$ on the sites and every $A\subseteq\iota$,
  $\aff{\rs{\iota\setminus A}v}{\rs{\iota\setminus A}w}
  =\aff{\adj{\mtz Av}\mtz Av}{\adj{\mtz Aw}\mtz Aw}$.
\item Let $v_1,v_2$ be as in (d), $s>0$, $t>0$ and $s^2+t^2=1$. Then for every $\beta$ and every
  $A\subseteq\iota$
  \[
  \theta_\beta(A)\le\ln2\cdot\chi_\beta(A),
  \]
  for every $A\subseteq\iota$
  \[
  \frac{s^2t^2}9\le\sum_{\beta\in\{\ast,0,1,2,3\}}\bigl(\theta_\beta(A)+\theta_\beta(\iota\setminus A)\bigr),
  \]
  and there is $\beta$ with
  \[
  \frac{2^{\card\iota}s^2t^2}{90}\le\ln2\sum_{A\subseteq\iota}\chi_\beta(A).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\ip yy=\sum_k\abs{y_k}^2$, and $\rs Ay$ is positive semidefinite with trace $\ip yy$
(\cref{sec:matrix}); the claims on $cu$ follow from $\rs A{cu}=\abs c^2\rs Au$ (\cref{sec:matrix}),
and $\sigma_A$ is a nonnegative combination of positive semidefinite matrices.

(b) The weights are squares, sums or products of squares, hence positive if $s,t>0$. Let $s^2+t^2=1$. Then
$C_k\adj{C_k}=1$ is a direct computation with $\abs{i^k}=1$, $2s^2t^2+s^4+t^4=(s^2+t^2)^2=1$, and the
outcome $a=0$ for $\beta=\ast$ and $a=1$ for $\beta=k$ has $s^2-t^2\le w^{s,t}_\beta(a)$, since
$s^2-t^2=s^4-t^4$. Each $\theta_\beta(A)$ is a sum of nonnegative weights times squares.

(c) By \cref{sec:matrix}, with $M_j=\mtz A{v_j}$,
\[
\rs A{\alpha v_1+\gamma v_2}=\abs\alpha^2\rs A{v_1}+\abs\gamma^2\rs A{v_2}
+\alpha\conj\gamma\,M_1\adj{M_2}+\conj\alpha\gamma\,M_2\adj{M_1}\qquad(\alpha,\gamma\in\C).
\]
For $o_a(C)$, $\alpha_a=\conj{C_{0a}}s$ and $\gamma_a=\conj{C_{1a}}t$, and the orthonormality of the rows of
$C$ gives $\sum_a\abs{\alpha_a}^2=s^2$, $\sum_a\abs{\gamma_a}^2=t^2$ and $\sum_a\alpha_a\conj{\gamma_a}=0$.

(d) For orthonormal $v_1,v_2$ the squared norm of $\alpha v_1+\gamma v_2$ is $\abs\alpha^2+\abs\gamma^2$;
with $o_0(C_k)=ts\,v_1+\conj{i^k}st\,v_2$ and $o_1(C_k)=s^2v_1-\conj{i^k}t^2v_2$ this gives the weights,
and the expansion of (c) for $o_0(C_k)$, divided by $2s^2t^2$, gives the formula.

(e) By \cref{sec:matrix}, $\rs{\iota\setminus A}v=(\adj{\mtz Av}\mtz Av)^{\mathsf T}$ up to the
relabelling of rows and columns that identifies $\Cf{\iota\setminus A}$ with the configurations on the
complement of $A$, and likewise for $w$. The affinity is unchanged by such a relabelling $e$ of both
arguments: by the trace formula for the overlaps, $\aff XY=\operatorname{Re}\tr(\sqrt X\sqrt Y)$ for
Hermitian $X,Y$; the functional calculus commutes with the relabelling,
$\sqrt{X_{e,e}}=(\sqrt X)_{e,e}$; and $\tr Z_{e,e}=\tr Z$. It is also unchanged by transposition of
both arguments: the functional calculus commutes with transposition,
$\sqrt{X^{\mathsf T}}=(\sqrt X)^{\mathsf T}$, and
$\tr\bigl((\sqrt X)^{\mathsf T}(\sqrt Y)^{\mathsf T}\bigr)=\tr\bigl((\sqrt Y\sqrt X)^{\mathsf T}\bigr)=\tr(\sqrt X\sqrt Y)$.

(f) For the first inequality, by (b) and (d) every outcome $o_a=o_a(C_\beta)$ has $\operatorname{Re}\ip{o_a}{o_a}=w_\beta(a)>0$,
so by (a) the matrices $\widehat\rho_A(o_a)$ are positive semidefinite of trace $1$, and
$\sum_aw_\beta(a)\widehat\rho_A(o_a)=\sum_a\rs A{o_a}=\sigma_A$ by (a) and (c), as $C_\beta$ is
unitary by (b). The weights are nonnegative with sum $1$ by (b), so the Holevo inequality \cref{lem:holevo} gives
$\theta_\beta(A)\le\ln2\,\chi_\beta(A)$.

For the second inequality fix $A$, let $\rho_j=\rs{\iota\setminus A}{v_j}$ for $j=1,2$, and
$\delta=\dH{\rho_1}{\rho_2}^2$. All terms $\theta_\beta(\cdot)$ are nonnegative, so it suffices to
bound one group of them from below.

Case $\delta\ge1/9$. By (c), $o_0(C_\ast)=sv_1$ and $o_1(C_\ast)=tv_2$, and by (a) with $s,t\ne0$ and
$\ip{v_j}{v_j}=1$, $\widehat\rho_{\iota\setminus A}(o_0)=\rho_1$ and $\widehat\rho_{\iota\setminus A}(o_1)=\rho_2$.
With $\sigma=\sigma_{\iota\setminus A}$, $y_1=\dH{\rho_1}\sigma$, $y_2=\dH{\rho_2}\sigma$, the triangle
inequality and symmetry of $d_{\mathrm H}$ (the Frobenius distance of the square roots) and the
inequality $ab(y_1+y_2)^2\le ay_1^2+by_2^2$ for real $a+b=1$, which holds since the difference of the
two sides is $(ay_1-by_2)^2$, applied with $a=s^2$, $b=t^2$, give
\[
\frac{s^2t^2}9\le s^2t^2\delta\le s^2t^2(y_1+y_2)^2\le s^2y_1^2+t^2y_2^2=\theta_\ast(\iota\setminus A).
\]

Case $\delta<1/9$. Now measuring in the basis of the branches may separate nothing on
$\iota\setminus A$; but the branches purify nearly equal states on $\iota\setminus A$, so by the
cross-term inequality a contraction on $A$ carries one nearly onto the other, and their cross term
$M_1\adj{M_2}$ on $A$ is large. By (d) the normalised reduced state on $A$ of the first outcome of
$C_k$ is $\tfrac12\rs A{v_1}+\tfrac12\rs A{v_2}$ plus this cross term with phase $i^k$ and its adjoint, so the
differences of the four states recover the cross term, and one of these four states is far from $\sigma_A$. In detail: the traces of $\rho_1,\rho_2$ are $1$, so their eigenvalues sum to $1$ and
$\delta=\sum_j\lambda_j(\rho_1)+\sum_l\lambda_l(\rho_2)-2\aff{\rho_1}{\rho_2}=2-2\aff{\rho_1}{\rho_2}$, by the
trace formula for the overlaps; and by (e), with $M_j=\mtz A{v_j}$,
$\aff{\rho_1}{\rho_2}=\aff{\adj{M_1}M_1}{\adj{M_2}M_2}$. By \cref{lem:uhlmann} there is a contraction $K$
with $\tr(KM_1\adj{M_2})=\tr\bigl(\sqrt{\adj{M_2}M_2}\sqrt{\adj{M_1}M_1}\bigr)$. Since
$\aff XY=\operatorname{Re}\tr(\sqrt X\sqrt Y)$ (proof of (e)) and the trace is cyclic,
\[
1-\tfrac\delta2=\aff{\adj{M_1}M_1}{\adj{M_2}M_2}\le\abs{\tr(KM_1\adj{M_2})}.
\]
Let $\tau_k=\widehat\rho_A(o_0(C_k))$ for $k\in\nset4$; these are positive semidefinite of trace $1$.
By (d), with the values $i^0=1$, $i^1=i$, $i^2=-1$, $i^3=-i$,
\[
\tau_0-\tau_2=M_1\adj{M_2}+M_2\adj{M_1},\qquad
\tau_1-\tau_3=i\,M_1\adj{M_2}-i\,M_2\adj{M_1},
\]
so $2M_1\adj{M_2}=(\tau_0-\tau_2)-i(\tau_1-\tau_3)$. By the contraction inequality \cref{lem:contraction}, applied with the
Hermitian matrix $\sigma_A$, $\abs{\tr(KM_1\adj{M_2})}\le\sum_kH_k$ with $H_k=\dH{\tau_k}{\sigma_A}$.
Hence $17/18<1-\delta/2\le H_0+H_1+H_2+H_3$, and since
$(H_0+H_1+H_2+H_3)^2\le4\sum_kH_k^2$ we get $\sum_kH_k^2\ge(17/18)^2/4\ge1/18$. The term $a=0$ of
$\theta_k(A)$ is $2s^2t^2H_k^2$, so
\[
\sum_{k\in\nset4}\theta_k(A)\ge2s^2t^2\sum_kH_k^2\ge\frac{s^2t^2}9.
\]

For the last inequality sum the second over all $A\subseteq\iota$; since $A\mapsto\iota\setminus A$ is a
bijection of the subsets of $\iota$, and by the first inequality,
\[
\frac{2^{\card\iota}s^2t^2}9\le2\sum_\beta\sum_{A\subseteq\iota}\theta_\beta(A)
\le2\ln2\sum_\beta\sum_{A\subseteq\iota}\chi_\beta(A),
\]
so one of the five values of $\beta$ has $\ln2\sum_A\chi_\beta(A)\ge2^{\card\iota}s^2t^2/90$.
This is where the measurement becomes independent of the cut. Site $0$ is measured once, in one basis,
for all cuts at the same time, while the case distinction above picks $\beta=\ast$ or one of the
$\beta\in\nset4$ according to the cut. The second inequality is therefore stated for the sum over all
five $\beta$, and for $A$ together with its complement, since the case distinction is made on the
complement; summing it over all $A$ counts every cut twice, and only after this sum is one $\beta$
chosen, at the cost of the factor $1/5$.
\end{proof}

\subsection{Pairing Schmidt vectors}\label{sec:measurement-schmidt}

In this subsection $m$, $D$ and $\psi$ are as in \cref{def:measurement}, and $G=\lfloor D_0/2\rfloor$.
The \emph{site marginal} of $\psi$ is $\varrho=N\adj N$, where $N\in\C^{\nset{D_0}\times\Omega'}$,
$N_{xw}=\psi(x,w)$. Let $\lambda_0\ge\lambda_1\ge\dots\ge\lambda_{D_0-1}$ be the eigenvalues of $\varrho$
in decreasing order and $u_0,\dots,u_{D_0-1}$ the columns of $U_\varrho$ in the same order (the order
given by the permutation \texttt{Tuple.sort} of Mathlib applied to the negated eigenvalues), and put
$\lambda_j=0$ for $j\ge D_0$. For a vector $v$ on $\nset{D_0}$, $\psi[v]$ is the vector on $\Omega'$
with $\psi[v](w)=\sum_x\conj{v_x}\psi(x,w)$. The \emph{Schmidt vectors} of $\psi$ across site $0$ are
$\varphi_j=\psi[u_j]$, and the \emph{normalised Schmidt vectors} are
$b_j=(\sqrt{\lambda_j})^{-1}\varphi_j$, $j\in\nset{D_0}$. They are grouped in consecutive pairs
$(\varphi_{2g},\varphi_{2g+1})$, $g\in\nset G$; when $D_0$ is odd, $\varphi_{D_0-1}$ is unpaired.

For a family $C=(C_g)_{g\in\nset G}$ of matrices in $\C^{\nset2\times\nset2}$, the \emph{composite
basis} $B(C)\in\C^{\nset{D_0}\times\nset{D_0}}$ has the columns
\[
B(C)_{\cdot,2g+a}=\sum_{e\in\nset2}(C_g)_{ea}\,u_{2g+e}\quad(g\in\nset G,\ a\in\nset2),\qquad
B(C)_{\cdot,D_0-1}=u_{D_0-1}\ \text{if $D_0$ is odd};
\]
it is the matrix of the sorted eigenvectors of $\varrho$ multiplied by the block diagonal matrix with
the block $C_g$ on the $g$-th pair and $1$ on the unpaired eigenvector. For $j\in\nset{D_0}$ let
$y_j=\postv\psi{B(C)}j$ and $\mu_j=\operatorname{Re}\ip{y_j}{y_j}$ be the outcome vectors and weights.
For $g\in\nset G$ the \emph{group weight} is $P_g=\lambda_{2g}+\lambda_{2g+1}$, the \emph{group
coefficients} are $s_{g,a}=\sqrt{\lambda_{2g+a}}/\sqrt{P_g}$, and the \emph{group Holevo quantity} on
$A\subseteq\nset m$ is, with $P=\mu_{2g}+\mu_{2g+1}$,
\[
\chi^C_g(A)=P\,\ent{P^{-1}\textstyle\sum_{a\in\nset2}\rs A{y_{2g+a}}}
-\textstyle\sum_{a\in\nset2}\mu_{2g+a}\,\ent{\widehat\rho_A(y_{2g+a})}.
\]
For $\beta\in\{\ast,0,1,2,3\}$ we write $C_{g,\beta}=C_\beta(s_{g,0},s_{g,1})$ and
$w_{g,\beta}=w^{s_{g,0},s_{g,1}}_\beta$ (\cref{def:measurement-pair}). Measuring site $0$ in $B(C)$
splits into one two-dimensional measurement for each pair, to which \cref{sec:measurement-pair}
applies when $\lambda_{2g+1}>0$ (\cref{lem:pairing}(c)), and, when $D_0$ is odd, the unpaired outcome,
whose post-measurement vector is the last Schmidt vector (\cref{lem:pairing}(b)).

\begin{lemma}\label{lem:pairing}
Let $m\in\N$, $D\colon\nset{m+1}\to\N$, let $\psi$ be a vector on the sites $\nset{m+1}$, and let
$C=(C_g)_{g\in\nset G}$ be a family of matrices in $\C^{\nset2\times\nset2}$; the notation is that above.
\begin{enumerate}[label=(\alph*)]
\item $\varrho$ is positive semidefinite with $\tr\varrho=\ip\psi\psi$, $\lambda_j\ge0$ for all $j$,
  and $j\mapsto\lambda_j$ is antitone on $\N$. For $j,j'\in\nset{D_0}$,
  $\ip{\varphi_{j'}}{\varphi_j}=\ind{j=j'}\lambda_j$, and $\ip{b_{j'}}{b_j}=\ind{j=j'}$ if $\lambda_j>0$.
  If $\ip\psi\psi=1$, then $\sum_{j<D_0}\lambda_j=1$.
\item If $C_g\adj{C_g}=1$ for every $g$, then $B(C)\adj{B(C)}=1$. For all $C$,
  $y_{2g+a}=\conj{(C_g)_{0a}}\varphi_{2g}+\conj{(C_g)_{1a}}\varphi_{2g+1}$, and $y_{D_0-1}=\varphi_{D_0-1}$
  if $D_0$ is odd.
\item Let $g\in\nset G$ with $\lambda_{2g+1}>0$. Then $s_{g,0},s_{g,1}>0$, $s_{g,0}^2+s_{g,1}^2=1$,
  $b_{2g},b_{2g+1}$ are orthonormal, and $y_{2g+a}=\sqrt{P_g}\,o_a(C_g)$ for $a\in\nset2$, where $o_a$ is
  the outcome vector of \cref{def:measurement-pair} for $s=s_{g,0}$, $t=s_{g,1}$, $v_1=b_{2g}$,
  $v_2=b_{2g+1}$. If moreover $C_g=C_{g,\beta}$, then $\mu_{2g+a}=P_g\,w_{g,\beta}(a)$ and
  $\chi^C_g(A)=P_g\,\chi^{s_{g,0},s_{g,1}}_\beta(b_{2g},b_{2g+1};A)$ for every $A\subseteq\nset m$.
\item $\chi^C_g(A)\ge0$ for all $g$ and $A$. If $\ip\psi\psi=1$ and $C_g\adj{C_g}=1$ for every $g$,
  then with $B=B(C)$, for every $A\subseteq\nset m$,
  \[
  \sum_g\chi^C_g(A)\le\ent{\textstyle\sum_z\rs A{\postv\psi Bz}}
  -\textstyle\sum_z\prob\psi Bz\,\ent{\widehat\rho_A(\postv\psi Bz)}.
  \]
\item For every $g\in\nset G$ there is $\beta\in\{\ast,0,1,2,3\}$ such that $C_{g,\beta}\adj{C_{g,\beta}}=1$,
  $\beta=\ast$ if $\lambda_{2g+1}=0$, and every family $C$ with $C_g=C_{g,\beta}$ satisfies
  \[
  \frac{2^m\lambda_{2g+1}}{180}\le\ln2\sum_{A\subseteq\nset m}\chi^C_g(A).
  \]
\item For every $k\in\N$, $\sum_{j<2k}\lambda_{j+1}\le2\sum_{g<k}\lambda_{2g+1}$. If $\ip\psi\psi=1$ and
  $D_0\ge1$, then $\lambda_0\le1$ and $1-\lambda_0\le2\sum_{g\in\nset G}\lambda_{2g+1}$; if $\ip\psi\psi=1$
  and $D_0\ge2$, then $\lambda_0+\lambda_1\le1$.
\item If $\ip\psi\psi=1$ and $D_0\ge1$, there are a family $C$ with $C_g\adj{C_g}=1$ for every $g$ and an
  outcome $j\in\nset{D_0}$ with
  \[
  \frac{2^m(1-\lambda_0)}{360}\le\ln2\sum_{A\subseteq\nset m}\sum_g\chi^C_g(A)\quad\text{and}\quad
  1-\mu_j\le2(1-\lambda_0).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\varrho=N\adj N$ is positive semidefinite with trace $\sum_{x,w}\abs{\psi(x,w)}^2=\ip\psi\psi$, so its
eigenvalues are nonnegative; the sorting permutation orders them decreasingly, and $\lambda_j=0$ for
$j\ge D_0$, so $j\mapsto\lambda_j$ is antitone on $\N$. As a row vector $\psi[v]=\adj vN$, so
$\psi[\sum_cv_c\alpha_c]=\sum_c\conj{\alpha_c}\psi[v_c]$ for finite families and
$\ip{\psi[v]}{\psi[v']}=\ip{v'}{\varrho v}$. Hence $\ip{\varphi_{j'}}{\varphi_j}=\ip{u_j}{\varrho u_{j'}}$, which
is $\ind{j=j'}\lambda_j$ because $\adj{U_\varrho}\varrho U_\varrho$ is the diagonal matrix of the eigenvalues
(\cref{sec:matrix}) and the sorting permutation is injective. For the normalised vectors,
$\ip{b_{j'}}{b_j}=(\sqrt{\lambda_{j'}})^{-1}(\sqrt{\lambda_j})^{-1}\ip{\varphi_{j'}}{\varphi_j}$. If $j'=j$,
divide by the positive eigenvalue. If $j'\ne j$, the inner product is zero and remains zero after
multiplying by the two normalisation factors, including when the factor for $j'$ is zero. If
$\ip\psi\psi=1$, the sum $\sum_{j<D_0}\lambda_j$ is the sum of the eigenvalues,
$\operatorname{Re}\tr\varrho=1$ (\cref{sec:matrix}).

(b) The block diagonal matrix with the blocks $C_g$ and $1$ is unitary, and $B(C)$ is its product with
$U_\varrho$ with the indices relabelled by the sorting permutation, which preserves unitarity. By
\cref{def:measurement}, $y_j=\psi[B(C)_{\cdot,j}]$, and the linearity of (a) gives the formulas for
$y_{2g+a}$ and $y_{D_0-1}$.

(c) By (a), $\lambda_{2g}\ge\lambda_{2g+1}>0$, which gives $P_g>0$, $s_{g,a}>0$,
$s_{g,a}^2=\lambda_{2g+a}/P_g$ and $s_{g,0}^2+s_{g,1}^2=1$, and the orthonormality by the last claim
of (a). Since $\varphi_{2g+e}=\sqrt{P_g}\,s_{g,e}\,b_{2g+e}$, (b) gives $y_{2g+a}=\sqrt{P_g}\,o_a(C_g)$.
If $C_g=C_{g,\beta}$, then \cref{lem:two-vector}(a),(d) give $\mu_{2g+a}=P_gw_{g,\beta}(a)$, with sum
$P_g$ by \cref{lem:two-vector}(b); \cref{lem:two-vector}(c), applicable as $C_{g,\beta}$ is unitary by
\cref{lem:two-vector}(b), gives $\sum_a\rs A{y_{2g+a}}=P_g\sigma_A$; and \cref{lem:two-vector}(a) gives
$\widehat\rho_A(y_{2g+a})=\widehat\rho_A(o_a)$. Substituting into the definition of $\chi^C_g(A)$ gives
$\chi^C_g(A)=P_g\chi_\beta(A)$.

(d) We use concavity of the entropy in the following form: for finitely many positive semidefinite
$Q_z$ with $\tr Q_z=P_z$,
\[
\sum_zP_z\,\ent{P_z^{-1}Q_z}\le\Bigl(\sum_zP_z\Bigr)\ent{\Bigl(\sum_zP_z\Bigr)^{-1}\sum_zQ_z}.
\]
Indeed $P_z=\sum_k\lambda_k(Q_z)\ge0$ (\cref{sec:matrix}), and $P_z=0$ forces $Q_z=0$; so the indices with
$P_z=0$ contribute nothing to either side, and both sides vanish if $T=\sum_zP_z=0$. Otherwise the
Holevo inequality \cref{lem:holevo} for the states $P_z^{-1}Q_z$ with $P_z\ne0$, the weights $P_z/T$
and $\sigma=T^{-1}\sum_zQ_z$ has a nonnegative left side, so
$\sum_{P_z\ne0}(P_z/T)\ent{P_z^{-1}Q_z}\le\ent\sigma$; multiplying by $T$ gives the claim.

The first claim of (d) is this inequality for $Q_a=\rs A{y_{2g+a}}$, $a\in\nset2$, positive
semidefinite of trace $\mu_{2g+a}$ (\cref{sec:matrix}), with $\mu_{2g+a}^{-1}Q_a=\widehat\rho_A(y_{2g+a})$.
For the second, the group quantities $\chi^C_g$ measure only what is learnt inside each pair, while the
right side is the Holevo quantity of the whole ensemble of outcomes. To pass from one to the other,
coarse-grain the ensemble into groups: each pair $g$ becomes one state, the matrix
$\sum_a\rs A{y_{2g+a}}$ with weight $\mu_{2g}+\mu_{2g+1}$, and the unpaired outcome, if any, is the
matrix $\rs A{y_{D_0-1}}$ with weight $\mu_{D_0-1}$. The weights sum to $\sum_z\prob\psi Bz=1$, as $B$
is unitary by (b) (\cref{lem:peel}(c)), and the matrices sum to $\sum_z\rs A{\postv\psi Bz}$. Concavity
for this coarse-grained ensemble bounds the weighted entropies of the group states by the entropy of
the total state. Subtracting $\sum_{j\in\nset{D_0}}\mu_j\ent{\widehat\rho_A(y_j)}$ from both sides
leaves $\sum_g\chi^C_g(A)$ on the left, since the term of the unpaired outcome cancels, and the right
side of (d) on the right.

(e) If $\lambda_{2g+1}=0$, take $\beta=\ast$: $C_\ast=1$, the left side is $0$ and the right side is
nonnegative by (d). Otherwise (c) puts the pair in the setting of \cref{lem:two-vector}(f) on the site
set $\nset m$, with $v_1=b_{2g}$, $v_2=b_{2g+1}$, $s=s_{g,0}$ and $t=s_{g,1}$. It gives $\beta$ with
$2^ms^2t^2/90\le\ln2\sum_A\chi_\beta(A)$, and $C_{g,\beta}$ is unitary by \cref{lem:two-vector}(b). For
$C$ with $C_g=C_{g,\beta}$, (c) gives $\ln2\sum_A\chi^C_g(A)=P_g\ln2\sum_A\chi_\beta(A)\ge P_g\,2^ms^2t^2/90$,
and
\[
P_gs^2t^2=\frac{\lambda_{2g}\lambda_{2g+1}}{P_g}\ge\frac{\lambda_{2g+1}}2
\]
because $2\lambda_{2g}\lambda_{2g+1}\ge\lambda_{2g+1}P_g$ follows from $0\le\lambda_{2g+1}\le\lambda_{2g}$
(a). Hence $2^m\lambda_{2g+1}/180\le P_g2^ms^2t^2/90\le\ln2\sum_A\chi^C_g(A)$.

(f) The first inequality follows by induction on $k$, since each step adds
$\lambda_{2k+1}+\lambda_{2k+2}\le2\lambda_{2k+1}$ by (a). Assume now $\ip\psi\psi=1$ and $D_0\ge1$.
Since the sorted eigenvalues sum to one and are nonnegative (a), $\lambda_0\le1$, $\lambda_0+\lambda_1\le1$
if $D_0\ge2$, and
$1-\lambda_0=\sum_{j<D_0-1}\lambda_{j+1}\le\sum_{j<2G}\lambda_{j+1}$, to which the first inequality
applies with $k=G$.

(g) Choose $\beta_g$ for every $g$ by (e) and let $C_g=C_{g,\beta_g}$, unitary by (e). Summing (e) over $g$
gives $2^m\sum_g\lambda_{2g+1}/180\le\ln2\sum_A\sum_g\chi^C_g(A)$, and (f) gives the first inequality.
For the outcome: if $D_0=1$, the unpaired outcome has $\mu_0=\lambda_0$ by (b) and (a), which suffices
as $\lambda_0\le1$ by (f). If $D_0\ge2$ and $\lambda_1=0$, then $C_0=C_\ast=1$ and $\mu_0=\lambda_0$
likewise. If $\lambda_1>0$, \cref{lem:two-vector}(b) gives $a$ with
$s_{0,0}^2-s_{0,1}^2\le w_{0,\beta_0}(a)$, so by (c) $\mu_a\ge P_0(s_{0,0}^2-s_{0,1}^2)=\lambda_0-\lambda_1$,
and $1-\mu_a\le1-\lambda_0+\lambda_1\le2(1-\lambda_0)$ since $\lambda_1\le1-\lambda_0$ by (f).
\end{proof}

\subsection{The one-site inequality}\label{sec:measurement-site}

\begin{proposition}\label{prop:one-site}
Let $m\in\N$, $D\colon\nset{m+1}\to\N$ with $D_0\ge1$, and let $\psi$ be a vector on the sites
$\nset{m+1}$ with $\ip\psi\psi=1$. Then there are $B\in\C^{\nset{D_0}\times\nset{D_0}}$ with $B\adj B=1$
and $z_1\in\nset{D_0}$ such that
\[
1-\prob\psi B{z_1}\le500\Bigl(\avE\psi-\sum_{z\in\nset{D_0}}\prob\psi Bz\,\avE{\nv{\postv\psi Bz}}\Bigr),
\]
where $\avE\psi$ is the average over the $2^{m+1}$ subsets of $\nset{m+1}$ and
$\avE{\nv{\postv\psi Bz}}$ the average over the $2^m$ subsets of $\nset m$.
\end{proposition}

\begin{proof}
Take $C$ and $j$ from \cref{lem:pairing}(g), let $B=B(C)$, unitary by \cref{lem:pairing}(b), and
$z_1=j$, so that $\prob\psi B{z_1}=\mu_j$ and $1-\prob\psi B{z_1}\le2(1-\lambda_0)$. Write
$\psi_z=\postv\psi Bz$ and $p_z=\prob\psi Bz$.

By \cref{lem:peel}(a),(c), for $A\subseteq\nset m$, $\rs{A+1}\psi$ is the Hermitian matrix
$\sum_x\rs A{\slice\psi x}=\sum_z\rs A{\psi_z}$ with rows and columns relabelled by the bijection
$r_A$, which does not change the entropy (\cref{sec:matrix}). With \cref{lem:peel}(b) for $\psi$
and \cref{lem:peel}(d) for $\nv{\psi_z}$ this gives
\[
\avE\psi-\sum_zp_z\avE{\nv{\psi_z}}=\frac T{2^m},\qquad
T=\sum_{A\subseteq\nset m}\Bigl(\ent{\textstyle\sum_z\rs A{\psi_z}}-\sum_zp_z\ent{\widehat\rho_A(\psi_z)}\Bigr).
\]
By \cref{lem:pairing}(d), summed over $A$, $\sum_A\sum_g\chi^C_g(A)\le T$, so by \cref{lem:pairing}(g),
\[
\frac{1-\lambda_0}{360}\le\ln2\cdot\frac T{2^m}.
\]
The left side is nonnegative by \cref{lem:pairing}(f), so $T\ge0$, and with $\ln2<25/36$,
\[
1-\prob\psi B{z_1}\le2(1-\lambda_0)\le720\ln2\cdot\frac T{2^m}\le500\cdot\frac T{2^m}.
\]
\end{proof}

\Cref{prop:one-site} is applied in \cref{sec:basis} once for every site, to the normalised
post-measurement vectors of the previous step.

\subsection{Orthonormal product bases of small measurement entropy}\label{sec:basis}

This subsection proves \cref{thm:basis} by induction on the number of sites: site $0$ is measured in
the basis of \cref{prop:one-site}, the induction hypothesis is applied to each normalised
post-measurement vector, and the bases are glued into an adaptive basis. By the chain rule
(\cref{lem:glue}(a)) its measurement entropy in nats is the entropy of the outcome at site $0$ plus
the average entropy of the branches, and since site $0$ has at most $d$ outcomes, the first term is
at most $\fent d{1-p_{z_1}}$ for any single outcome $z_1$ (\cref{lem:fd}(d)); this is why controlling
one outcome suffices, and \cref{prop:one-site} bounds $1-p_{z_1}$ by $500$ times the drop of the mean
cut entropy. Concavity of $f_d$ (\cref{lem:fd}(b),(c)) merges this bound with those of the branches
into $f_d$ of the total drop, and the drops weighted by the branch probabilities telescope along the
tree to at most $\avE\psi$, because the mean cut entropy is nonnegative (\cref{lem:glue}(b)).

\begin{definition}\label{def:truncated-entropy}
For $q\in\N$ and $p\in\R$ the \emph{$q$-ary entropy} in nats is
\[
\qent qp=p\ln(q-1)+\hb p,
\]
where $\ln(q-1)=0$ for $q\le2$ by the conventions on the logarithm. For $d\in\N$ and $x\in\R$ the
\emph{truncated $d$-ary entropy} in nats is
\[
\fent dx=\qent d{\min(1-1/d,\,x)}.
\]
\end{definition}

\begin{lemma}\label{lem:fd}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$ the function $f_d$ is continuous on $\R$.
\end{enumerate}
Let now $d\in\N$ with $d\ge2$.
\begin{enumerate}[label=(\alph*),resume]
\item $f_d$ is monotone and concave on $[0,\infty)$, and $f_d(0)=0$.
\item For every $m\in\N$ and all real $t\ge0$, $X\ge0$,
  \[
  \fent dt+m\,\fent d{X/m}\le(m+1)\,\fent d{\frac{t+X}{m+1}},
  \]
  where for $m=0$ the second term on the left is $0$.
\item Let $\kappa$ be a finite set with $\card\kappa\le d$, let $p\colon\kappa\to\R$ satisfy $p_k\ge0$
  for all $k$ and $\sum_kp_k=1$, and let $z_1\in\kappa$. Then
  \[
  \sum_{k\in\kappa}\eta(p_k)\le\fent d{1-p_{z_1}}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c=1-1/d$; for $d\ge2$, $0\le c\le1$ and $\min(c,x)\in[0,c]$ for every $x\ge0$. Mathlib
provides that $h_q$ is continuous on $\R$, concave on $[0,1]$, increasing on $[0,1-1/q]$ for $q\ge2$,
and $h_q(0)=0$. This gives (a), as $x\mapsto\min(c,x)$ is continuous, and monotonicity and $f_d(0)=0$
in (b), since $x\mapsto\min(c,x)$ is monotone with values in $[0,c]$ on $[0,\infty)$. For concavity
let $a,b\ge0$ with $a+b=1$ and $x,y\ge0$: concavity of $h_d$ gives
$a\fent dx+b\fent dy\le h_d(a\min(c,x)+b\min(c,y))$, and $a\min(c,x)+b\min(c,y)\le\min(c,ax+by)$ with
both sides in $[0,c]$, where $h_d$ increases. For (c) with $m\ge1$ apply concavity to $t$ and $X/m$
with the weights $1/(m+1)$ and $m/(m+1)$ and multiply by $m+1$; for $m=0$, (c) is monotonicity.

(d) Let $z$ maximise $p$; then $p_z\ge1/\card\kappa\ge1/d$, so $t=1-p_z$ lies in $[0,c]$ and
$h_d(t)=\fent dt\le\fent d{1-p_{z_1}}$ by monotonicity. With $N=\card\kappa-1$ and
$\sum_{k\ne z}p_k=t$, Jensen's inequality for the concave function $\eta$ gives, if $N\ge1$,
$\sum_{k\ne z}\eta(p_k)\le N\eta(t/N)=\eta(t)+t\ln N\le\eta(t)+t\ln(d-1)$; if $N=0$, both sides
vanish. Adding $\eta(p_z)=\eta(1-t)$ gives $\sum_k\eta(p_k)\le h_d(t)$.
\end{proof}

\begin{lemma}\label{lem:glue}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $Z,Y$ be finite sets, $p\colon Z\to\R$ and $q\colon Z\times Y\to\R$ with
  $\sum_{y}q(z,y)=1$ for every $z\in Z$. Then
  \[
  \sum_{z\in Z}\sum_{y\in Y}\eta\bigl(p_zq(z,y)\bigr)=\sum_z\eta(p_z)+\sum_zp_z\sum_y\eta\bigl(q(z,y)\bigr).
  \]
\item For every site set $(\iota,D)$ and every vector $y$ on its sites with $\ip yy=1$, $\avE y\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Sum $\eta(ab)=b\,\eta(a)+a\,\eta(b)$ over $y$ and use $\sum_yq(z,y)=1$. (b) Every reduced state
$\rs Ay$ is positive semidefinite of trace $1$, so its entropy is nonnegative (\cref{sec:matrix}).
\end{proof}

\begin{proposition}\label{prop:product-basis}
Let $d,m\in\N$ with $d\ge2$. For every $D\colon\nset m\to\N$ with $1\le D_i\le d$ for all $i$ and every
vector $\psi$ on the sites $\nset m$ with $\ip\psi\psi=1$ there is an adaptive orthonormal product
basis $u=(u(x))_{x\in\Omega}\in\Bad$ with
\[
\sum_{x\in\Omega}\eta\bigl(\abs{\ip{\tens{u(x)}}\psi}^2\bigr)\le m\,\fent d{\frac{500\,\avE\psi}m}.
\]
\end{proposition}

The left-hand side is in nats and $\avE\psi$ in bits.

\begin{proof}
Induction on $m$, for all $D$ and $\psi$ at once. For $m=0$, $\Omega$ has one element $\ast$, the
empty family $u(\ast)$ has $\tens{u(\ast)}=1$, the two conditions that define $\Bad$
(\cref{sec:defs}) are empty, and the only squared coefficient is $\abs{\psi(\ast)}^2=\ip\psi\psi=1$,
with $\eta(1)=0$.

For the step from $m$ to $m+1$ we use the notation of \cref{def:measurement}; for a vector $b$ on
$\nset{D_0}$ and a family $v=(v_i)_{i\in\nset m}$ of vectors $v_i$ on $\nset{D_{i+1}}$, $(b,v)$ denotes
the family on the sites $\nset{m+1}$ with entry $b$ at site $0$ and $v_i$ at site $i+1$, and for
$x\in\Omega$, $\operatorname{tail}x\in\Omega'$ is the configuration $(x_{i+1})_{i\in\nset m}$. Writing
$\Omega=\nset{D_0}\times\Omega'$ and summing over the value at site $0$ first gives, for all vectors
$b,c$ on $\nset{D_0}$, families $v,w$, $B\in\C^{\nset{D_0}\times\nset{D_0}}$, $z\in\nset{D_0}$ and
vectors $\psi$ on $\Omega$,
\[
\ip{\tens{(b,v)}}{\tens{(c,w)}}=\ip bc\,\ip{\tens v}{\tens w},\qquad
\ip{\tens{(B_{\cdot z},v)}}\psi=\ip{\tens v}{\postv\psi Bz}.
\]
For a vector $y$ with $r=\operatorname{Re}\ip yy>0$ one has $\ip yy=r$ and $\nv y=y/\sqrt r$, so
$\ip{\nv y}{\nv y}=1$ and $y=\sqrt r\,\nv y$; if $\operatorname{Re}\ip yy=\sum_k\abs{y_k}^2=0$, then
$y=0$.

Let $D\colon\nset{m+1}\to\N$ and $\psi$ be given. Since $D_0\ge1$, \cref{prop:one-site} gives $B$
with $B\adj B=1$ and $z_1$ with
\[
1-p_{z_1}\le500\Bigl(\avE\psi-\sum_zp_z\avE{\nv{\psi_z}}\Bigr),\qquad\psi_z=\postv\psi Bz,\ p_z=\prob\psi Bz.
\]
Let $e_0$ be the vector on $\Omega'$ that is $1$ at the configuration with all entries $0$ (it exists
because $D_{i+1}\ge1$) and $0$ elsewhere. Put $\phi_z=e_0$ if $p_z=0$ and $\phi_z=\nv{\psi_z}$
otherwise; then $\ip{\phi_z}{\phi_z}=1$ for every $z$. The induction hypothesis, applied for every $z$
to the dimensions $i\mapsto D_{i+1}$, which lie in $[1,d]$, and to $\phi_z$, gives
$(u(z,y))_{y\in\Omega'}$ in $\Bad$ on the sites $1,\dots,m$ with
\[
\sum_y\eta\bigl(q(z,y)\bigr)\le m\,\fent d{\frac{500\,\avE{\phi_z}}m},\qquad q(z,y)=\abs{\ip{\tens{u(z,y)}}{\phi_z}}^2.
\]
Put $u(x)=\bigl(B_{\cdot x_0},u(x_0,\operatorname{tail}x)\bigr)$. As $B$ is square, $\adj BB=1$, so
its columns are orthonormal; by the first of these identities the inner product of $\tens{u(x)}$ and
$\tens{u(y)}$ is $\ind{x_0=y_0}$ times that of $\tens{u(x_0,\operatorname{tail}x)}$ and
$\tens{u(y_0,\operatorname{tail}y)}$, hence $\ind{x=y}$ by orthonormality of $u(x_0,\cdot)$. So $u$ is
an orthonormal product basis on $\nset{m+1}$, and it is adaptive: at site $0$ the vector
$u(x)_0=B_{\cdot x_0}$ depends only on $x_0$, and the vectors at site $0$ are the orthonormal columns
of $B$; at site $k+1$ both conditions are those of $u(x_0,\cdot)$ at site $k$, because
$\operatorname{tail}$ shifts the sites by one and
$\operatorname{tail}(x[k+1\mapsto a])=(\operatorname{tail}x)[k\mapsto a]$.

For the entropy we use four facts. (i) $\abs{\ip{\tens{(B_{\cdot z},u(z,y))}}\psi}^2=p_z\,q(z,y)$:
the left side is $\abs{\ip{\tens{u(z,y)}}{\psi_z}}^2$ by the second identity; if $p_z=0$, then
$\psi_z=0$ and both sides vanish, and otherwise $\psi_z=\sqrt{p_z}\,\phi_z$. (ii)
$\sum_yq(z,y)=\ip{\phi_z}{\phi_z}=1$, by Parseval's identity (\cref{sec:matrix}). (iii) $p_z\ge0$ and
$\sum_zp_z=1$ (\cref{lem:two-vector}(a), \cref{lem:peel}(c)). (iv) $\avE{\phi_z}\ge0$ and
$\avE\psi\ge0$ (\cref{lem:glue}(b)), and $\sum_zp_z\avE{\phi_z}=\sum_zp_z\avE{\nv{\psi_z}}$, the terms
with $p_z=0$ vanishing on both sides. Writing $x=(x_0,\operatorname{tail}x)$ and using (i), (ii) and
\cref{lem:glue}(a), then \cref{lem:fd}(d) with $\kappa=\nset{D_0}$, $\card\kappa\le d$, and the
induction hypothesis,
\begin{align*}
\sum_x\eta\bigl(\abs{\ip{\tens{u(x)}}\psi}^2\bigr)
&=\sum_z\eta(p_z)+\sum_zp_z\sum_y\eta\bigl(q(z,y)\bigr)\\
&\le\fent d{1-p_{z_1}}+\sum_zp_z\,m\,\fent d{\frac{500\,\avE{\phi_z}}m}.
\end{align*}
The points $500\,\avE{\phi_z}/m$ are nonnegative by (iv) and the weights $p_z$ form a probability
vector by (iii), so Jensen's inequality for the concave function $f_d$ (\cref{lem:fd}(b)) bounds the
last sum by $m\,\fent d{X/m}$ with $X=500\sum_zp_z\avE{\phi_z}\ge0$, and \cref{lem:fd}(c) with
$t=1-p_{z_1}\ge0$ bounds the whole right side by $(m+1)\,\fent d{(1-p_{z_1}+X)/(m+1)}$. By the choice
of $B$ and $z_1$ and by (iv), $1-p_{z_1}+X\le500\,\avE\psi$: the drop of the mean cut entropy pays for
the outcome at site $0$, and the remaining $500\sum_zp_z\avE{\phi_z}$ is what the branches use.
Monotonicity of $f_d$ on $[0,\infty)$ gives the bound $(m+1)\,\fent d{500\,\avE\psi/(m+1)}$.
\end{proof}

The basis of \cref{prop:product-basis} also gives a product of unit vectors with large overlap with
$\psi$ and a separable state close to $\psi\adj\psi$ in relative entropy. A matrix
$\omega\in\C^{\Omega\times\Omega}$ is separable if $\omega=\sum_{k\in\kappa}p_k\tens{v_k}\adj{(\tens{v_k})}$
for a finite set $\kappa$, real numbers $p_k\ge0$ with $\sum_kp_k=1$ and families
$v_k=(v_{k,i})_{i\in\nset n}$ of vectors $v_{k,i}$ on $\nset{D_i}$ with $\ip{v_{k,i}}{v_{k,i}}=1$. Let
$n,d,D,\psi,\alpha$ be as in \cref{thm:basis} and $b=n\bigl(\Hb\alpha+\alpha\lb(d-1)\bigr)$. For an
orthonormal product basis $u$ put $p_x=\abs{\ip{\tens{u(x)}}\psi}^2$, $P_x=\tens{u(x)}\adj{(\tens{u(x)})}$
and $\omega_u=\sum_xp_xP_x$. Then $\omega_u\tens{u(x)}=p_x\tens{u(x)}$ by orthonormality, so
$\omega_u\tens{u(x)}=0$ if and only if $\ip{\tens{u(x)}}\psi=0$, and since
$\psi=\sum_x\ip{\tens{u(x)}}\psi\,\tens{u(x)}$, every vector $v$ with $\omega_uv=0$ satisfies
$\ip v\psi=0$, that is, $\operatorname{supp}\psi\adj\psi\subseteq\operatorname{supp}\omega_u$. There is
an orthonormal product basis $u$ for which $\omega_u$ is Hermitian and separable and
$\relent{\psi\adj\psi}{\omega_u}=\ln2\cdot H_u(\psi)\le\ln2\cdot b$, and there is a family
$w=(w_i)_{i\in\nset n}$ of vectors $w_i$ on $\nset{D_i}$ with $\ip{w_i}{w_i}=1$ for every $i$ and
$\abs{\ip{\tens w}\psi}^2\ge2^{-b}$. For both, let $u$ be the basis of \cref{thm:basis}, so that
$H_u(\psi)\le b$, $p_x\ge0$, $\sum_xp_x=1$ by Parseval's identity, and the factors $u(x)_i$ are unit vectors by the second condition that defines $\Bad$, with
both values equal to $x_i$. Then $\omega_u$ is Hermitian and separable, with the weights $p_x$ and the
families $u(x)$. As $P_xP_y=\ind{x=y}P_x$ and $\sum_xP_x=1$, a polynomial that agrees with $f$ at the
numbers $p_x$ gives $f(\omega_u)=\sum_xf(p_x)P_x$ for every $f\colon\R\to\R$ (\cref{sec:matrix}); as
$\psi\adj\psi$ has rank at most $1$ and trace $1$, its entropy is $0$, and with $f=\ln$ and
$\tr(\psi\adj\psi P_x)=p_x$ the formula for $\relent\rho\sigma$ of \cref{sec:defs} gives
\[
\relent{\psi\adj\psi}{\omega_u}=-\sum_x\ln(p_x)\,p_x=\ln2\cdot H_u(\psi)\le\ln2\cdot b.
\]
Finally, if $y$ maximises $p$ over $\Omega$, which is nonempty as $D_i\ge1$, then $p_y>0$ and
$-\ln p_y=\sum_xp_x(-\ln p_y)\le\sum_x\eta(p_x)\le\ln2\cdot b$, so the family $w=u(y)$ of unit vectors
satisfies $\abs{\ip{\tens w}\psi}^2\ge2^{-b}$. Jiang, Chen and Ye build a separable state of the same
form from an optimal measurement of their adaptive class and show that its relative entropy with
$\psi$ is their quantity $\mathrm{EMB}(\psi)$, so that $\mathrm{EMB}$ bounds the relative entropy of
entanglement from above \cite[eqs.~(11)--(12), p.~3]{JiangChenYe2011}.

\begin{proof}[Proof of \cref{thm:basis}]
\Cref{prop:product-basis} with $m=n$ gives $u\in\Bad$ whose measurement entropy in nats is at most
$n\,\fent d{500\,\avE\psi/n}=n(\alpha\ln(d-1)+\hb\alpha)$ (\cref{def:truncated-entropy}); dividing by
$\ln2$ gives the bound in bits.

For the reindexing observation after the theorem, transport along a bijection
$\tau\colon\iota\to\nset N$, $N=\card\iota$: the vector $\varphi(w)=\psi(w\circ\tau)$ on the sites
$\nset N$ is a unit vector with $\avE\varphi=\avE\psi$, since its reduced state on $A$ is that of
$\psi$ on $\tau^{-1}(A)$ up to a renaming of rows and columns, which does not change the entropy
(\cref{sec:matrix}). If $v$ is the basis of the theorem for $\varphi$, then
$u(x)_i=v(x\circ\tau^{-1})_{\tau(i)}$ is an orthonormal product basis on the sites $\iota$ with
$\ip{\tens{u(x)}}\psi=\ip{\tens{v(x\circ\tau^{-1})}}\varphi$, by reindexing the sums, so
$H_u(\psi)=H_v(\varphi)$.

For the bound with the factor $\lb(2+n/\avE\psi)$ after the theorem, let $u$ be the basis of the
theorem. If $n=0$ or $\avE\psi=0$, then $\alpha=0$ and both bounds are $0$. Otherwise put
$x=500\,\avE\psi/n>0$ and $\ell=\ln(2+500/x)=\ln(2+n/\avE\psi)\ge\ln2$, so that $0\le\alpha\le x$,
$\alpha<1$ and $-\ln x\le\ell$. If $\alpha>0$, then $\ln y\le y-1$ at $y=(1-\alpha)^{-1}$ gives
$-(1-\alpha)\ln(1-\alpha)\le\alpha$, hence $\hb\alpha\le\alpha(1-\ln\alpha)$; and
$\alpha\ln(x/\alpha)\le x-\alpha$ gives $\alpha(1-\ln\alpha)\le x-\alpha\ln x$, which is at most $x+x\ell$
if $x\le1$, while $\alpha(1-\ln\alpha)\le1<x$ if $x>1$, by $-\ln\alpha\le1/\alpha-1$. So
$\hb\alpha\le x(1+\ell)$ in all cases, and $\alpha\ln(d-1)\le x\ln d$. Since $\ell\ge\ln2$,
\[
\hb\alpha+\alpha\ln(d-1)\le x\ell+x(1+4\ln d)\le x\ell\Bigl(1+\frac{1+4\ln d}{\ln2}\Bigr),
\]
and multiplying by $n/\ln2$, with $nx=500\,\avE\psi$, gives
$H_u(\psi)\le500\bigl(1+(1+4\ln d)/\ln2\bigr)\avE\psi\lb(2+n/\avE\psi)$.
\end{proof}

\subsection{Approximation by sums of product vectors}\label{sec:approx}

This subsection proves \cref{thm:sublinear}: first the bounds (b) and (c) at fixed $n$, then the
limit equivalence (a). In the forward direction the squared absolute values $p_x$ of the coefficients
of $\psi$ in an orthonormal product basis are thresholded at $e^{-\tau}$: the discarded weight is at
most $\sum_x\eta(p_x)/\tau$, and at most $e^\tau$ coefficients survive. The converse direction is the
rank bound of \cref{lem:rank-entropy}.

\begin{proof}[Proof of \cref{thm:sublinear}]
(b) Let $\Omega$ be the set of configurations of the sites. We first show: for every orthonormal
product basis $(u(x))_{x\in\Omega}$, with $p_x=\abs{\ip{\tens{u(x)}}\psi}^2$, there are $K\in\N$ and
families $w_0,\dots,w_{K-1}$ of vectors $w_{k,i}$ on $\nset{D_i}$ with $K\le2^t$ and
\[
\Bigl\lVert\psi-\sum_{k\in\nset K}\tens{w_k}\Bigr\rVert^2\le\frac{\shan p}t.
\]
By Parseval's identity (\cref{sec:matrix}) for the orthonormal family $(\tens{u(x)})_{x\in\Omega}$,
$\sum_xp_x=\ip\psi\psi=1$, so $0\le p_x\le1$. Put $\tau=t\ln2$ and keep the set
$L=\{x\in\Omega:e^{-\tau}\le p_x\}$ of large coefficients. Each $x\in L$ contributes at least
$e^{-\tau}$ to $\sum_xp_x=1$, so $\card L\le e^\tau=2^t$. Expanding the square and using
orthonormality, the vector $\psi-\sum_{x\in L}\ip{\tens{u(x)}}\psi\,\tens{u(x)}$ has squared norm
$\ip\psi\psi-\sum_{x\in L}p_x=\sum_{x\notin L}p_x$. For $x\notin L$, $p_x<e^{-\tau}$ gives
$\tau p_x\le-p_x\ln p_x=\eta(p_x)$ (trivially if $p_x=0$), and $\eta\ge0$ on $[0,1]$, so
$\sum_{x\notin L}p_x\le\tau^{-1}\sum_x\eta(p_x)=\shan p/t$. The coefficient one of this bound cannot be
lowered: for every real $c<1$ there is $t_0>0$ such that for every real $t\ge t_0$ there are $N\in\N$ and
$p\colon\nset N\to\R$ with $p_x\ge0$, $\sum_xp_x=1$, $\sum_{x:\,p_x<2^{-t}}p_x=1$ and $c\,\shan p/t<1$
(take $p$ uniform on $\lfloor2^t\rfloor+1$ points). Each term
$\ip{\tens{u(x)}}\psi\,\tens{u(x)}$ is a product vector $\tens{w}$, the coefficient being absorbed into
the factor at site $0$, which exists since $n\ge1$ and in which $\tens w$ is linear; with $K=\card L$
this proves the claim. Now let $u$ be the basis of \cref{thm:basis}. Then
$\shan p=H_u(\psi)\le n\bigl(\Hb\alpha+\alpha\lb(d-1)\bigr)$, and dividing by $t$ proves (b).

(c) By \cref{lem:rank-entropy}(b), $\ent{\rs A\psi}\le1+\lb K+\varepsilon^2\lb\card{\Cf A}$, and
$1\le\card{\Cf A}=\prod_{i\in A}D_i\le d^{\card A}$ as $1\le D_i\le d$, so
$\lb\card{\Cf A}\le\card A\lb d$. Applied to $A^c$, with $\ent{\rs{A^c}\psi}=\ent{\rs A\psi}$
(\cref{sec:matrix}) and $\card{A^c}=n-\card A$, the same bound holds with $n-\card A$ in place of
$\card A$; this is the first bound. Averaging it over the $2^n$ sets $A$ gives the bound on $\avE\psi$.

(a) Write $E_n=\avE{\psi_n}$. Assume $E_n/n\to0$ and let $n\ge1$. \Cref{prop:product-basis} gives an
orthonormal product basis $(v_n(x))_x$ with
$H_n:=\sum_x\eta(p_{n,x})\le n\,\fent d{500E_n/n}$, where $p_{n,x}=\abs{\ip{\tens{v_n(x)}}{\psi_n}}^2$;
since $H_n\ge0$ (as in (b), $0\le p_{n,x}\le1$) and $f_d$ is continuous with $\fent d0=0$
(\cref{lem:fd}(a),(b)), $H_n/n\to0$. Apply the claim of (b) to $v_n$ with $t=\tau_n/\ln2$,
$\tau_n=n\sqrt{H_n/n+1/n}>0$: it gives $K_n\le e^{\tau_n}$ and, as $\shan{x\mapsto p_{n,x}}=H_n/\ln2$, a
squared error at most $H_n/\tau_n\le\sqrt{H_n/n}\to0$, and
$0\le\lb K_n/n\le\sqrt{H_n/n+1/n}/\ln2\to0$, since $\lb K\ge0$ for every $K\in\N$ ($\lb0=0$). For $n=0$
put $K_0=0$. Conversely, given approximations with errors $\varepsilon_n\to0$ and $\lb K_n/n\to0$,
part (c) with $\min(\card A,n-\card A)\le\card A$ and $\sum_{A\subseteq\nset n}\card A=\frac n2\,2^n$
(pair $A$ with its complement), and $E_n\ge0$ (\cref{lem:glue}(b)), give
$0\le E_n/n\le1/n+\lb K_n/n+\varepsilon_n^2\lb d/2\to0$ for $n\ge1$.
\end{proof}

\section{Fixed and adaptive local bases}\label{sec:fixed-bases}

\Cref{thm:basis} bounds the least measurement entropy over the adaptive bases $\Bad$
(\cref{sec:defs}), and hence over $\Bopb$. On qubit sites a basis in $\Bloc$ is a family
$x\mapsto(b_i(x_i))_{i}$ built from one orthonormal pair $b_i(0),b_i(1)$ at each site $i$, chosen
before any outcome is known. This section compares the two classes on one family of states: the
state $\varphi_n$ below has von Neumann entropy at most one bit across every cut, measurement entropy
$1$ in a basis of $\Bad$, and measurement entropy at least $n/2$ in every basis of $\Bloc$.

Throughout the section $n\in\N$, the site set is $\nset{n+1}$ with all site dimensions $2$, so that
$\Omega=\nset2^{n+1}$, and site $0$ is called the control and the sites $1,\dots,n$ the targets. For
$k\in\nset2$ let $\bv k\in\C^{\nset2}$ be the standard vector, $\bv k(l)=\ind{l=k}$, put
$c_*=1/\sqrt2$, and let $h_k\in\C^{\nset2}$ be the vector with
\[
h_k(l)=c_*\,(-1)^{\ind{k=1\text{ and }l=1}}\qquad(l\in\nset2),
\]
so that $h_0=c_*(\bv0+\bv1)$ and $h_1=c_*(\bv0-\bv1)$. Writing $0$ also for the configuration whose
values are all $0$, define the vector $\varphi_n$ on $\Omega$ and the family $u=(u(x))_{x\in\Omega}$ by
\[
\varphi_n(x)=\frac{\ind{x=0}+\ind{x_0=1}/\sqrt{2^n}}{\sqrt2},\qquad
u(x)_i=\begin{cases}\bv{x_i}&\text{if $i=0$ or $x_0=0$},\\ h_{x_i}&\text{otherwise}\end{cases}
\qquad(x\in\Omega,\ i\in\nset{n+1}).
\]
Thus $u$ measures the control in the computational basis and then every target in the computational
basis if the control outcome is $0$ and in the basis $h_0,h_1$ if it is $1$.

\begin{theorem}\label{thm:fixed-bases}
Let $n\in\N$, and let $\varphi_n$ and $u$ be as above. Then:
\begin{enumerate}[label=(\alph*)]
\item $\ip{\varphi_n}{\varphi_n}=1$, and $\ent{\rs A{\varphi_n}}\le1$ for every $A\subseteq\nset{n+1}$;
\item $u\in\Bad$, that is $\ip{\tens{u(x)}}{\tens{u(y)}}=\ind{x=y}$ for all $x,y\in\Omega$,
  $u(x)_i=u(y)_i$ for all $x,y\in\Omega$ and $i\in\nset{n+1}$ with $x_j=y_j$ for every $j\le i$, and
  $\ip{u(x[i\mapsto a])_i}{u(x[i\mapsto b])_i}=\ind{a=b}$ for all $x\in\Omega$, $i\in\nset{n+1}$ and
  $a,b\in\nset2$; for every $x\in\Omega$,
  \[
  \abs{\ip{\tens{u(x)}}{\varphi_n}}^2=\frac12\ \text{ if $x_{j+1}=0$ for every $j\in\nset n$},\qquad
  \abs{\ip{\tens{u(x)}}{\varphi_n}}^2=0\ \text{ otherwise};
  \]
  and $H_u(\varphi_n)=1$;
\item for every family of vectors $b_i(k)\in\C^{\nset2}$ ($i\in\nset{n+1}$, $k\in\nset2$), the control
  $i=0$ included, with $\ip{b_i(k)}{b_i(l)}=\ind{k=l}$ for all $i,k,l$,
  \[
  \shan{x\mapsto\abs{\ip{\tens{(b_i(x_i))_i}}{\varphi_n}}^2}\ge\frac n2 .
  \]
\end{enumerate}
\end{theorem}

The value $1$ in (b) is that of the particular basis $u$. The proof of (c) rests on two facts. After
the control is measured in any fixed basis, the outcomes of the targets, summed over the control
outcome, form the equal mixture of the two product distributions that the target factors $\bv0$
and $h_0$ of $\varphi_n$ produce; the control basis is orthonormal, so this sum removes the
interference between the two branches. And a fixed orthonormal basis of one site cannot be sharp for
both $\bv0$ and $h_0$: the two binary entropies sum to at least one bit (\cref{lem:binary-entropy}).

Yada, Yoshioka and Sagawa define a multipartite work deficit as the least Shannon entropy of the
outcomes of a product of local rank-one projective measurements minus the von Neumann entropy of the
state, and a one-way work deficit in which the local measurements may depend on the earlier outcomes
in a fixed order of the parties \cite[eqs.~(5)--(7), (41)--(44)]{YadaYoshiokaSagawa2025}. Rossetti,
Mancini, Winter and Schindler find numerically that for the three-qubit W state no local measurement
has observational entropy below $\log3$, while a measurement of the first qubit followed by a
measurement of the other two conditioned on its outcome reaches about $1.550$
\cite[Section~X, p.~22]{RossettiManciniWinterSchindler2026}.

\begin{lemma}\label{lem:binary-entropy}
For $a,b\in\C$ with $\abs a^2+\abs b^2=1$,
\[
\hb{\abs a^2}+\hb{\abs{a+b}^2/2}\ge\ln2 .
\]
\end{lemma}

Maassen and Uffink prove an entropic uncertainty relation for pairs of observables on a
finite-dimensional Hilbert space \cite{MaassenUffink1988}.

\begin{proof}
The series $\ln(1+x)-\ln(1-x)=2\sum_{k\in\N}x^{2k+1}/(2k+1)$ shows that
$R(x)=(\ln(1+x)-\ln(1-x))/x$ is nondecreasing on $(0,1)$. The function
$F(x)=\eta(1+x)+\eta(1-x)+2\ln2\,x^2$ is continuous, $F(0)=F(1)=0$, and $F'(x)=x(4\ln2-R(x))$ on
$(0,1)$; for $0<s<1$, if $R(s)\le4\ln2$, then $F'\ge0$ on $(0,s)$ and $F(s)\ge F(0)$, and otherwise
$F'\le0$ on $(s,1)$ and $F(s)\ge F(1)$, so $F\ge0$ on $[0,1]$. For $0\le t\le1/2$ and $s=1-2t$, the
identity $\eta(\alpha\beta)=\alpha\eta(\beta)+\beta\eta(\alpha)$ with $\beta=1/2$ gives
$\hb t=\tfrac12\bigl(\eta(1+s)+\eta(1-s)\bigr)+\ln2\ge\ln2\,(1-s^2)=4\ln2\,t(1-t)$, and by
$\hb{1-t}=\hb t$ this holds for all $t\in[0,1]$. Put $p=\abs a^2$ and $t=\abs{a+b}^2/2$. The
parallelogram identity gives $1-t=\abs{a-b}^2/2$, so $p,t\in[0,1]$, and the reverse triangle
inequality gives $4t(1-t)=\abs{a^2-b^2}^2\ge(\abs a^2-\abs b^2)^2=1-4p(1-p)$; hence
$\hb p+\hb t\ge4\ln2\bigl(p(1-p)+t(1-t)\bigr)\ge\ln2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:fixed-bases}]
We first write $\varphi_n$ as a sum of two product vectors. Let $w_0,w_1$ be the families with
$w_{0,0}=c_*\bv0$, $w_{0,j+1}=\bv0$ and $w_{1,0}=c_*\bv1$, $w_{1,j+1}=h_0$ for $j\in\nset n$. Since
$\prod_i\ind{x_i=y_i}=\ind{x=y}$, $(\tens{w_0})(x)=c_*\ind{x=0}$, and since every target factor of
$w_1$ equals $c_*$ at both indices, $(\tens{w_1})(x)=c_*\ind{x_0=1}\,c_*^{\,n}=c_*\ind{x_0=1}/\sqrt{2^n}$;
so $\varphi_n=\tens{w_0}+\tens{w_1}$. By linearity and the factorisation
$\ip{\tens v}{\tens w}=\prod_i\ip{v_i}{w_i}$ (\cref{sec:matrix}), for every family $v$ of vectors
$v_i\in\C^{\nset2}$
\[
\ip{\tens v}{\varphi_n}=c_*\,\conj{v_0(0)}\prod_{j\in\nset n}\conj{v_{j+1}(0)}
+c_*\,\conj{v_0(1)}\prod_{j\in\nset n}c_*\bigl(\conj{v_{j+1}(0)}+\conj{v_{j+1}(1)}\bigr).
\]

(b) For $k,l\in\nset2$, $\ip{\bv k}{\bv l}=\ind{k=l}$ and
$\ip{h_k}{h_l}=\tfrac12\bigl(1+(-1)^{\ind{k=1}+\ind{l=1}}\bigr)=\ind{k=l}$; moreover
$c_*\bigl(\conj{h_k(0)}+\conj{h_k(1)}\bigr)=\tfrac12\bigl(1+(-1)^{\ind{k=1}}\bigr)=\ind{k=0}$. Let
$x,y\in\Omega$. By the factorisation, $\ip{\tens{u(x)}}{\tens{u(y)}}=\prod_i\ip{u(x)_i}{u(y)_i}$. If
$x_0\ne y_0$, the factor at $i=0$ is $\ip{\bv{x_0}}{\bv{y_0}}=0$, and $x\ne y$. If $x_0=y_0$, then at
each site both vectors are taken from the same orthonormal pair, $\bv0,\bv1$ or $h_0,h_1$, so the
factor at $i$ is $\ind{x_i=y_i}$ and the product is $\ind{x=y}$. The vector $u(x)_i$ depends only on
$x_0$ and $x_i$, both fixed by the values at the sites $j\le i$; and $u(x[i\mapsto a])_i$,
$u(x[i\mapsto b])_i$ are $\bv a,\bv b$ if $i=0$, and otherwise two vectors of the same pair, since the
control value is kept. Hence $u\in\Bad$.

Apply the formula for $\ip{\tens v}{\varphi_n}$ with $v=u(x)$. If $x_0=0$, then $v_0=\bv0$ and
$v_{j+1}=\bv{x_{j+1}}$: the second term vanishes since $v_0(1)=0$, and the first is
$c_*\prod_j\ind{x_{j+1}=0}$. If $x_0=1$, then $v_0=\bv1$ and $v_{j+1}=h_{x_{j+1}}$: the first term
vanishes, and by the identity above the second is $c_*\prod_j\ind{x_{j+1}=0}$. In both cases
\[
\ip{\tens{u(x)}}{\varphi_n}=c_*\prod_{j\in\nset n}\ind{x_{j+1}=0},
\]
and since $c_*^2=1/2$ this gives the two values of $\abs{\ip{\tens{u(x)}}{\varphi_n}}^2$ in (b). For
every $g\colon\R\to\R$ with $g(0)=0$ and every $\alpha\in\R$, writing $x$ as its control value and
its targets,
\[
\sum_{x\in\Omega}g\bigl(\alpha\,\ind{x_{j+1}=0\text{ for every }j\in\nset n}\bigr)=2g(\alpha),
\]
since for each of the two control values only the target configuration $0$ contributes. With
$\alpha=1/2$ and $g(t)=t$ the squared moduli sum to $1$; with $g=\eta$ their sum of values of $\eta$ is
$2\eta(1/2)=\ln2$, so $H_u(\varphi_n)=1$.

(a) By Parseval's identity for the orthonormal family $(\tens{u(x)})_{x\in\Omega}$,
$\ip{\varphi_n}{\varphi_n}=\sum_x\abs{\ip{\tens{u(x)}}{\varphi_n}}^2=1$. Let $A\subseteq\nset{n+1}$.
Since $\varphi_n=\tens{w_0}+\tens{w_1}$, the rank assertion of \cref{lem:rank-entropy}(b) gives
$\rank\mtz A{\varphi_n}\le2$. The reduced state $\rs A{\varphi_n}=\mtz A{\varphi_n}\adj{\mtz A{\varphi_n}}$
is positive semidefinite with trace $1$ and of the same rank, so its entropy is at most $\lb2=1$
(\cref{sec:matrix}).

(c) Let $b$ be as in (c), and write a configuration as $x=(a,y)$ with control value $a\in\nset2$ and
target configuration $y\in\nset2^n$, $y_j=x_{j+1}$. Put
$p(a,y)=\abs{\ip{\tens{(b_i(x_i))_i}}{\varphi_n}}^2$ and
\[
Z(y)=\prod_{j\in\nset n}\conj{b_{j+1}(y_j)(0)},\qquad
W(y)=\prod_{j\in\nset n}c_*\bigl(\conj{b_{j+1}(y_j)(0)}+\conj{b_{j+1}(y_j)(1)}\bigr).
\]
By the formula for $\ip{\tens v}{\varphi_n}$ with $v_i=b_i(x_i)$ and $c_*^2=1/2$,
\[
p(a,y)=\tfrac12\,\bigl\lvert\conj{b_0(a)(0)}\,Z(y)+\conj{b_0(a)(1)}\,W(y)\bigr\rvert^2 .
\]

We use three identities for an orthonormal pair $\beta(0),\beta(1)$ in $\C^{\nset2}$. The matrix $O$
with columns $\beta(0),\beta(1)$ satisfies $\adj OO=1$; as $O$ is square, $O\adj O=1$, that is
$\sum_k\beta(k)(l)\conj{\beta(k)(l')}=\ind{l=l'}$. Expanding the square and using this for all four
pairs $(l,l')$ gives, for $z,w\in\C$,
\[
\sum_{k\in\nset2}\bigl\lvert\conj{\beta(k)(0)}\,z+\conj{\beta(k)(1)}\,w\bigr\rvert^2=\abs z^2+\abs w^2 .
\]
For $j\in\nset n$ and $k\in\nset2$ put $P_j(k)=\abs{b_{j+1}(k)(0)}^2$ and
$Q_j(k)=\abs{c_*(\conj{b_{j+1}(k)(0)}+\conj{b_{j+1}(k)(1)})}^2$. The last identity for
$\beta=b_{j+1}$ with $(z,w)=(1,0)$ and with $(z,w)=(c_*,c_*)$ shows that $P_j$ and $Q_j$ are
probability vectors on $\nset2$. Finally, $\abs{\beta(0)(0)}^2+\abs{\beta(0)(1)}^2=1$, so
\cref{lem:binary-entropy} applied to $\beta(0)(0)$ and $\beta(0)(1)$ in place of $a$ and $b$, for
$\beta=b_{j+1}$, together with $\sum_k\eta(P_j(k))=\hb{P_j(0)}$, $\sum_k\eta(Q_j(k))=\hb{Q_j(0)}$,
$P_j(0)=\abs{\beta(0)(0)}^2$ and $Q_j(0)=\abs{\beta(0)(0)+\beta(0)(1)}^2/2$, gives
\[
\sum_{k\in\nset2}\eta(P_j(k))+\sum_{k\in\nset2}\eta(Q_j(k))\ge\ln2\qquad(j\in\nset n).
\]

Now sum over the control. The squared-modulus identity for $\beta=b_0$ with $z=Z(y)$, $w=W(y)$ gives
\[
\mu(y)=\sum_{a\in\nset2}p(a,y)=\tfrac12\bigl(\abs{Z(y)}^2+\abs{W(y)}^2\bigr)
=\tfrac12\Bigl(\prod_{j\in\nset n}P_j(y_j)+\prod_{j\in\nset n}Q_j(y_j)\Bigr),
\]
an equal mixture of two product distributions on the targets. For $s,t\ge0$,
$\eta(s+t)\le\eta(s)+\eta(t)$, since $\ln s,\ln t\le\ln(s+t)$ when both
are positive and the inequality is an equality when one vanishes. For probability vectors
$p_0,\dots,p_{m-1}$ on $\nset2$,
\[
\sum_{y\in\nset2^m}\eta\Bigl(\prod_{j\in\nset m}p_j(y_j)\Bigr)=\sum_{j\in\nset m}\sum_{k\in\nset2}\eta(p_j(k)),
\]
by induction on $m$: the case $m=0$ is $\eta(1)=0$, and the step splits off the first coordinate and
applies \cref{lem:glue}(a), the remaining product summing to $1$. By these two facts, concavity of
$\eta$ on $[0,\infty)$ and the inequality above,
\[
\begin{aligned}
\sum_{x\in\Omega}\eta(p(x))&\ge\sum_{y}\eta(\mu(y))
\ge\frac12\sum_y\Bigl(\eta\Bigl(\prod_jP_j(y_j)\Bigr)+\eta\Bigl(\prod_jQ_j(y_j)\Bigr)\Bigr)\\
&=\frac12\sum_{j\in\nset n}\Bigl(\sum_k\eta(P_j(k))+\sum_k\eta(Q_j(k))\Bigr)\ge\frac n2\ln2 .
\end{aligned}
\]
Dividing by $\ln2$ gives (c).
\end{proof}

The computational basis $b_i(k)=\bv k$ lies in $\Bloc$, and the product vector
$\tens{(\bv{x_i})_i}$ has the coordinates $\prod_i\ind{y_i=x_i}=\ind{y=x}$, so its inner product with
$\varphi_n$ is $\varphi_n(x)$. The next corollary gives its measurement entropy, and shows that for no
constant $c>0$ in place of $500$ does the bound of \cref{thm:basis} hold for the bases in $\Bloc$.

\begin{corollary}\label{cor:fixed-bases}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $n\in\N$, $\shan{x\mapsto\abs{\varphi_n(x)}^2}=1+\frac n2$.
\item For every real $c>0$ there is $m\in\N$ such that for every family $b$ as in
  \cref{thm:fixed-bases}(c) for $\varphi_m$, with $\alpha=\min\bigl(1-\frac12,\ c\,\avE{\varphi_m}/(m+1)\bigr)$,
  \[
  (m+1)\bigl(\Hb\alpha+\alpha\lb(2-1)\bigr)<\shan{x\mapsto\abs{\ip{\tens{(b_i(x_i))_i}}{\varphi_m}}^2}.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The squared moduli of the coordinates are $\abs{\varphi_n(0)}^2=1/2$, $\abs{\varphi_n(x)}^2=2^{-(n+1)}$
for each of the $2^n$ configurations with $x_0=1$, and $0$ otherwise. Hence the sum of their values
of $\eta$ is $\eta(1/2)+2^n\eta(2^{-(n+1)})=\tfrac12\ln2+\tfrac{n+1}2\ln2$, and dividing by $\ln2$
gives $1+n/2$.

(b) By \cref{thm:fixed-bases}(a) each of the $2^{m+1}$ terms of the mean cut entropy of $\varphi_m$
is at most $1$, so $\avE{\varphi_m}\le1$, and $\avE{\varphi_m}\ge0$ (\cref{lem:glue}(b)). Write
$\alpha_m$ for the $\alpha$ of (b). Then $0\le\alpha_m\le c/(m+1)\to0$, so $\hb{\alpha_m}\to0$ and some
$m\ge1$ has $\hb{\alpha_m}<\frac14\ln2$. As $\lb1=0$, the left side is
$(m+1)\hb{\alpha_m}/\ln2<(m+1)/4\le m/2$, which is at most the right side by \cref{thm:fixed-bases}(c).
\end{proof}

\section{The determinant state and sharpness}\label{sec:antisym}

This section proves \cref{thm:antisym}. Across every cut $A\subseteq\nset r\times\nset r$ the
matricisation of $\psr r$ factors through a space of dimension $\binom{2r}{r}$
(\cref{lem:antisym-rank}), by a decomposition of $\Sym(\nset r)$ into classes determined by $A$ with a
splicing operation on each class (\cref{lem:class-a,lem:class}). The overlap of $\psr r$ with a
product vector is a determinant divided by $\sqrt{r!}$, which Hadamard's inequality bounds
(\cref{lem:antisym-overlap,lem:antisym-coefficient}). The class decomposition is used again in
\cref{sec:cost-entropy}.

\subsection{Classes of permutations along a cut}\label{sec:antisym-classes}

\label{sec:defs-antisym}
\begin{definition}\label{def:antisym-state}
Let $r\in\N$ and consider the site set $\nset r\times\nset r$ with all site dimensions $2$, whose
configurations are the functions $x\colon\nset r\times\nset r\to\nset2$. For a configuration $x$,
$\bv x$ is the standard basis vector, $\bv x(y)=\ind{x=y}$. For $\sigma\in\Sym(\nset r)$ let
$\eperm\sigma$ be the permutation matrix of $\sigma$ read as a configuration: $\eperm\sigma(i,j)=1$ if
$\sigma(i)=j$ and $\eperm\sigma(i,j)=0$ otherwise. The \emph{antisymmetric state} on $r^2$ qubits is
the vector
\[
\psr r=\frac1{\sqrt{r!}}\sum_{\sigma\in\Sym(\nset r)}\sgn\sigma\,\bv{\eperm\sigma},\qquad\text{that is,}\qquad
\psr r(x)=\sum_{\sigma\in\Sym(\nset r)}\ind{x=\eperm\sigma}\,\frac{\sgn\sigma}{\sqrt{r!}}.
\]
\end{definition}

In the rest of this subsection $r\in\N$ and $A\subseteq\nset r\times\nset r$ are fixed.

\begin{definition}\label{def:antisym-rowset}
For $\sigma\in\Sym(\nset r)$ the \emph{row set} of $\sigma$ along $A$ is
$\mathrm{row}_A(\sigma)=\{i\in\nset r:(i,\sigma(i))\in A\}$, and its \emph{class} is the pair
$\mathrm{cls}_A(\sigma)=\bigl(\mathrm{row}_A(\sigma),\,\sigma(\mathrm{row}_A(\sigma))\bigr)$ of subsets
of $\nset r$. For $\sigma,\tau\in\Sym(\nset r)$ let $f^A_{\sigma,\tau}\colon\nset r\to\nset r$ be the
map with $f^A_{\sigma,\tau}(i)=\sigma(i)$ if $(i,\sigma(i))\in A$ and $f^A_{\sigma,\tau}(i)=\tau(i)$
otherwise.
\end{definition}

\begin{lemma}\label{lem:class-a}
Let $\sigma,\tau\in\Sym(\nset r)$.
\begin{enumerate}[label=(\alph*)]
\item $i\in\mathrm{row}_A(\sigma)$ if and only if $(i,\sigma(i))\in A$, and
  $\card{\mathrm{row}_A(\sigma)}=\card{\sigma(\mathrm{row}_A(\sigma))}$.
\item If $\mathrm{row}_A(\sigma)=\mathrm{row}_A(\tau)$, then $(i,\sigma(i))\in A$ if and only if
  $(i,\tau(i))\in A$, for every $i\in\nset r$. If $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$, then
  $\mathrm{row}_A(\sigma)=\mathrm{row}_A(\tau)$.
\item If $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$ and $\sigma(i)=\tau(k)$, then
  $(i,\sigma(i))\in A$ if and only if $(k,\tau(k))\in A$.
\item If $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$, then $f^A_{\sigma,\tau}$ is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) follow from the definition and the injectivity of $\sigma$. (c) If $(i,\sigma(i))\in A$,
then $\sigma(i)\in\sigma(\mathrm{row}_A(\sigma))=\tau(\mathrm{row}_A(\tau))$, so $\sigma(i)=\tau(k')$
with $k'\in\mathrm{row}_A(\tau)$, and $k'=k$ by injectivity of $\tau$; the converse is symmetric.
(d) Let $f^A_{\sigma,\tau}(i)=f^A_{\sigma,\tau}(k)$. If $(i,\sigma(i))$ and $(k,\sigma(k))$ both lie in
$A$ or both outside, injectivity of $\sigma$ or $\tau$ gives $i=k$. If $(i,\sigma(i))\in A$ and
$(k,\sigma(k))\notin A$, then $\sigma(i)=\tau(k)$, and (c) and (b) give $(k,\sigma(k))\in A$, a
contradiction. The remaining mixed case follows by interchanging $i$ and $k$.
\end{proof}

\begin{definition}\label{def:antisym-splice}
\begin{enumerate}[label=(\alph*)]
\item For $\sigma,\tau\in\Sym(\nset r)$ the \emph{splice} $\sigma\ltimes_A\tau\in\Sym(\nset r)$ is the
  map $f^A_{\sigma,\tau}$, a bijection of $\nset r$ by \cref{lem:class-a}(d), if
  $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$, and $\sigma\ltimes_A\tau=\sigma$ otherwise.
\item For a pair $c=(I,J)$ of subsets of $\nset r$, the \emph{class representative} $\theta_c$ is a
  permutation $\sigma$ with $\mathrm{cls}_A(\sigma)=c$, fixed once and for all, if there is one, and
  $\theta_c=1$ otherwise. The \emph{left} and \emph{right factor sets} of $c$ are
  \begin{align*}
  \mathcal L_A(c)&=\{\tau\in\Sym(\nset r):\mathrm{cls}_A(\tau)=c,\ \tau\ltimes_A\theta_c=\tau\},\\
  \mathcal R_A(c)&=\{\tau\in\Sym(\nset r):\mathrm{cls}_A(\tau)=c,\ \theta_c\ltimes_A\tau=\tau\}.
  \end{align*}
\item $\mathcal P_r$ is the set of pairs $(I,J)$ of subsets of $\nset r$ with $\card I=\card J$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:class}
Let $\sigma,\tau,\varrho\in\Sym(\nset r)$.
\begin{enumerate}[label=(\alph*)]
\item If $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$, then for every $i\in\nset r$,
  $(\sigma\ltimes_A\tau)(i)=\sigma(i)$ if $(i,\sigma(i))\in A$ and
  $(\sigma\ltimes_A\tau)(i)=\tau(i)$ otherwise; moreover
  $\mathrm{row}_A(\sigma\ltimes_A\tau)=\mathrm{row}_A(\sigma)$ and
  $\mathrm{cls}_A(\sigma\ltimes_A\tau)=\mathrm{cls}_A(\sigma)$.
\item $\sigma\ltimes_A\sigma=\sigma$.
\item If $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)=\mathrm{cls}_A(\varrho)$, then
  $(\sigma\ltimes_A\tau)\ltimes_A\varrho=\sigma\ltimes_A\varrho$ and
  $\sigma\ltimes_A(\tau\ltimes_A\varrho)=\sigma\ltimes_A\varrho$.
\item If $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$, then
  $\sgn(\sigma\ltimes_A\tau)\,\sgn(\tau\ltimes_A\sigma)=\sgn\sigma\,\sgn\tau$.
\item Let $a,b\colon\Sym(\nset r)\to\C$ satisfy $a(\sigma'\ltimes_A\tau')=a(\sigma')$ and
  $b(\tau'\ltimes_A\sigma')=b(\sigma')$ for all $\sigma',\tau'$ with
  $\mathrm{cls}_A(\sigma')=\mathrm{cls}_A(\tau')$. Then
  \[
  \sum_{\sigma'\in\Sym(\nset r)}\sgn\sigma'\,a(\sigma')\,b(\sigma')
  =\sum_{c\in\mathcal P_r}\Bigl(\sum_{\tau'\in\mathcal L_A(c)}\sgn\tau'\,a(\tau')\Bigr)
  \Bigl(\sgn\theta_c\sum_{\tau'\in\mathcal R_A(c)}\sgn\tau'\,b(\tau')\Bigr).
  \]
\item $\card{\mathcal P_r}=\binom{2r}{r}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The values are those of $f^A_{\sigma,\tau}$, and where $(i,\sigma(i))\notin A$ also
$(i,\tau(i))\notin A$ (\cref{lem:class-a}(b)). (b) is (a) with $\tau=\sigma$, and (c) follows from (a)
and \cref{lem:class-a}(b): all splices involved have the row set of $\sigma$, on which they take the
values of $\sigma$, and elsewhere they take the values of $\varrho$.

(d) Write $\sigma\ltimes_A\tau=\sigma\varphi$ and $\tau\ltimes_A\sigma=\tau\varphi'$. By the
multiplicativity of $\sgn$ it suffices to show $\varphi\varphi'=1$, that is,
$(\sigma\ltimes_A\tau)(k)=\sigma(i)$ for every $i$, where $\tau(k)=(\tau\ltimes_A\sigma)(i)$. If
$(i,\tau(i))\in A$, then $k=i$ and $(i,\sigma(i))\in A$ by \cref{lem:class-a}(b). Otherwise
$\tau(k)=\sigma(i)$, and \cref{lem:class-a}(b) and (c), the latter for the pair $\tau,\sigma$, show
that $(k,\sigma(k))$, $(k,\tau(k))$, $(i,\sigma(i))$ and $(i,\tau(i))$ lie in $A$ together or not at
all; hence none does, and $(\sigma\ltimes_A\tau)(k)=\tau(k)=\sigma(i)$.

(e) Every class lies in $\mathcal P_r$ (\cref{lem:class-a}(a)), so the left side is the sum over
$c\in\mathcal P_r$ of the sums over the fibres $\{\sigma':\mathrm{cls}_A(\sigma')=c\}$, and an empty
fibre has $\mathcal L_A(c)=\emptyset$ and contributes $0$ to both sides. For a nonempty fibre,
$\theta=\theta_c$ lies in it, and by (a), (b) and (c) the maps
$\sigma'\mapsto(\sigma'\ltimes_A\theta,\theta\ltimes_A\sigma')$ and
$(\tau',\tau'')\mapsto\tau'\ltimes_A\tau''$ are inverse bijections between the fibre and
$\mathcal L_A(c)\times\mathcal R_A(c)$. Along them the hypotheses give $a(\sigma')=a(\sigma'\ltimes_A\theta)$
and $b(\sigma')=b(\theta\ltimes_A\sigma')$, and (d) with $(\sgn\theta)^2=1$ gives
$\sgn\sigma'=\sgn\theta\,\sgn(\sigma'\ltimes_A\theta)\,\sgn(\theta\ltimes_A\sigma')$.

(f) Each $I$ has $\binom r{\card I}$ partners $J$, so
$\card{\mathcal P_r}=\sum_{k=0}^r\binom rk^2=\binom{2r}r$ by Vandermonde's identity.
\end{proof}

\subsection{Schmidt rank and normalisation}\label{sec:antisym-rank}

For a configuration $x$ on $\nset r\times\nset r$ and $A\subseteq\nset r\times\nset r$ we write
$x|_A\in\Cf A$ and $x|_{A^c}\in\Cf{A^c}$ for its restrictions, so that $x=\glue{x|_A}{x|_{A^c}}$.

\begin{lemma}\label{lem:antisym-rank}
Let $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item The map $\sigma\mapsto\eperm\sigma$ is injective, $\psr r(\eperm\sigma)=\sgn\sigma/\sqrt{r!}$
  for every $\sigma\in\Sym(\nset r)$, and
  $\sum_xf(x)\psr r(x)=\sum_{\sigma}f(\eperm\sigma)\sgn\sigma/\sqrt{r!}$ for every function $f$ on the
  configurations.
\item $\ip{\psr r}{\psr r}=1$.
\item Let $A\subseteq\nset r\times\nset r$ and $\sigma,\tau\in\Sym(\nset r)$ with
  $\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$. Then $\eperm{\sigma\ltimes_A\tau}$ agrees with
  $\eperm\sigma$ on $A$ and with $\eperm\tau$ on $A^c$.
\item For every $A\subseteq\nset r\times\nset r$, $\rank\mtz A{\psr r}\le\binom{2r}r$ and
  $\rank\mtz A{\psr r}\le r!$.
\item For every $A\subseteq\nset r\times\nset r$, $\ent{\rs A{\psr r}}\le\lb\min\bigl(r!,\binom{2r}r\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The entry $(i,\sigma(i))$ separates $\eperm\sigma$ from $\eperm\tau$ when $\sigma(i)\ne\tau(i)$, so
only the term of $\sigma$ survives in the sum defining $\psr r(\eperm\sigma)$; the last claim follows
by expanding $\psr r(x)$ and exchanging the sums. (b) By (a) with $f=\conj{\psr r}$,
$\ip{\psr r}{\psr r}$ is a sum of $r!$ terms $(\sgn\sigma)^2/r!$. (c) Let $p=(i,j)$, so that
$\eperm\sigma(p)=\ind{\sigma(i)=j}$. By \cref{lem:class}(a) the splice takes the value $\sigma(i)$ at
$i$ if $(i,\sigma(i))\in A$, and then $(i,\tau(i))\in A$, and the value $\tau(i)$ otherwise. In the
two mixed cases ($p\in A$ with $(i,\sigma(i))\notin A$, or $p\notin A$ with $(i,\sigma(i))\in A$) none
of $\sigma(i)$, $\tau(i)$ equals $j$ and all three values at $p$ are $0$; in the other two cases the
claim is immediate.

(d) A configuration $\glue yz$ with $y\in\Cf A$, $z\in\Cf{A^c}$ equals $\eperm\sigma$ exactly when
$y=\eperm\sigma|_A$ and $z=\eperm\sigma|_{A^c}$. Put $a_y(\sigma)=\ind{y=\eperm\sigma|_A}$ and
$b_z(\sigma)=\ind{z=\eperm\sigma|_{A^c}}$. By \cref{def:antisym-state},
\[
\mtz A{\psr r}_{yz}=\psr r(\glue yz)=\frac1{\sqrt{r!}}\sum_{\sigma}\sgn\sigma\,a_y(\sigma)\,b_z(\sigma).
\]
By (c), $a_y(\sigma\ltimes_A\tau)=a_y(\sigma)$ and $b_z(\tau\ltimes_A\sigma)=b_z(\sigma)$ whenever
$\mathrm{cls}_A(\sigma)=\mathrm{cls}_A(\tau)$. By \cref{lem:class}(e), $\mtz A{\psr r}=PQ$ with
$P\in\C^{\Cf A\times\mathcal P_r}$ and $Q\in\C^{\mathcal P_r\times\Cf{A^c}}$,
\[
P_{yc}=\frac1{\sqrt{r!}}\sum_{\tau\in\mathcal L_A(c)}\sgn\tau\,a_y(\tau),\qquad
Q_{cz}=\sgn\theta_c\sum_{\tau\in\mathcal R_A(c)}\sgn\tau\,b_z(\tau).
\]
Hence $\rank\mtz A{\psr r}\le\card{\mathcal P_r}=\binom{2r}r$ by \cref{lem:class}(f). Moreover
$\psr r=\sum_\sigma(\sgn\sigma/\sqrt{r!})\,\bv{\eperm\sigma}$ is a sum of $r!$ product vectors, each
$\bv x$ being the product of the standard basis vectors $\bv{x_p}$, so $\rank\mtz A{\psr r}\le r!$ by
\cref{lem:rank-entropy}(b).

(e) The reduced state $\rs A{\psr r}=\mtz A{\psr r}\adj{\mtz A{\psr r}}$ is positive semidefinite with
trace $\ip{\psr r}{\psr r}=1$ by (b), and its rank equals $\rank\mtz A{\psr r}\le\min\bigl(r!,\binom{2r}r\bigr)$
by (d); the entropy of a state of rank at most $R$ is at most $\lb R$ (\cref{sec:matrix}).
\end{proof}

\subsection{Overlaps with product vectors}\label{sec:antisym-overlap}

\Cref{lem:antisym-overlap}(d) and \cref{lem:antisym-coefficient} are the overlap bound of Bravyi
reported after \cref{thm:antisym} and its consequence for the measurement entropy, for the layout by permutation matrices.

\begin{lemma}\label{lem:antisym-overlap}
\begin{enumerate}[label=(\alph*)]
\item Let $m\in\N$ and $x\colon\nset m\times\nset2\to\R$ with $x_j(c)\ge0$ for all $j,c$. Then
  \[
  \sum_{k\in\nset m}\prod_{j\in\nset m}x_j(\ind{k=j})\le\prod_{j\in\nset m}\bigl(x_j(0)+x_j(1)\bigr).
  \]
\end{enumerate}
Let $r\in\N$, let $u=(u_p)_{p\in\nset r\times\nset r}$ be a family of vectors $u_p$ on $\nset2$, and let
$W_u\in\C^{\nset r\times\nset r}$ be the matrix $(W_u)_{ik}=\prod_{j\in\nset r}\conj{u_{(i,j)}(\ind{k=j})}$.
\begin{enumerate}[label=(\alph*),resume]
\item $\ip{\tens u}{\psr r}=\det W_u/\sqrt{r!}$.
\item $\sum_{k\in\nset r}\abs{(W_u)_{ik}}^2\le\prod_{j\in\nset r}\sum_{c\in\nset2}\abs{u_{(i,j)}(c)}^2$ for
  every $i\in\nset r$.
\item If $\prod_{p\in\nset r\times\nset r}\sum_{k\in\nset2}\abs{u_p(k)}^2=1$, then
  $\abs{\ip{\tens u}{\psr r}}^2\le1/r!$.
\end{enumerate}
\end{lemma}

The hypothesis of (d) says $\ip{\tens u}{\tens u}=1$ (\cref{sec:matrix}); the factors need not have
norm $1$.

\begin{proof}
(a) The right side expands into $\sum_{f\in\nset2^{\nset m}}\prod_jx_j(f_j)$, a sum of nonnegative
terms, and the left side is its part over the image of the injective map $k\mapsto(\ind{k=j})_j$.
(b) By \cref{lem:antisym-rank}(a) with $f=\conj{\tens u}$ and $\eperm\sigma(i,j)=\ind{\sigma(i)=j}$,
\[
\ip{\tens u}{\psr r}=\frac1{\sqrt{r!}}\sum_\sigma\sgn\sigma\prod_{i\in\nset r}\prod_{j\in\nset r}
\conj{u_{(i,j)}(\ind{\sigma(i)=j})}=\frac1{\sqrt{r!}}\sum_\sigma\sgn\sigma\prod_{i\in\nset r}(W_u)_{i\,\sigma(i)},
\]
the Leibniz expansion of $\det W_u^{\mathsf T}=\det W_u$. (c) is (a) with
$x_j(c)=\abs{u_{(i,j)}(c)}^2$. (d) Hadamard's inequality (\cref{sec:matrix}), (c) and the hypothesis
give $\abs{\det W_u}^2\le\prod_i\sum_k\abs{(W_u)_{ik}}^2\le\prod_p\sum_c\abs{u_p(c)}^2=1$, and (b)
gives $\abs{\ip{\tens u}{\psr r}}^2=\abs{\det W_u}^2/r!\le1/r!$.
\end{proof}

\begin{lemma}\label{lem:antisym-coefficient}
Let $r\in\N$ and let $(u(x))_x$, indexed by the configurations $x\colon\nset r\times\nset r\to\nset2$,
be an orthonormal product basis on the qubits $\nset r\times\nset r$ (\cref{sec:defs}). Then
\[
\lb r!\le\shan{x\mapsto\abs{\ip{\tens{u(x)}}{\psr r}}^2}.
\]
\end{lemma}

\begin{proof}
The idea is that every squared coefficient is at most $1/r!$. Put
$p_x=\abs{\ip{\tens{u(x)}}{\psr r}}^2$. By Parseval's identity and \cref{lem:antisym-rank}(b),
$\sum_xp_x=1$; since $\ip{\tens{u(x)}}{\tens{u(x)}}=1$, the hypothesis of
\cref{lem:antisym-overlap}(d) holds for $u(x)$, so $p_x\le1/r!$. Hence
$p_x\ln r!\le-p_x\ln p_x=\eta(p_x)$ for every $x$ (both sides vanish when $p_x=0$), and summing over
$x$ and dividing by $\ln2$ gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:antisym}(a)(i) to (a)(iv)]
Parts (a)(i) to (a)(iv) are \cref{lem:antisym-rank}(b), \cref{lem:antisym-rank}(e),
\cref{lem:antisym-overlap}(d) and \cref{lem:antisym-coefficient}.
\end{proof}

\section{Choi vectors and consistent input-output pairing}\label{sec:pairing}

\subsection{Operator Schmidt rank and Choi vectors}\label{sec:choi}

This subsection collects the facts about Choi vectors used for \cref{thm:unitary,thm:cost}. An
operator whose entries are a function of bounded operator Schmidt rank across $A$ of the pair
configuration has a Choi vector of bounded rank along $\dsum AA$, which with \cref{lem:rank-entropy}
bounds the operator entanglement entropy across $A\mid A^c$ of every unitary close to it
(\cref{lem:rank-closure,lem:choi}). A permutation $\sigma$ of the output factors moves the cut
$\dsum KJ$ to $\dsum K{\sigma(J)}$, and pairing input $i$ with output $i$ turns the Choi vector into a
vector on $n$ sites of dimension $q^2$ whose mean cut entropy is the mean of the operator entanglement
entropies across $K\mid K^c$ (\cref{lem:relabel-pair}), which is how \cref{sec:unitary} applies
\cref{sec:basis} to unitaries.

\subsubsection{Closure properties of the operator Schmidt rank}\label{sec:choi-closure}

\begin{lemma}\label{lem:rank-closure}
Let $\alpha$ and $\beta$ be sets and $S\subseteq\alpha$ finite. A function $F\colon\beta^\alpha\to\C$
on the functions $w\colon\alpha\to\beta$ \emph{depends only on} a set $T\subseteq\alpha$ if
$F(w)=F(w')$ whenever $w$ and $w'$ agree on $T$. For $f\colon\beta^\alpha\to\C$ and $R\in\N$ we write
$\SR SfR$ if there are functions $F_0,\dots,F_{R-1}$ that depend only on $S$ and functions
$G_0,\dots,G_{R-1}$ that depend only on $\alpha\setminus S$ with $f(w)=\sum_{k\in\nset R}F_k(w)\,G_k(w)$
for every $w$. For $n,q\in\N$ and $y,x\in\nset q^n$, the \emph{pair configuration} is
$\pc yx\colon\nset n\to\nset q\times\nset q$, $\pc yx(i)=(y_i,x_i)$. Let $f,g\colon\beta^\alpha\to\C$
and $R,R'\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $F,G\colon\beta^\alpha\to\C$ depend only on $T\subseteq\alpha$, then so does
  $w\mapsto F(w)G(w)$; every constant function depends only on every $T\subseteq\alpha$.
\item If $f$ depends only on $S$, then $\SR Sf1$; every constant function $c\in\C$ satisfies
  $\SR Sc1$.
\item If $\SR SfR$ and $g(w)=f(w)$ for every $w$, then $\SR SgR$.
\item If $\SR SfR$ and $\SR Sg{R'}$, then $\SR S{f+g}{R+R'}$ and $\SR S{fg}{RR'}$, and
  $\SR S{cf}R$ for every $c\in\C$.
\item If $K\in\N$ and $f_0,\dots,f_{K-1}\colon\beta^\alpha\to\C$ satisfy $\SR S{f_l}R$ for every
  $l\in\nset K$, then $\SR S{\textstyle\sum_{l\in\nset K}f_l}{KR}$.
\item If $\alpha$ is finite and $u_i\colon\beta\to\C$ for $i\in\alpha$, then
  $p(w)=\prod_{i\in\alpha}u_i(w_i)$ satisfies $\SR Sp1$.
\item If $C$ is a finite set and $F_c,G_c\colon\beta^\alpha\to\C$ $(c\in C)$ are such that each
  $F_c$ depends only on $S$, each $G_c$ depends only on $\alpha\setminus S$, and
  $f(w)=\sum_{c\in C}F_c(w)G_c(w)$ for every $w$, then $\SR Sf{\card C}$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are the closure properties of the rank of a flattening. For sums one concatenates
decompositions, for $fg$ one takes the termwise products $(F_kF'_{k'})(G_kG'_{k'})$, which depend
only on $S$ and on $\alpha\setminus S$ by (a), for (b) one takes $(F_0,G_0)=(f,1)$, for (f)
$F_0=\prod_{i\in S}u_i(w_i)$ and $G_0=\prod_{i\notin S}u_i(w_i)$, and in (d), (e) and (g) the index
set is renumbered by a bijection.
\end{proof}

\subsubsection{Choi vectors}\label{sec:choi-vectors}

\begin{lemma}\label{lem:choi}
Let $n,q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For all $Y,Y',X,Z\in\C^{\nset q^n\times\nset q^n}$,
  \[
  \nrm{\choi Y}=\frac{\fnrm Y}{\sqrt{q^n}},\qquad \choi{Y-Y'}=\choi Y-\choi{Y'},\qquad
  \ip{\choi X}{\choi Z}=\frac1{q^n}\sum_{y,x\in\nset q^n}\conj{X(y,x)}\,Z(y,x).
  \]
  If $q>0$ and $U\in\Ug{\nset q^n}$, then $\ip{\choi U}{\choi U}=1$.
\item Let $q>0$, $Y\in\C^{\nset q^n\times\nset q^n}$, $A\subseteq\nset n$, $R\in\N$, and
  $f\colon(\nset q\times\nset q)^{\nset n}\to\C$ with $\SR AfR$ and $Y(y,x)=f(\pc yx)$ for all
  $y,x\in\nset q^n$. Then $\rank\mtz{\dsum AA}{\choi Y}\le R$.
\item Let $q>0$, let $U,Y\in\C^{\nset q^n\times\nset q^n}$ with $\ip{\choi U}{\choi U}=1$, let
  $A\subseteq\nset n$, $R\in\N$, and $f\colon(\nset q\times\nset q)^{\nset n}\to\C$ with $\SR AfR$
  and $Y(y,x)=f(\pc yx)$ for all $y,x\in\nset q^n$. Then
  \[
  \ent{\rs{\dsum AA}{\choi U}}\le1+\lb R+\Bigl(\frac{\fnrm{U-Y}}{\sqrt{q^n}}\Bigr)^2\,2n\lb q.
  \]
\item Let $q>0$ and $U\in\Ug{\nset q^n}$. For all $I,J\subseteq\nset n$,
  \[
  \ent{\rs{\dsum I\emptyset}{\choi U}}=\card I\lb q,\qquad
  \ent{\rs{\dsum\emptyset J}{\choi U}}=\card J\lb q.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
A configuration $w$ on $\nset n\sqcup\nset n$ is the same as the pair
$(x,y)=(w\circ\mathrm{inl},w\circ\mathrm{inr})\in\nset q^n\times\nset q^n$, and
$\choi Y(w)=Y(y,x)/\sqrt{q^n}$ (\cref{sec:defs}).

(a) is this substitution, with $\ip{\choi U}{\choi U}=q^{-n}\tr(\adj UU)=q^{-n}q^n=1$ for unitary $U$, as $q>0$.

(b) With $f=\sum_{k\in\nset R}F_kG_k$ and $g(w)=\pc{w\circ\mathrm{inr}}{w\circ\mathrm{inl}}$ we have
$\choi Y=(f\circ g)/\sqrt{q^n}$, and for configurations $u$ on $\dsum AA$ and $v$ on its complement
$g(\glue uv)(i)$ depends only on $u$ if $i\in A$ and only on $v$ otherwise. Fixing configurations
$u_0,v_0$ (they exist since $q>0$), $F_k(g(\glue uv))=F_k(g(\glue u{v_0}))$ and $G_k(g(\glue uv))=G_k(g(\glue{u_0}v))$ because $F_k$ depends only on $A$ and $G_k$ only on $\nset n\setminus A$, so $\mtz{\dsum AA}{\choi Y}=PQ$ with
$P_{uk}=F_k(g(\glue u{v_0}))/\sqrt{q^n}$ and $Q_{kv}=G_k(g(\glue{u_0}v))$, and $P$ has $R$ columns.

(c) Apply \cref{lem:rank-entropy}(a) to $M=\mtz{\dsum AA}{\choi U}$, for which
$M\adj M=\rs{\dsum AA}{\choi U}$ has trace $1$ (\cref{sec:matrix}), and to
$N=\mtz{\dsum AA}{\choi Y}$ of rank at most $R$ by (b); by linearity of the matricisation and (a),
$\fnrm{M-N}=\nrm{\choi{U-Y}}=\fnrm{U-Y}/\sqrt{q^n}$, and $\lb\card{\Cf{\dsum AA}}\le2n\lb q$, since
$\Cf{\dsum AA}$ is a set of configurations on at most $2n$ sites of dimension $q\ge1$.

(d) By \cref{sec:matrix}, $\rs{\dsum I\emptyset}{\choi U}=\Psi\adj\Psi$ with
$\Psi_{u,(v,y)}=U(y,\glue uv)/\sqrt{q^n}$, $u\in\nset q^I$, $v$ the remaining inputs and $y$ the
outputs. Orthonormality of the columns of $U$ gives $(\Psi\adj\Psi)_{uu'}=\ind{u=u'}q^{n-\card I}/q^n$,
so the reduced state is $q^{-\card I}\cdot1$, of entropy $\card I\lb q$ (\cref{sec:matrix}); for
the outputs one uses the rows of $U$.
\end{proof}

\subsubsection{Permutation of tensor factors and pairing}\label{sec:choi-pairing}

\begin{lemma}\label{lem:relabel-pair}
Let $n,q\in\N$, and identify $\nset q\times\nset q$ with $\nset{q^2}$ by the bijection
$(a,b)\mapsto qa+b$. For $z\in\nset{q^2}^n$ with $z_i=(a_i,b_i)$ let $\mathrm{split}(z)$ be the
configuration on $\nset n\sqcup\nset n$ with $\mathrm{split}(z)(\mathrm{inl}(i))=a_i$ and
$\mathrm{split}(z)(\mathrm{inr}(i))=b_i$; $\mathrm{split}$ is a bijection onto the configurations on
$\nset n\sqcup\nset n$. The \emph{pair vector} of $A\in\C^{\nset q^n\times\nset q^n}$ is the vector
$\mathrm{pv}(A)=\choi A\circ\mathrm{split}$ on the site set $\nset n$ with all site dimensions $q^2$,
so that $\mathrm{pv}(A)(z)=A(b,a)/\sqrt{q^n}$, and the \emph{pair matrix} of a vector $a$ on
$\nset{q^2}$ is $\mathrm{pm}(a)\in\C^{\nset q\times\nset q}$, $\mathrm{pm}(a)(y,x)=a(x,y)$. Let
$A,B\in\C^{\nset q^n\times\nset q^n}$.
\begin{enumerate}[label=(\alph*)]
\item For $\pi\in\Sym(\nset n)$: $(\perm\pi A)(y,x)=A(y\circ\pi,x)$ for all $y,x$;
  $\perm\pi\in\Ug{\nset q^n}$; $\fnrm{\perm\pi A}=\fnrm A$; and
  $\perm\pi(\perm{\pi^{-1}}A)=A$.
\item For $\pi\in\Sym(\nset n)$, $\choi{\perm\pi A}(w)=\choi A(w\circ(\mathrm{id}\sqcup\pi))$ for every
  configuration $w$ on $\nset n\sqcup\nset n$, where $\mathrm{id}\sqcup\pi$ maps $\mathrm{inl}(i)$ to
  $\mathrm{inl}(i)$ and $\mathrm{inr}(i)$ to $\mathrm{inr}(\pi(i))$. Let $\iota$ be a finite set,
  $\psi$ a vector on $\nset q^\iota$, $\tau\in\Sym(\iota)$ and $C\subseteq\iota$; then
  \[
  \ent{\rs C{w\mapsto\psi(w\circ\tau)}}=\ent{\rs{\tau^{-1}(C)}\psi}.
  \]
  For $\sigma,\sigma'\in\Sym(\nset n)$ and $K,J\subseteq\nset n$,
  $(\sigma\sqcup\sigma')(\dsum KJ)=\dsum{\sigma(K)}{\sigma'(J)}$, and for $\sigma\in\Sym(\nset n)$,
  \[
  \ent{\rs{\dsum K{\sigma(J)}}{\choi{\perm\sigma A}}}=\ent{\rs{\dsum KJ}{\choi A}}.
  \]
\item For every $K\subseteq\nset n$,
  $\ent{\rs K{\mathrm{pv}(A)}}=\ent{\rs{\dsum KK}{\choi A}}$, and
  \[
  \avE{\mathrm{pv}(A)}=\frac1{2^n}\sum_{K\subseteq\nset n}\ent{\rs{\dsum KK}{\choi A}}.
  \]
  For every function $f$ on the configurations on $\nset n\sqcup\nset n$ with values in a commutative
  additive monoid, $\sum_{z}f(\mathrm{split}(z))=\sum_wf(w)$. Moreover
  \[
  \ip{\mathrm{pv}(A)}{\mathrm{pv}(B)}=\frac1{q^n}\sum_{y,x}\conj{A(y,x)}B(y,x),\qquad
  \nrm{\mathrm{pv}(A)}=\frac{\fnrm A}{\sqrt{q^n}},
  \]
  $\mathrm{pv}(A-B)=\mathrm{pv}(A)-\mathrm{pv}(B)$, $\mathrm{pv}(cA)=c\,\mathrm{pv}(A)$ for $c\in\C$,
  and $\mathrm{pv}(\sum_{k\in T}c_kA_k)=\sum_{k\in T}c_k\,\mathrm{pv}(A_k)$ for every finite family
  $(c_k,A_k)_{k\in T}$.
\item For matrices $W_0,\dots,W_{n-1}\in\C^{\nset q\times\nset q}$ and $z$ with $z_i=(a_i,b_i)$,
  $\mathrm{pv}(\tens W)(z)=\prod_{i}W_i(b_i,a_i)/\sqrt{q^n}$. If $q>0$, then for vectors
  $v_0,\dots,v_{n-1}$ on $\nset{q^2}$,
  \[
  \tens v=\sqrt{q^n}\;\mathrm{pv}\bigl(\tens{(\mathrm{pm}(v_i))_{i\in\nset n}}\bigr),
  \]
  where on the left $\tens v$ is the product vector on $n$ sites of dimension $q^2$. For every vector
  $a$ on $\nset{q^2}$, $\sum_{y,x\in\nset q}\abs{\mathrm{pm}(a)(y,x)}^2=\sum_{k}\abs{a_k}^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
All parts are transports along bijections of configurations. (a) $\perm\pi$ is the permutation
matrix of the bijection $y\mapsto y\circ\pi$ of $\nset q^n$, which gives all four claims. (b) The first identity is (a) read on the output part of $w$. Precomposition with $\tau$ maps
$\Cf C$ and $\Cf{C^c}$ bijectively onto $\Cf{\tau^{-1}(C)}$ and $\Cf{\tau^{-1}(C)^c}$ compatibly with
gluing, so the two reduced states differ by a reindexing, which leaves the entropy unchanged
(\cref{sec:matrix}); the last claim follows from the first identity and this with $\psi=\choi A$ and
$\tau=\mathrm{id}\sqcup\sigma$, since $(\mathrm{id}\sqcup\sigma^{-1})(\dsum K{\sigma(J)})=\dsum KJ$.
(c) $\mathrm{split}$ maps the configurations on $K$ and on $\nset n\setminus K$ onto those on
$\dsum KK$ and on its complement compatibly with gluing, so the entropies agree as in (b) and
averaging over $K$ gives $\avE{\mathrm{pv}(A)}$; the remaining claims follow by the substitution
$w=\mathrm{split}(z)$ from \cref{lem:choi}(a) and entrywise. (d) is the formula
$\mathrm{pv}(A)(z)=A(b,a)/\sqrt{q^n}$ applied to $\tens W$ and to $W_i=\mathrm{pm}(v_i)$, with
$\sqrt{q^n}\ne0$, and the last identity reindexes $\nset q\times\nset q$ as $\nset{q^2}$.
\end{proof}

\subsection{One permutation of tensor factors for all cuts}\label{sec:relabel}

The quantity $\eU U$ of \cref{sec:intro-context} lets every input set $I$ choose its own output set,
while the product-basis bound of \cref{thm:basis} needs a single pairing of inputs with outputs;
\cref{cor:relabelling-choi}, the starting point of \cref{thm:unitary}, gives one permutation
$\sigma$ of the tensor factors that serves all input sets at once. The proof uses only seven
inequalities satisfied by the normalised entropies of a Choi vector (\cref{lem:choi-axioms}), which
\cref{prop:relabelling} exploits.

Throughout, subsets of $\nset n$ are finite sets, $I^c=\nset n\setminus I$, $X\triangle Y$ is the
symmetric difference, and for $\sigma\in\Sym(\nset n)$ we write $\sigma(K)=\{\sigma(k):k\in K\}$.
Sums over $I$, $J$, $K$, $X$, $Y$, $S$ without a range are over all $2^n$ subsets of $\nset n$.

\subsubsection{Entropy inequalities for Choi vectors}\label{sec:relabel-axioms}

\begin{lemma}\label{lem:choi-axioms}
Let $n\in\N$. An \emph{entropy function} on $\nset n$ is a function $e$ that assigns a real number
$e(I,J)$ to every pair of subsets $I,J\subseteq\nset n$ such that for all $I,I',J,J'\subseteq\nset n$:
\begin{enumerate}[label=(E\arabic*)]
\item $0\le e(I,J)$;
\item $e(\emptyset,\emptyset)=0$;
\item $e(I\cap I',J\cap J')+e(I\cup I',J\cup J')\le e(I,J)+e(I',J')$;
\item $\bigl|\card I-\card J\bigr|\le e(I,J)$;
\item $e(I,J')\le e(I,J)+\card{J\triangle J'}$;
\item $\card{J\triangle J'}\le e(I,J)+e(I,J')$;
\item $\card{I\triangle I'}\le e(I,J)+\card{J\triangle J'}+e(I',J')$.
\end{enumerate}
Let $q\ge2$, and for $U\in\C^{\nset q^n\times\nset q^n}$ and $I,J\subseteq\nset n$ put
\[
e_U(I,J)=\frac{\ent{\rs{\dsum IJ}{\choi U}}}{\lb q}.
\]
Then $e_U$ satisfies (E3) for every $U$, and if $U\in\Ug{\nset q^n}$, then $e_U$ is an entropy function
on $\nset n$.
\end{lemma}

\begin{proof}
The map $(I,J)\mapsto\dsum IJ$ commutes with intersection, union and difference, and $\lb q>0$, so
each axiom is an inequality of \cref{lem:site-entropy} for $\psi=\choi U$ divided by $\lb q$. (E3) is
strong subadditivity, \cref{lem:site-entropy}(a), for $T_1=\dsum IJ$, $T_2=\dsum{I'}{J'}$. Let now $U$
be unitary. Then $\choi U$ is a unit vector whose reduced states on $\dsum I\emptyset$ and
$\dsum\emptyset J$ have entropies $\card I\lb q$ and $\card J\lb q$ (\cref{lem:choi}(a),(d)). (E1) and
(E2) hold since the reduced states of a unit vector have nonnegative entropy and the empty set has
entropy $0$ (\cref{sec:matrix}). (E4) is the Araki--Lieb inequality of \cref{lem:site-entropy}(b) for
$\dsum I\emptyset$ and $\dsum\emptyset J$. For (E5), every single site $a\in\nset n\sqcup\nset n$ has
$\ent{\rs{\{a\}}{\choi U}}\le\lb q$ (\cref{sec:matrix}), so subadditivity and the Araki--Lieb inequality
for $\dsum IJ$ and $\{\mathrm{inr}(j)\}$ give $\abs{e_U(I,J\cup\{j\})-e_U(I,J)}\le1$ for
$j\in\nset n\setminus J$. Adding one element at a time and using the triangle inequality, it follows
that $\abs{e_U(I,J\cup B)-e_U(I,J)}\le\card B$ for $B$ disjoint from $J$; applied to the pairs
$(J\cap J',J'\setminus J)$ and $(J\cap J',J\setminus J')$ and added, this gives (E5). (E6) and (E7) are
weak monotonicity,
$\ent{\rs{T_1\setminus T_2}\psi}+\ent{\rs{T_2\setminus T_1}\psi}\le\ent{\rs{T_1}\psi}+\ent{\rs{T_2}\psi}$
(\cref{lem:site-entropy}(a)), for $T_1=\dsum IJ$ and $T_2=\dsum I{J'}$, respectively $T_2=\dsum{I'}J$,
whose differences consist of outputs only, respectively inputs only; in (E7) this gives
$\card{I\triangle I'}\le e_U(I,J)+e_U(I',J)$, and (E5) bounds $e_U(I',J)$ by
$e_U(I',J')+\card{J\triangle J'}$.
\end{proof}

\subsubsection{Walsh functions and parity maps}\label{sec:relabel-walsh}

\begin{lemma}\label{lem:walsh}
Let $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every function $F$ from the subsets of $\nset n$ to an additive commutative monoid, every
  $K\subseteq\nset n$ and every $c\in\R$, $\sum_IF(I^c)=\sum_IF(I)$, $\sum_IF(I\triangle K)=\sum_IF(I)$
  and $\sum_Ic=2^nc$.
\item For every function $f$ from the subsets of $\nset n$ to $\{0,1\}$ there is $S\subseteq\nset n$
  with
  \[
  2^n\cdot\card{\bigl\{X:f(X)\ne\ind{\card{S\cap X}\text{ odd}}\bigr\}}
  \le\card{\bigl\{(X,Y):f(X\triangle Y)\ne f(X)\oplus f(Y)\bigr\}},
  \]
  where $\oplus$ is addition modulo $2$ and $(X,Y)$ runs over pairs of subsets of $\nset n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $I\mapsto I^c$ and $I\mapsto I\triangle K$ are bijections. (b) is the Fourier analysis of the
linearity test of Bellare, Coppersmith, Håstad, Kiwi and Sudan, who prove that the rejection
probability of the test is at least the distance to the linear functions whenever that distance is at
most $1/2$ \cite[Theorem~1.2 and Section~II]{BellareEtAl1996}. In the present form: for
$S,X\subseteq\nset n$ let $\chi_S(X)=(-1)^{\card{S\cap X}}$, and for a real function $g$ on the subsets
let $\hat g(S)=\sum_Xg(X)\chi_S(X)$. From $\card{X\triangle Y}=\card X+\card Y-2\card{X\cap Y}$ and
$S\cap(X\triangle Y)=(S\cap X)\triangle(S\cap Y)$ we get $\chi_S(X\triangle Y)=\chi_S(X)\chi_S(Y)$ and
$\chi_S(X)=\chi_X(S)$; as $X\mapsto X\triangle\{u\}$ with $u\in U$ reverses every sign of $\chi_U$,
$\sum_S\chi_S(X)\chi_S(Y)=\sum_S\chi_{X\triangle Y}(S)=2^n\ind{X=Y}$. Exchanging sums gives Parseval's
identity $\sum_S\hat g(S)^2=2^n\sum_Xg(X)^2$ and the convolution identity
$2^n\sum_X\sum_Yg(X)g(Y)g(X\triangle Y)=\sum_S\hat g(S)^3$. Put $g(X)=(-1)^{f(X)}$, choose $S$
maximising $\hat g$, and let $d$ and $B$ be the two cardinalities of the claim. Since
$\chi_S(X)=(-1)^{\ind{\card{S\cap X}\text{ odd}}}$ and a product of signs is $1$ minus twice the
indicator of a disagreement, $\hat g(S)=2^n-2d$, $\sum_Xg(X)^2=2^n$ and
$\sum_{X,Y}g(X)g(Y)g(X\triangle Y)=4^n-2B$. With $\hat g(S')^3\le\hat g(S)\hat g(S')^2$,
\[
2^n\bigl(4^n-2B\bigr)=\sum_{S'}\hat g(S')^3\le\hat g(S)\sum_{S'}\hat g(S')^2=(2^n-2d)\,4^n,
\]
that is, $2^nd\le B$.
\end{proof}

\begin{lemma}\label{lem:parity}
Let $n\in\N$ and $S\colon\nset n\to\{\text{subsets of }\nset n\}$, $\ell\mapsto S_\ell$. For
$X\subseteq\nset n$ put $L_S(X)=\{\ell\in\nset n:\card{S_\ell\cap X}\text{ odd}\}$, and for
$K\subseteq\nset n$ let $w_{1/4}(K)=(1/4)^{\card K}(3/4)^{n-\card K}$.
\begin{enumerate}[label=(\alph*)]
\item For $P,Q\subseteq\nset n$, $\card{P\triangle Q}$ is even if and only if $\card P$ and $\card Q$ are both
  even or both odd. For all $X,Y\subseteq\nset n$, $L_S(X\triangle Y)=L_S(X)\triangle L_S(Y)$. For
  $i\in\nset n$ and $K\subseteq\nset n$, $\card{\{i\}\cap K}$ is odd if and only if $i\in K$.
\item $w_{1/4}(K)>0$ for every $K$; for every $U\subseteq\nset n$,
  \[
  \sum_Kw_{1/4}(K)\,(-1)^{\card{U\cap K}}=(1/2)^{\card U},\qquad
  \sum_Kw_{1/4}(K)\,\ind{\card{U\cap K}\text{ odd}}=\frac{1-(1/2)^{\card U}}2;
  \]
  and $\sum_Kw_{1/4}(K)=1$, $\sum_Kw_{1/4}(K)\card K=n/4$. For $k\in\N$,
  $\ind{k\text{ odd}}=(1-(-1)^k)/2$.
\item Let $c\in\R$ with $\bigl|\card{L_S(K)}-\card K\bigr|\le c$ for every $K\subseteq\nset n$. Then there
  is $\sigma\in\Sym(\nset n)$ with $\card{L_S(K)\triangle\sigma(K)}\le11c$ for every $K\subseteq\nset n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from $\card{P\triangle Q}=\card P+\card Q-2\card{P\cap Q}$ and
$S\cap(X\triangle Y)=(S\cap X)\triangle(S\cap Y)$. (b) The first sum factorises
as $\prod_{i\in\nset n}\bigl(\frac34\pm\frac14\bigr)$ with the minus sign exactly for $i\in U$; the
other identities follow from it with $U=\emptyset$, $\ind{k\text{ odd}}=(1-(-1)^k)/2$ and
$\card K=\sum_i\ind{\card{\{i\}\cap K}\text{ odd}}$.

(c) If every $S_\ell$ is the singleton $\{\sigma^{-1}(\ell)\}$ for a permutation $\sigma$, then
$L_S(K)=\sigma(K)$ for every $K$. The proof shows that the hypothesis makes all $S_\ell$ but a number
bounded by a multiple of $c$ distinct singletons, defines $\sigma$ from them (Step 4), and charges the
few remaining coordinates to the error, at most $11c$. An empty $S_\ell$ makes $\card{L_S(\nset n)}$ smaller than $n$, and an $S_\ell$ with at least
two elements contributes at least $3/8$ to the $w_{1/4}$-mean of $\card{L_S(K)}$, against $1/4$ for a
singleton and $n/4$ for the mean of $\card K$; so the hypothesis
bounds the number of the others. Put
$m_0=\card{\{\ell:S_\ell=\emptyset\}}$ and $n_2=\card{\{\ell:\card{S_\ell}\ge2\}}$.

Step 1: $m_0\le c$. $L_S(\nset n)=\{\ell:\card{S_\ell}\text{ odd}\}$ is contained in
$\{\ell:S_\ell\ne\emptyset\}$, so $\card{L_S(\nset n)}+m_0\le n$, while the hypothesis for $K=\nset n$ gives
$n-c\le\card{L_S(\nset n)}$.

Step 2: $n_2\le2m_0+8c$. We have
$\card{L_S(K)}=\sum_\ell\ind{\card{S_\ell\cap K}\text{ odd}}$, so by (b)
\[
\sum_Kw_{1/4}(K)\card{L_S(K)}=\sum_{\ell\in\nset n}\frac{1-(1/2)^{\card{S_\ell}}}2,
\]
and by the hypothesis and (b)
$\sum_Kw_{1/4}(K)\card{L_S(K)}\le\sum_Kw_{1/4}(K)(\card K+c)=n/4+c$. For every $k\in\N$,
\[
\frac14+\frac18\ind{k\ge2}-\frac14\ind{k=0}\le\frac{1-(1/2)^k}2:
\]
for $k=0$ and $k=1$ both sides are equal, and for $k\ge2$ the left side is $3/8$ and $(1/2)^k\le1/4$.
Summing this over $k=\card{S_\ell}$, $\ell\in\nset n$, gives $n/4+n_2/8-m_0/4\le n/4+c$.

Step 3. Let $K_0$ be the set of $i\in\nset n$ such that $S_\ell\ne\{i\}$ for every $\ell$. We claim
$L_S(K_0)\subseteq\{\ell:\card{S_\ell}\ge2\}$. If $\card{S_\ell}=0$, then $\card{S_\ell\cap K_0}=0$ is
even. If $S_\ell=\{i\}$, then by (a) $\ell\in L_S(K_0)$ would mean $i\in K_0$, which the definition of
$K_0$ excludes for this $\ell$. Hence $\card{L_S(K_0)}\le n_2$, and the hypothesis for $K_0$ together with
Steps 1 and 2 gives
$\card{K_0}\le\card{L_S(K_0)}+c\le n_2+c\le2m_0+9c\le11c$.

Step 4. For $i\notin K_0$ choose $\lambda(i)$ with $S_{\lambda(i)}=\{i\}$. The map $\lambda$ is
injective on $\nset n\setminus K_0$, since $S_{\lambda(i)}$ determines $i$; extend it to a permutation
$\sigma$ of $\nset n$ with $\sigma(i)=\lambda(i)$ for $i\notin K_0$. Let $K\subseteq\nset n$ and
$\ell\in L_S(K)\triangle\sigma(K)$, and suppose $i=\sigma^{-1}(\ell)\notin K_0$. Then $\ell=\lambda(i)$,
$S_\ell=\{i\}$, and by (a) $\ell\in L_S(K)$ if and only if $i\in K$, that is, if and only if
$\ell\in\sigma(K)$; this contradicts the choice of $\ell$. Hence
$L_S(K)\triangle\sigma(K)\subseteq\sigma(K_0)$, and $\card{L_S(K)\triangle\sigma(K)}\le\card{K_0}\le11c$ by
Step 3.
\end{proof}

\subsubsection{The common permutation}\label{sec:relabel-main}

\begin{proposition}\label{prop:relabelling}
Let $n\in\N$, let $e$ be an entropy function on $\nset n$ (\cref{lem:choi-axioms}), and put
$\mu(I)=\min_{J\subseteq\nset n}e(I,J)$. There is $\sigma\in\Sym(\nset n)$ such that
\[
e\bigl(K,\sigma(K)\bigr)\le312\cdot\frac{\sum_I\mu(I)}{2^n}\qquad\text{for every }K\subseteq\nset n.
\]
\end{proposition}

\begin{proof}
For every $I$ choose a minimiser $m(I)$, a set with $e(I,m(I))=\mu(I)\le e(I,J)$ for every $J$, and
let $\bar\mu=2^{-n}\sum_I\mu(I)$ be the mean of the minima. The minimisers
nearly commute with complements, because (E7) forces $m(I)$ and $m(I^c)$ to be nearly
complementary (Steps 1, 2), and then with symmetric differences, because (E3) glues good pairs on the
disjoint pieces $I\cap J^c$ and $I^c\cap J$ into a good pair on $I\triangle J$ (Step 3).

Step 1: for every $I$, $\card{m(I)^c\triangle m(I^c)}\le\mu(I)+\mu(I^c)$. This is (E7) for
$(I,I^c,m(I),m(I^c))$, since $\card{I\triangle I^c}=n$ and
$\card{m(I)^c\triangle m(I^c)}=n-\card{m(I)\triangle m(I^c)}$.

Step 2: for every $I$, $e(I^c,m(I)^c)\le\mu(I)+2\mu(I^c)$. By (E5),
$e(I^c,m(I)^c)\le e(I^c,m(I^c))+\card{m(I^c)\triangle m(I)^c}$; use Step 1.

Step 3: for all $I,J$,
$e\bigl(I\triangle J,m(I)\triangle m(J)\bigr)\le2\bigl(\mu(I)+\mu(I^c)+\mu(J)+\mu(J^c)\bigr)$.
Axiom (E3) for $(I,J^c,m(I),m(J)^c)$, with the union term dropped by (E1), and Step 2 for $J$ give
$e(I\cap J^c,m(I)\cap m(J)^c)\le\mu(I)+\mu(J)+2\mu(J^c)$; symmetrically
$e(I^c\cap J,m(I)^c\cap m(J))\le\mu(I)+2\mu(I^c)+\mu(J)$. Apply (E3) to these two pairs: their
intersections are empty, so (E2) applies, and since $X\triangle Y=(X\cap Y^c)\cup(X^c\cap Y)$ their
unions are $(I\triangle J,m(I)\triangle m(J))$.

Step 4: by \cref{lem:walsh}(a), $\sum_I\mu(I^c)=\sum_I\mu(I\triangle K)=\sum_I\mu((I\triangle K)^c)=2^n\bar\mu$
for every $K$.

Step 5: for every $K$, $\sum_Ie\bigl(K,m(I)\triangle m(I\triangle K)\bigr)\le2^n\cdot8\bar\mu$, by Step 3
for $(I,I\triangle K)$ and Step 4.

Step 6:
$\sum_I\sum_J\card{m(I\triangle J)\triangle\bigl(m(I)\triangle m(J)\bigr)}\le4^n\cdot9\bar\mu$. For each pair,
(E6) with first argument $I\triangle J$ and Step 3 bound the summand by
$\mu(I\triangle J)+2\mu(I)+2\mu(I^c)+2\mu(J)+2\mu(J^c)$; sum with \cref{lem:walsh}(a) and Step 4.

Step 7: there is $S\colon\nset n\to\{\text{subsets of }\nset n\}$ with
$\sum_I\card{m(I)\triangle L_S(I)}\le2^n\cdot9\bar\mu$, where $L_S$ is the map of \cref{lem:parity}.
For $\ell\in\nset n$ let $f_\ell(X)=\ind{\ell\in m(X)}$, and let $S_\ell$ be the set given by
\cref{lem:walsh}(b) for $f_\ell$. Counting the elements $\ell$ of the sets on the left coordinate by
coordinate gives
\begin{align*}
\sum_I\card{m(I)\triangle L_S(I)}
&=\sum_\ell\card{\bigl\{X:f_\ell(X)\ne\ind{\card{S_\ell\cap X}\text{ odd}}\bigr\}},\\
\sum_I\sum_J\card{m(I\triangle J)\triangle\bigl(m(I)\triangle m(J)\bigr)}
&=\sum_\ell\card{\bigl\{(X,Y):f_\ell(X\triangle Y)\ne f_\ell(X)\oplus f_\ell(Y)\bigr\}},
\end{align*}
so \cref{lem:walsh}(b) for each $\ell$ and Step 6 give
$2^n\sum_I\card{m(I)\triangle L_S(I)}\le4^n\cdot9\bar\mu$.

Step 8: if $S$ is as in Step 7, then $e(K,L_S(K))\le26\bar\mu$ for every $K$. Fix $K$ and $I$. Since
$L_S(K)=L_S(I)\triangle L_S(I\triangle K)$ (\cref{lem:parity}(a)), the set
$\bigl(m(I)\triangle m(I\triangle K)\bigr)\triangle L_S(K)$ is the symmetric difference of
$m(I)\triangle L_S(I)$ and $m(I\triangle K)\triangle L_S(I\triangle K)$, and (E5) gives
\[
e\bigl(K,L_S(K)\bigr)\le e\bigl(K,m(I)\triangle m(I\triangle K)\bigr)
+\card{m(I)\triangle L_S(I)}+\card{m(I\triangle K)\triangle L_S(I\triangle K)}.
\]
Averaging over $I$ bounds the three terms by $8\bar\mu$ (Step 5), $9\bar\mu$ (Step 7) and $9\bar\mu$
(Step 7 after $I\mapsto I\triangle K$).

Step 9. Let $S$ be as in Step 7. By (E4) and Step 8, $\bigl|\card{L_S(K)}-\card K\bigr|\le26\bar\mu$ for every $K$, so
\cref{lem:parity}(c) with $c=26\bar\mu$ gives $\sigma$ with $\card{L_S(K)\triangle\sigma(K)}\le286\bar\mu$.
By (E5) and Step 8,
\[
e\bigl(K,\sigma(K)\bigr)\le e\bigl(K,L_S(K)\bigr)+\card{L_S(K)\triangle\sigma(K)}\le26\bar\mu+286\bar\mu
=312\cdot\frac{\sum_I\mu(I)}{2^n}.
\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{cor:relabelling-choi}]
By \cref{lem:choi-axioms}, $e_U$ is an entropy function. Its minima satisfy
$\lb q\cdot\mu(I)=\min_J\ent{\rs{\dsum IJ}{\choi U}}$, so \cref{prop:relabelling} multiplied by $\lb q$
is the claim.
\end{proof}

\section{Approximation by linear combinations of product unitaries}\label{sec:unitary}

This section proves \cref{thm:coefficient-cost,thm:unitary}. The upper bound starts from one
expansion (\cref{prop:expansion}): after the permutation $\sigma$ of \cref{cor:relabelling-choi} the pair vector
of $U'=\perm{\sigma^{-1}}U$ is a unit vector on $n$ sites of dimension $q^2$ with mean cut entropy at most $312\,\eU U$,
\cref{prop:product-basis} gives a product basis of small measurement entropy, and for each threshold $\tau$ the basis
vectors whose squared coefficient is at least $e^{-\tau}$ give a combination of at most $e^\tau$ products of matrices
within normalised distance $\sqrt{H/\tau}$ of $U'$, where $\sigma$, $U'$ and $H$ do not depend on $\tau$. Each retained
product is approximated by a positive multiple of a convex combination of products of unitaries
(\cref{prop:large-overlap}), the entropy bound is converted into the scale $\Lambda$
(\cref{lem:entropy-conversion}), and the resulting combination is sampled with coefficients of equal
modulus (\cref{lem:sampling}). \Cref{thm:unitary}(b) follows from \cref{thm:coefficient-cost} at
tolerances that tend to $0$, and \cref{thm:unitary}(a) is a rank bound for one cut, averaged over the cuts.

We use the pair vector $\mathrm{pv}(A)$ of $A\in\C^{\nset q^n\times\nset q^n}$ and the pair matrix
$\mathrm{pm}(a)$ of a vector $a$ on $\nset{q^2}$ (\cref{lem:relabel-pair}).

\subsection{Products of matrices and sampling}\label{sec:unitary-tools}

\begin{lemma}\label{lem:product-operator}
Let $n,q\in\N$, let $A_i,B_i\in\Ug{\nset q}$ and $s_{ik}\ge0$ ($i\in\nset n$, $k\in\nset q$) be real, and let
$U\in\Ug{\nset q^n}$. Then, with $P=\tens{\bigl(A_i\diag(s_{i\cdot})\adj{B_i}\bigr)_i}$,
\[
\Bigl|\sum_{y,x\in\nset q^n}\conj{P(y,x)}\,U(y,x)\Bigr|\le\prod_{i\in\nset n}\sum_{k\in\nset q}s_{ik}.
\]
\end{lemma}

\begin{proof}
Put $d(x)=\prod_is_{i,x_i}\ge0$. By the rules for products of one-site matrices (\cref{sec:defs}),
$P=(\tens A)\diag(d)\adj{(\tens B)}$, and by cyclicity of the trace the sum on the left is
$\tr(\adj PU)=\sum_xd(x)X(x,x)$ with $X=\adj{(\tens A)}U(\tens B)$, which is unitary. The entries of a
unitary have modulus at most $1$, so $\abs{\tr(\adj PU)}\le\sum_xd(x)=\prod_i\sum_ks_{ik}$.
\end{proof}

The singular vectors are absorbed into the unitary $X$, so the overlap with a unitary sees only the sums
of the singular values. Harrow and Montanaro prove that a unitary on $n$ qudits whose squared normalised
overlap with some product of normalised one-site matrices is $1-\varepsilon$, with $\varepsilon\le1/2$,
has squared normalised overlap at least $(1-2\varepsilon)^2$ with some product of one-site unitaries
\cite[Lemma~24]{HarrowMontanaro2013}.

\begin{lemma}\label{lem:sampling}
Let $T$ be a finite set and $w\colon T\to\R$ with $\sum_{\omega\in T}w(\omega)=1$. For $m\in\N$ and
$F\colon T^{\nset m}\to\R$ the \emph{expectation} is
\[
\Ex wF=\sum_{\gamma\in T^{\nset m}}\Bigl(\prod_{a\in\nset m}w(\gamma_a)\Bigr)F(\gamma);
\]
in an expression $\Ex w{F(\gamma)}$ the variable $\gamma$ runs over $T^{\nset m}$, with $T$ and $m$ given by
the context.
\begin{enumerate}[label=(\alph*)]
\item For $b\colon T\to\R$ with $\sum_\omega w(\omega)b(\omega)=0$ and $M\in\N$,
  $\Ex w{\gamma\mapsto\sum_{t\in\nset M}b(\gamma_t)}=0$ and
  $\Ex w{\gamma\mapsto(\sum_{t\in\nset M}b(\gamma_t))^2}=M\sum_\omega w(\omega)b(\omega)^2$.
\item Let $w\ge0$, $n,q\in\N$, $B\in\R$, $a\colon T\to\C$ with $\abs{a_\omega}=B$ for every $\omega$,
  and $V_{\omega,i}\in\Ug{\nset q}$ ($\omega\in T$, $i\in\nset n$). For every $\kappa>0$ there are
  $M\in\N$ with $M\le\kappa B^2+2$, $c\colon\nset M\to\C$ with $\abs{c_t}=\abs{c_{t'}}$ for all $t,t'$
  and $\sum_t\abs{c_t}=B$, and $V'_{t,i}\in\Ug{\nset q}$ ($t\in\nset M$, $i\in\nset n$) with
  \[
  \Bigl\|\sum_{t\in\nset M}c_t\tens{V'_t}-\sum_{\omega\in T}w(\omega)a_\omega\tens{V_\omega}\Bigr\|_{\mathrm F}^2\le\frac{q^n}\kappa.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Splitting off the last entry of $\gamma\in T^{\nset{M+1}}$ factors the coefficient
$\prod_aw(\gamma_a)$, so the expectation of a function of $\gamma$ is the $w$-average over the last entry
$\xi$ of the expectation over the first $M$ entries; with $\sum_\xi w(\xi)=1$, the expectation of a
function of the first $M$ entries alone is unchanged. Writing $S_M=\sum_{t\in\nset M}b(\gamma_t)$, induction
on $M$ gives $\Ex w{S_{M+1}}=\Ex w{S_M}+\sum_\xi w(\xi)b(\xi)=0$ and
$\Ex w{S_{M+1}^2}=\Ex w{S_M^2}+2\,\Ex w{S_M}\sum_\xi w(\xi)b(\xi)+\sum_\xi w(\xi)b(\xi)^2$, which is
$(M+1)\sum_\xi w(\xi)b(\xi)^2$; the case $M=0$ is $0=0$.

(b) Since $\sum_\omega w(\omega)=1$, the set $T$ is nonempty, so $B\ge0$. Each
$Z_\omega=a_\omega\tens{V_\omega}$ has $\fnrm{Z_\omega}^2=B^2q^n$, because $\tens{V_\omega}$ is unitary
(\cref{sec:defs}) and a unitary $W$ on a finite set $\kappa'$ has $\fnrm W^2=\sum_b\sum_a\abs{W(a,b)}^2=\card{\kappa'}$,
its columns being unit vectors. Let $M=\lceil\kappa B^2\rceil+1$, so $\kappa B^2<M\le\kappa B^2+2$ and $M>0$,
and put $\Phi=\sum_\omega w(\omega)Z_\omega$. For an entry $(y,x)$, each of the functions
$b=\operatorname{Re}(Z_\cdot(y,x)-\Phi(y,x))$ and $b=\operatorname{Im}(Z_\cdot(y,x)-\Phi(y,x))$ has
$\sum_\omega w(\omega)b(\omega)=0$, and $M^{-2}(\sum_tb(\gamma_t))^2$ summed over all entries and both parts is $\fnrm{M^{-1}\sum_tZ_{\gamma_t}-\Phi}^2$. By (a) its expectation is
$M^{-1}\sum_\omega w(\omega)\fnrm{Z_\omega-\Phi}^2$, and $\sum_\omega w(\omega)(u_\omega-\bar u)^2
=\sum_\omega w(\omega)u_\omega^2-\bar u^2$ for real $u_\omega$ and $\bar u=\sum_\omega w(\omega)u_\omega$ bounds it by
$M^{-1}\sum_\omega w(\omega)\fnrm{Z_\omega}^2=B^2q^n/M\le q^n/\kappa$. Since $w\ge0$, the coefficients
$\prod_aw(\gamma_a)$ are nonnegative with sum $1$, so some $\gamma\in T^{\nset M}$ has
$\fnrm{M^{-1}\sum_tZ_{\gamma_t}-\Phi}^2$ at most the expectation. Then $c_t=a_{\gamma_t}/M$ and
$V'_t=V_{\gamma_t}$ have $\abs{c_t}=B/M$ for every $t$ and $\sum_t\abs{c_t}=B$. The sample may repeat
elements of $T$.
\end{proof}

\subsection{Products with large overlap}\label{sec:truncation}


In the proof of \cref{thm:coefficient-cost} each heavy product $\tens{W_x}$ of \cref{prop:expansion} has
squared normalised overlap at least $\exp(-\tau)$ with a unitary. The proposition below approximates such
a product within Frobenius distance $\varepsilon\exp(-\tau)\sqrt{q^n}/4$ by $\exp(T)$ times a convex
combination of products of unitaries, with a bound on $T$ that does not depend on $n$. Throughout,
$C=(\sqrt q+1)^2$.

\needspace{0.3\textheight}
\begin{proposition}\label{prop:large-overlap}
Let $n,q\in\N$ with $n>0$, let $W\colon\nset n\to\C^{\nset q\times\nset q}$ with $\fnrm{W_i}^2=q$ for every $i$,
let $U'\in\Ug{\nset q^n}$ and $\tau\ge0$ with
\[
\exp(-\tau)\le\Bigl|\frac1{q^n}\sum_{y,x\in\nset q^n}\conj{(\tens W)(y,x)}\,U'(y,x)\Bigr|^2,
\]
and put $C=(\sqrt q+1)^2$. For every $\varepsilon$ with $0<\varepsilon<1$ there are a real $T$ with
$0\le T\le(C/2+1)\tau+\ln(16/\varepsilon)+1$, $N\in\N$, weights $w_j\ge0$ ($j\in\nset N$) with $\sum_jw_j=1$, and
$V_{j,i}\in\Ug{\nset q}$ with
\[
\Bigl\|\tens W-\exp(T)\sum_{j\in\nset N}w_j\tens{V_j}\Bigr\|_{\mathrm F}\le\frac{\varepsilon\exp(-\tau)}4\sqrt{q^n}.
\]
\end{proposition}

The idea of the proof is as follows. After the local singular value decompositions
$W_i=A_i\diag(s_{i\cdot})\adj{B_i}$, the product $\tens W$ is $(\tens A)\diag(S)\adj{(\tens B)}$ with the
diagonal $S_k=\prod_is_{i,k_i}$ ($k\in\nset q^n$). Positive singular values are rounded down on a
logarithmic grid of step $\Delta$, so that a product $S_k$ of positive factors becomes, up to a relative error
$n\Delta$, a power $\exp(\Delta M_k)$ whose integer exponent $M_k$ is a sum of local integers. Zero singular
values receive a separately chosen negative exponent and contribute only an absolute error. A finite Poisson
average of characters of $\mathbb Z/N\mathbb Z$ replaces $\exp(\Delta M_k)$ by a number close to
$\exp(T)r^{\abs{M_k-m_T}}$, where $r=\exp(-\Delta)$ and $T=\Delta m_T$; this agrees with $\exp(\Delta M_k)$
when $M_k\le m_T$ and stays at most $\exp(T)$ when $M_k>m_T$. Since a character of a sum of local
integers is a product of local phases, every term of the average is a product of unitaries. The entries with
$M_k>m_T$, whose rounded product exceeds $\exp(T)$, are not reproduced; their error is at most
$S_k\le\exp(-T)S_k^2$, and the sum of these squared errors is controlled by the fourth moment $\sum_kS_k^4$,
which the overlap hypothesis bounds by $q^n\exp(C\tau)$.

\begin{proof}
Step 1 (finite Poisson weights). Let $N>0$, $0\le r<1$, $\omega=\exp(2\pi\mathrm i/N)$ and
\[
w_j=\frac{(1-r^N)(1-r^2)}{N(1+r^N)\abs{1-r\omega^j}^2}\ge0,\qquad
F_N(a)=\frac{r^a+r^{N-a}}{1+r^N}\quad(a\in\N,\ a\le N).
\]
For $z\in\C$ with $z^N=1$ we have $\abs z=1$ and $\conj z^{N-1-m}=z^{m+1}$, so reflecting the index in the
second sum gives $\sum_{m\in\nset N}(r^m+r^{N-m})\conj z^m=\sum_m(r\conj z)^m+rz\sum_m(rz)^m$. Multiplying by
$\abs{1-rz}^2=(1-r\conj z)(1-rz)\ne0$ and summing the two geometric series gives
$(1-r^N)(1-rz)+rz(1-r^N)(1-r\conj z)=(1-r^N)(1-r^2)$. With $z=\omega^j$,
$w_j=(N(1+r^N))^{-1}\sum_{m\in\nset N}(r^m+r^{N-m})\conj{\omega^j}^{\,m}$. By the orthogonality
$\sum_{j\in\nset N}\omega^{j(a-m)}=N\ind{m=a}$ for $a,m\in\nset N$, this gives
$\sum_jw_j\exp(2\pi\mathrm i\,ju/N)=F_N(\abs u)$ for $u\in\mathbb Z$ with $2\abs u\le N$ (for $u<0$ use the
exponent $N-\abs u$, which leaves $F_N$ unchanged), in particular $\sum_jw_j=F_N(0)=1$. Finally
$r^a\le F_N(a)\le\min(1,r^a+r^{N-a})$ for $a\le N$: the lower bound because $r^{N+a}\le r^{N-a}$, the
bound $r^a+r^{N-a}$ because $1+r^N\ge1$, and the bound $1$ because $(1-r^a)(1-r^{N-a})\ge0$.

Step 2 (diagonal truncation). Let $s_{il}\ge0$ be real ($i\in\nset n$, $l\in\nset q$),
$S_k=\prod_{i\in\nset n}s_{i,k_i}$ for $k\in\nset q^n$, $0<\Delta\le1$, $\xi>0$ and $T_0\in\R$. We claim that
there are a real $T$ with $T_0\le T\le T_0+1$, $N\in\N$, weights $w_j\ge0$ ($j\in\nset N$) with $\sum_jw_j=1$
and $z_{j,i,l}\in\C$ with $\abs{z_{j,i,l}}=1$ such that for every $k\in\nset q^n$
\begin{equation}\label{eq:diagonal-truncation}
\Bigl|S_k-\exp(T)\sum_{j\in\nset N}w_j\prod_{i\in\nset n}z_{j,i,k_i}\Bigr|
\le n\Delta S_k+2\xi+2\exp(-T_0)S_k^2 .
\end{equation}
Put $m_T=\lceil T_0/\Delta\rceil$ and $T=\Delta m_T$, so $T_0\le T\le T_0+1$. For $s_{il}>0$ let
$m_{il}=\lfloor\ln(s_{il})/\Delta\rfloor$; with $A$ the sum of the $\abs{m_{il}}$ over the positive $s_{il}$,
$C_0=\lceil\abs{\ln\xi}/\Delta\rceil$ and $B_0=A+\abs{m_T}+C_0$, let $m_{il}=-B_0$ for $s_{il}=0$. Put
$M_k=\sum_im_{i,k_i}$ and $u_k=M_k-m_T$. If all factors of $S_k$ are positive, then
$\ln S_k-\Delta M_k=G\in[0,n\Delta]$, and $1-G\le\exp(-G)\le1$ gives
$0\le S_k-\exp(\Delta M_k)\le n\Delta S_k$. If a factor vanishes, then $S_k=0$ and
$M_k\le-B_0+A=-\abs{m_T}-C_0$, so $u_k\le0$ and $\exp(\Delta M_k)\le\xi$. In both cases
$\abs{S_k-\exp(\Delta M_k)}\le n\Delta S_k+\xi$.

The characters below have to see the exponent $u_k$ measured from the level $T$, and a character of
$\mathbb Z/N\mathbb Z$ evaluated at a sum of local integers factorises over the sites only if the offset $m_T$
is itself assigned to the sites. It is assigned to the site $0$, the same for every $k$: with
$m'_{il}=m_{il}-\ind{i=0}\,m_T$ we have $\sum_im'_{i,k_i}=u_k$ for every $k$, which uses $n>0$. Let
$c_0=\max\bigl(0,\lceil(T+\abs{\ln\xi})/\Delta\rceil\bigr)$, $N=2\max_k\abs{u_k}+2c_0+1$ (the maximum over the
empty set being $0$), $r=\exp(-\Delta)$, $w_j$ the weights of Step 1 and
\[
z_{j,i,l}=\exp\Bigl(\frac{2\pi\mathrm i\,j\,m'_{il}}N\Bigr),\qquad
\prod_{i\in\nset n}z_{j,i,k_i}=\exp\Bigl(\frac{2\pi\mathrm i\,j\,u_k}N\Bigr).
\]
Since $2\abs{u_k}\le N$, Step 1 gives $\sum_jw_j\prod_iz_{j,i,k_i}=F_N(a)$ with $a=\abs{u_k}$, and
$N-a\ge c_0$ gives $\exp(T)r^{N-a}\le\exp(-\abs{\ln\xi})\le\xi$.
If $u_k\le0$, then $\exp(T)r^a=\exp(\Delta M_k)$ and $0\le\exp(T)F_N(a)-\exp(\Delta M_k)\le\exp(T)r^{N-a}\le\xi$,
so the error in \eqref{eq:diagonal-truncation} is at most $n\Delta S_k+2\xi$; this case also contains the
entries with $S_k>\exp(T)$ whose rounded product does not exceed $\exp(T)$. If $u_k>0$, the rounded product
exceeds $\exp(T)$: all factors are positive, $S_k\ge\exp(\Delta M_k)>\exp(T)$, and
$0\le\exp(T)F_N(a)\le\exp(T)\le S_k$, so the error is at most $S_k\le\exp(-T)S_k^2\le\exp(-T_0)S_k^2$.

Step 3 (return to matrices). Let $A_i,B_i\in\Ug{\nset q}$, $s_{il}$, $\Delta$, $\xi$, $T_0$ as in Step 2, and take
$T,N,w,z$ from there and $V_{j,i}=A_i\diag(z_{j,i,\cdot})\adj{B_i}$, which is unitary because a diagonal
matrix with entries of modulus $1$ is unitary. By the rules for products of one-site matrices
(\cref{sec:defs}), $\tens{(A_i\diag(d_i)\adj{B_i})_i}=(\tens A)\diag\bigl(k\mapsto\prod_id_i(k_i)\bigr)\adj{(\tens B)}$
for diagonals $d_i$, so $\tens{(A_i\diag(s_{i\cdot})\adj{B_i})_i}-\exp(T)\sum_jw_j\tens{V_j}=(\tens A)\diag(b)\adj{(\tens B)}$,
where $b_k$ is the number inside the modulus in \eqref{eq:diagonal-truncation}. Multiplication by unitaries
on either side preserves the Frobenius norm, $\fnrm{XZ\adj Y}=\fnrm Z$ for unitary $X,Y$, so this matrix has
Frobenius norm $(\sum_k\abs{b_k}^2)^{1/2}$, and \eqref{eq:diagonal-truncation} with the triangle inequality
for the Euclidean norm gives
\begin{equation}\label{eq:product-truncation}
\Bigl\|\tens{\bigl(A_i\diag(s_{i\cdot})\adj{B_i}\bigr)_i}-\exp(T)\sum_{j\in\nset N}w_j\tens{V_j}\Bigr\|_{\mathrm F}
\le n\Delta\Bigl(\sum_kS_k^2\Bigr)^{1/2}+2\xi\sqrt{q^n}+2\exp(-T_0)\Bigl(\sum_kS_k^4\Bigr)^{1/2}.
\end{equation}

Step 4 (fourth moment). Let $s_{il}\ge0$ with $\sum_ls_{il}^2=q$ for every $i$, $f_i=q^{-1}\sum_ls_{il}$, and
suppose $\exp(-\tau/2)\le\prod_if_i$. Then $\sum_kS_k^2=\prod_i\sum_ls_{il}^2=q^n$. For each $i$,
$0\le s_{il}\le\sqrt q$ gives $(s_{il}^2-1)^2=(s_{il}+1)^2(s_{il}-1)^2\le C(s_{il}-1)^2$, and with
$\sum_l(s_{il}-1)^2=2q(1-f_i)$ and $\sum_ls_{il}^4=\sum_l(s_{il}^2-1)^2+2\sum_ls_{il}^2-q$ we get
$\sum_ls_{il}^4\le q+2Cq(1-f_i)\le q\exp(2C(1-f_i))$. Every $f_i$ is positive, since the product is
positive, so $1-f_i\le-\ln f_i$ gives $\sum_i(1-f_i)\le-\ln\prod_if_i\le\tau/2$, and
$\sum_kS_k^4=\prod_i\sum_ls_{il}^4\le q^n\exp(2C\sum_i(1-f_i))\le q^n\exp(C\tau)$. Thus only the mean $f_i$ of
the singular values at each site enters, through $\sum_i(1-f_i)\le\tau/2$, and no bound on $\max_kS_k$ is
needed.

Assembly. The singular value decomposition (\cref{sec:matrix}) gives $A_i,B_i\in\Ug{\nset q}$ and real
$s_{il}\ge0$ with $W_i=A_i\diag(s_{i\cdot})\adj{B_i}$ and $\sum_ls_{il}^2=\fnrm{W_i}^2=q$. The hypothesis
excludes $q=0$, since then $q^n=0$ and the normalised overlap is $0<\exp(-\tau)$ by the convention for
division by zero. By \cref{lem:product-operator} the modulus in the hypothesis is at most
$q^{-n}\prod_i\sum_ls_{il}=\prod_if_i$, so $\exp(-\tau/2)\le\prod_if_i$, and Step 4 applies. Put
\[
\xi=\frac{\varepsilon\exp(-\tau)}{32},\qquad\Delta=\frac\xi n,\qquad
T_0=\Bigl(\frac C2+1\Bigr)\tau+\ln\frac{16}\varepsilon ,
\]
so that $0<\Delta\le\xi\le1$ and $T_0\ge0$. Step 3 gives $T$, $N$, $w$ and $V$ with
$0\le T_0\le T\le(C/2+1)\tau+\ln(16/\varepsilon)+1$, and by Step 4 the three terms of
\eqref{eq:product-truncation} are at most $\xi\sqrt{q^n}$, $2\xi\sqrt{q^n}$ and
$2\exp(-T_0+C\tau/2)\sqrt{q^n}=\frac{\varepsilon\exp(-\tau)}8\sqrt{q^n}$. Their sum is
$\frac7{32}\varepsilon\exp(-\tau)\sqrt{q^n}\le\frac14\varepsilon\exp(-\tau)\sqrt{q^n}$.
\end{proof}

\subsection{The bounds at fixed \texorpdfstring{$n$}{n}}\label{sec:unitary-bounds}

For $q>0$ and $U\in\Ug{\nset q^n}$ we have $\eU U\ge0$, since every entropy in the minima is
nonnegative (\cref{lem:choi}, \cref{sec:matrix}).

\begin{proposition}\label{prop:expansion}
Let $q,n\in\N$ with $q\ge2$ and $n>0$, and let $U\in\Ug{\nset q^n}$. There are
$\sigma\in\Sym(\nset n)$, $U'\in\Ug{\nset q^n}$ with $\perm\sigma U'=U$, a real $H$ with
$0\le H\le n\,\fent{q^2}{156000\,\eU U/n}$, and matrices $W_{x,i}\in\C^{\nset q\times\nset q}$
($x\in\nset{q^2}^n$, $i\in\nset n$) with $\fnrm{W_{x,i}}^2=q$, such that, with
$d_x=q^{-n}\sum_{y,z}\conj{(\tens{W_x})(y,z)}\,U'(y,z)$, the pair vectors $\mathrm{pv}(\tens{W_x})$ are
orthonormal, $\sum_x\abs{d_x}^2=1$, $\abs{d_x}\le1$ for every $x$, and for every
$\tau>0$ there is $L\subseteq\nset{q^2}^n$ with $\abs{d_x}^2\ge\exp(-\tau)$ for $x\in L$, $\card L\le\exp\tau$ and
\[
\frac{\fnrm{U'-\sum_{x\in L}d_x\tens{W_x}}}{\sqrt{q^n}}\le\sqrt{H/\tau}.
\]
\end{proposition}

Here $H$ is in nats and $\eU U$ in bits. The data $\sigma$, $U'$, $H$ and $W$ are chosen before the
threshold $\tau$; only $L$ depends on it.

\begin{proof}
By \cref{cor:relabelling-choi} there is $\sigma\in\Sym(\nset n)$ with
$\ent{\rs{\dsum K{\sigma(K)}}{\choi U}}\le312\,\eU U$ for every $K\subseteq\nset n$. Let
$U'=\perm{\sigma^{-1}}U$, which is unitary with $\perm\sigma U'=U$ (\cref{lem:relabel-pair}(a)), and
$\psi=\mathrm{pv}(U')$, a unit vector on $n$ sites of dimension $q^2$. By \cref{lem:relabel-pair,lem:choi}
the entropy of $\psi$ across the cut at $K$ is
$\ent{\rs{\dsum KK}{\choi{U'}}}=\ent{\rs{\dsum K{\sigma(K)}}{\choi U}}$, so
$0\le\avE\psi\le312\,\eU U$, each entropy being nonnegative.

\Cref{prop:product-basis} with $d=q^2\ge2$ gives an orthonormal product basis
$(v(x))_{x\in\nset{q^2}^n}$ with
\[
H=\sum_x\eta(p_x)\le n\,\fent{q^2}{500\,\avE\psi/n}\le n\,\fent{q^2}{156000\,\eU U/n},
\qquad p_x=\abs{\ip{\tens{v(x)}}\psi}^2,
\]
the second inequality because $\fent{q^2}\cdot$ is nondecreasing on $[0,\infty)$ (\cref{lem:fd}). Since
the basis is orthonormal, $\sum_xp_x=1$, so $0\le p_x\le1$ for every $x$ and $H\ge0$.

Let $N_{x,i}=\sum_k\abs{v(x)_i(k)}^2$; then $\prod_iN_{x,i}=\nrm{\tens{v(x)}}^2=1$, so every
$N_{x,i}>0$. Put $W_{x,i}=\sqrt{q/N_{x,i}}\,\mathrm{pm}(v(x)_i)$, so that $\fnrm{W_{x,i}}^2=q$ and
$\tens{v(x)}=\mathrm{pv}(\tens{W_x})$ by \cref{lem:relabel-pair}, the scalars multiplying to $1$.
Hence, by \cref{lem:relabel-pair}, $\ip{\tens{v(x)}}\psi=d_x$ and $\abs{d_x}^2=p_x\le1$; the pair
vectors $\mathrm{pv}(\tens{W_x})=\tens{v(x)}$ are orthonormal and $\sum_x\abs{d_x}^2=\sum_xp_x=1$.

Given $\tau>0$, let $L=\{x:e^{-\tau}\le p_x\}$. As in the proof of \cref{thm:sublinear}: $\card L\le e^\tau$,
since every $x\in L$ contributes at least $e^{-\tau}$ to $\sum_xp_x=1$; for $x\notin L$,
$\eta(p_x)=p_x\ln(1/p_x)\ge\tau p_x$, so $\sum_{x\notin L}p_x\le H/\tau$; and, the $\tens{v(x)}$ being
orthonormal, $\nrm{\psi-\sum_{x\in L}d_x\tens{v(x)}}^2=1-\sum_{x\in L}p_x=\sum_{x\notin L}p_x$. Since
$\mathrm{pv}$ is linear, $\mathrm{pv}\bigl(U'-\sum_{x\in L}d_x\tens{W_x}\bigr)=\psi-\sum_{x\in L}d_x\tens{v(x)}$,
and $\nrm{\mathrm{pv}(A)}=\fnrm A/\sqrt{q^n}$ (\cref{lem:relabel-pair}) gives the bound.
\end{proof}

\begin{lemma}\label{lem:entropy-conversion}
For $q\ge2$, $n\in\N$ and $E_0\ge0$, with $C_1=156000\bigl(1+(1+8\ln q)/\ln2\bigr)$,
\[
n\,\fent{q^2}{156000\,E_0/n}\le C_1E_0\ln(2+n/E_0).
\]
\end{lemma}

\begin{proof}
The left-hand side is $0$ if $n=0$, and also if $E_0=0$ because $\fent{q^2}0=0$ (\cref{lem:fd}), while the
right-hand side is nonnegative. Otherwise put $x=156000\,E_0/n>0$, $d=q^2$ and $\ell=\ln(2+n/E_0)\ge\ln2$. We
first show $\fent dx\le x(1+4\ln d+\ln(2+1/x))$. Let $m=\min(1-1/d,x)$, so $\fent dx=m\ln(d-1)+\hb m$. If
$x\le1-1/d$, then $m=x<1$, and $\hb x\le x(1-\ln x)$ (multiply $\ln\frac1{1-x}\le\frac1{1-x}-1$ by
$1-x>0$), $\ln(d-1)\le\ln d$ and $-\ln x\le\ln(2+1/x)$ give the claim. If $x>1-1/d$, then $x\ge1/2$ and
$\fent dx\le\ln d+\ln2\le2\ln d\le4x\ln d$. With $\ln d=2\ln q$ and $1/x\le n/E_0$,
\[
n\,\fent dx\le nx(1+8\ln q+\ell)=156000\,E_0(1+8\ln q+\ell)
\le156000\,E_0\,\ell\Bigl(1+\frac{1+8\ln q}{\ln2}\Bigr)=C_1E_0\ell.\qedhere
\]
\end{proof}

\subsection{Proofs of \texorpdfstring{\cref{thm:coefficient-cost,thm:unitary}}{the theorems on unitaries}}\label{sec:unitary-proof}

\begin{proof}[Proof of \cref{thm:coefficient-cost}]
Write $R=\sqrt{q^n}$, $C=(\sqrt q+1)^2$, $C_1$ as in \cref{lem:entropy-conversion}, and
$F_\varepsilon=1+\Lambda/\varepsilon^2+\lb(1/\varepsilon)$ for $0<\varepsilon<1$. Since $\eU U\ge0$
(the sentence before \cref{prop:expansion}), $\lb(2+n/\eU U)\ge1$, so $\Lambda\ge0$, and with $\lb(1/\varepsilon)>0$ we get $F_\varepsilon\ge1$.

The case $n=0$. Here $\nset q^0$ has one element, $\Sym(\nset0)$ consists of the identity $\pi$, and the
product $\tens{V_0}$ of the empty family is the $1\times1$ matrix $1$. For every $\varepsilon$ take
$M=1$, $c_0$ the sole entry of $U$ and $V_0$ the empty family. Then $\perm\pi c_0\tens{V_0}=U$, the error
is $0$, and $\abs{c_0}\le1$ since $U$ is unitary, so
$\lb(1+M+\abs{c_0})\le\lb3\le2\le\Cq\,q\lb q\,F_\varepsilon$.

The case $n>0$. Take $\sigma$, $U'$, $H$, $W$ and $d$ from \cref{prop:expansion}; they do not depend on
$\varepsilon$, and $\pi=\sigma$ will serve for every $\varepsilon$. By \cref{lem:entropy-conversion} with
$E_0=\eU U$,
\[
H\le n\,\fent{q^2}{156000\,\eU U/n}\le C_1\,\eU U\ln\bigl(2+n/\eU U\bigr)=C_1\ln2\,\Lambda,
\]
where at $\eU U=0$ both sides of the last equality are $0$. Fix $\varepsilon$ with $0<\varepsilon<1$.

Step 1: the retained products. Let $\tau=1+16H/\varepsilon^2\ge1$, and let $L$ be the set of
\cref{prop:expansion} for $\tau$. Since $16H\le\varepsilon^2\tau$, the combination
$\Phi=\sum_{x\in L}d_x\tens{W_x}$ has $\fnrm{U'-\Phi}\le R\sqrt{H/\tau}\le\varepsilon R/4$. As $U'$ is
unitary, $\fnrm{U'}=R$, and since $\varepsilon/4<1$ the set $L$ is nonempty; $d_x\ne0$ for
$x\in L$ because $\abs{d_x}^2\ge e^{-\tau}$.

Step 2: approximation of each retained product. For $x\in L$, \cref{prop:large-overlap} with $W_x$, $U'$,
$\tau$ and $\varepsilon$ gives $T_x$ with $0\le T_x\le(C/2+1)\tau+\ln(16/\varepsilon)+1$, $N_x\in\N$,
weights $w_{x,j}\ge0$ with $\sum_jw_{x,j}=1$ and unitaries $V_{x,j,i}$ with
$\fnrm{\tens{W_x}-e^{T_x}\sum_jw_{x,j}\tens{V_{x,j}}}\le\varepsilon e^{-\tau}R/4$. Let
\[
\Phi'=\sum_{x\in L}d_x\,e^{T_x}\sum_{j\in\nset{N_x}}w_{x,j}\tens{V_{x,j}},\qquad B=\sum_{x\in L}\abs{d_x}e^{T_x}.
\]
By the triangle inequality, $\abs{d_x}\le1$ and $\card L\le e^\tau$,
$\fnrm{\Phi-\Phi'}\le\card L\,\varepsilon e^{-\tau}R/4\le\varepsilon R/4$. Since $L$ is nonempty and
every $d_x\ne0$, $B>0$, and $\abs{d_x}\le1$ with the bounds on $T_x$ and $\card L$ give
\[
B\le\card L\exp\bigl((C/2+1)\tau+\ln(16/\varepsilon)+1\bigr)\le B_*,\qquad
B_*=\frac{16}\varepsilon\exp\bigl((C/2+2)\tau+1\bigr).
\]

Step 3: sampling with equal moduli. On the finite set of pairs $(x,j)$ with $x\in L$ and $j\in\nset{N_x}$
put $p_{x,j}=\abs{d_x}e^{T_x}w_{x,j}/B\ge0$ and $a_{x,j}=B\,d_x/\abs{d_x}$. Summing first over $j$ gives
$\sum p_{x,j}=1$; moreover $\abs{a_{x,j}}=B$ and $p_{x,j}a_{x,j}=d_xe^{T_x}w_{x,j}$, so
$\sum_{x,j}p_{x,j}a_{x,j}\tens{V_{x,j}}=\Phi'$. \Cref{lem:sampling}(b) with $\kappa=4/\varepsilon^2$ gives
$M\le4B^2/\varepsilon^2+2$, coefficients $c\colon\nset M\to\C$ of equal modulus with $\sum_t\abs{c_t}=B$
and unitaries $V'_{t,i}$ such that $Y'=\sum_tc_t\tens{V'_t}$ has $\fnrm{Y'-\Phi'}^2\le\varepsilon^2R^2/4$,
that is $\fnrm{Y'-\Phi'}\le\varepsilon R/2$.

Step 4: the error. By the triangle inequality,
$\fnrm{U'-Y'}\le\varepsilon R/4+\varepsilon R/4+\varepsilon R/2=\varepsilon R$. Since $\perm\sigma U'=U$ and
$\fnrm{\perm\sigma A}=\fnrm A$ (\cref{lem:relabel-pair}),
$\fnrm{U-\perm\sigma Y'}=\fnrm{\perm\sigma(U'-Y')}\le\varepsilon R$.

Step 5: the cost. Put $\beta=(C/2+2)\tau+1$ and $Q=B_*^2/\varepsilon^2$. Then $B_*=(16/\varepsilon)e^\beta\ge1$ and,
as $\varepsilon<1$, $Q\ge B_*\ge1$. Hence $B\le Q$, $M\le4Q+2$ and $1+M+B\le5Q+3\le8Q$, so
\[
\ln(1+M+B)\le\ln8+2\ln B_*-2\ln\varepsilon=\ln8+2\ln16+2\beta-4\ln\varepsilon .
\]
Here $2\beta=C+6+16(C+4)H/\varepsilon^2\le C+6+16(C+4)C_1\ln2\,\Lambda/\varepsilon^2$. Dividing by $\ln2$ and
using $\ln8+2\ln16=11\ln2$,
\[
\lb(1+M+B)\le\Bigl(11+\frac{C+6}{\ln2}\Bigr)+16(C+4)C_1\frac\Lambda{\varepsilon^2}+4\lb\frac1\varepsilon
\le K\,F_\varepsilon,\qquad K=11+\frac{C+6}{\ln2}+16(C+4)C_1+4,
\]
since the three coefficients are nonnegative and at most $K$, and the three factors $1$,
$\Lambda/\varepsilon^2$ and $\lb(1/\varepsilon)$ are nonnegative. It remains to bound $K$. Let
$l=\lb q\ge1$. From $(\sqrt q-1.4142)^2\ge0$ we get $2.8284\sqrt q\le q+2$, so, as $q\ge2$,
$C+4=q+2\sqrt q+5\le4.91423\,q$. The bound $\ln2>0.6931471803$ gives $1/\ln2<1.4427$, so
$(C+6)/\ln2\le2(C+6)\le9.82846\,q+4$ and $C_1=156000(1+1/\ln2+8l)\le156000\cdot10.4427\,l$. As
$16\cdot4.91423\cdot156000\cdot10.4427<128089303$, $q\le ql$ and $ql\ge2$,
\[
K\le19+9.82846\,q+128089303\,ql\le129000000\,ql=\Cq\,ql .
\]
As $\sum_t\abs{c_t}=B$, the data $\pi=\sigma$, $M$, $c$ and $V'$ satisfy both bounds of the theorem.
\end{proof}

\begin{proof}[Proof of \cref{thm:unitary}(a)]
Fix $I\subseteq\nset n$, put $Y=\sum_ac_a\tens{V_a}$ and let $\delta=\fnrm{U-\perm\pi Y}/\sqrt{q^n}$. Take
$J=\pi(I)$ and $U'=\perm{\pi^{-1}}U$, so that
$\ent{\rs{\dsum I{\pi(I)}}{\choi U}}=\ent{\rs{\dsum II}{\choi{U'}}}$ and
$\fnrm{U'-Y}=\fnrm{U-\perm\pi Y}$ (\cref{lem:relabel-pair}). Write $Y(y,x)=f(\pc yx)$ with
$f(w)=\sum_ac_a\prod_iV_{a,i}(w(i))$; each product has $\operatorname{SR}_I\le1$, so $\SR IfM$
(\cref{lem:rank-closure}), and the matricisation of $\choi Y$ across $\dsum II$ has rank at most $M$
(\cref{lem:choi}(b)). The vector $\choi{U'}$ is a unit vector and
$\nrm{\choi{U'}-\choi Y}=\fnrm{U'-Y}/\sqrt{q^n}=\delta$ (\cref{lem:choi}(a)), so \cref{lem:rank-entropy}(a)
for the matricisations across $\dsum II$ gives
$\ent{\rs{\dsum II}{\choi{U'}}}\le1+\lb M+\delta^2\lb\card{\Cf{\dsum II}}$. Here
$\card{\Cf{\dsum II}}=q^{2\card I}$, so $\lb\card{\Cf{\dsum II}}=2\card I\lb q$, and therefore
\[
\min_{J\subseteq\nset n}\ent{\rs{\dsum IJ}{\choi U}}\le1+\lb M+\delta^2\cdot2\card I\lb q
\qquad(I\subseteq\nset n).
\]
The cut $\dsum IJ$ and its complement $\dsum{I^c}{J^c}$ give reduced states of equal entropy
(\cref{sec:matrix}), and $J\mapsto J^c$ is a bijection, so the minimum for $I^c$ equals the minimum for
$I$; the bound for $I^c$ therefore holds for $I$ with $n-\card I$ in place of $\card I$. Averaging the
smaller of the two bounds over the $2^n$ sets $I$ gives (a).
\end{proof}

\begin{proof}[Proof of \cref{thm:unitary}(b)]
Write $e_n=\eU{U_n}\ge0$ and $x_n=e_n/n$, with $x_0=0$; all limits are along $n\to\infty$.

Forward direction. Assume $x_n\to0$. Let $\Lambda_n$ be the scale of \cref{thm:coefficient-cost} for
$U_n$, and put $a_n=\Lambda_n/n$, $b_n=a_n+(n+1)^{-4}$ and $\varepsilon_n=\min\bigl(1/2,b_n^{1/4}\bigr)$,
so that $0<\varepsilon_n<1$. Then $a_n=x_n\lb(2+1/x_n)$, and $0\le x\lb(2+1/x)\le(2x^2+\eta(x))/\ln2$
for every $x\ge0$, by $\ln(1+2x)\le2x$, the value at $x=0$ being $0$; since $\eta$ is continuous with
$\eta(0)=0$, $a_n\to0$, hence $b_n\to0$ and $\varepsilon_n\to0$. As $b_n\ge(n+1)^{-4}$ we have
$1/\varepsilon_n\le2(n+1)$, so $\lb(1/\varepsilon_n)\le1+\lb(n+1)$; and
$a_n/\varepsilon_n^2\le4a_n+\sqrt{b_n}$, since either $\varepsilon_n=1/2$, or $\varepsilon_n^2=\sqrt{b_n}$ and
$a_n\le b_n$. Take $\pi_n$ from \cref{thm:coefficient-cost} for $U_n$, and $M_n$, $c_n$ and $V_n$ for the
tolerance $\varepsilon_n$. The coefficients have equal modulus, the normalised distance is at most
$\varepsilon_n\to0$, and with $K_q=\Cq\,q\lb q$ the cost bound divided by $n$ gives
\[
\frac{\lb\bigl(1+M_n+\sum_a\abs{c_{n,a}}\bigr)}n\le K_q\Bigl(\frac1n+4a_n+\sqrt{b_n}+\frac{1+\lb(n+1)}n\Bigr)\to0.
\]

Converse direction. Let $\delta_n$ be the normalised distance of $U_n$ from
$\perm{\pi_n}\sum_ac_{n,a}\tens{V_{n,a}}$. Since $\lb M_n\le\lb\bigl(1+M_n+\sum_a\abs{c_{n,a}}\bigr)$ and
$2^{-n}\sum_I2\min(\card I,n-\card I)\le n$, part (a)
divided by $n\ge1$ gives $0\le x_n\le1/n+\lb(M_n)/n+\delta_n^2\lb q\to0$.
\end{proof}

\section{The unitary separation and its witness}\label{sec:cost}

\subsection{A unitary with small operator entanglement entropy across every cut}\label{sec:cost-entropy}

This subsection and the next prove \cref{thm:cost}. For $r,K,n\in\N$ with $Kr^2+K=n$, the bijection
$\qe$, the parts $\ctrl x$, $\tgt x$ and the matrices $\DU$, $\DW$, $\DY$ are those of
\cref{def:determinant-unitary} in \cref{sec:costentropy-unitary}. We write
$\mathcal X_r=\nset2^{\nset r\times\nset r}$ for the set of functions $X\colon\nset r\times\nset r\to\nset2$;
sums $\sum_c$ run over all $c\in\mathcal X_r^{\nset K}$, and sums $\sum_X$ over all $X\in\mathcal X_r$.
For a finite set $\kappa$ and $A,B\in\C^{\kappa\times\kappa}$ we write
\[
\ip AB_{\mathrm F}=\sum_{y\in\kappa}\sum_{x\in\kappa}\conj{A(y,x)}\,B(y,x).
\]

\Cref{lem:construction} shows that $\DU$ is unitary. \Cref{lem:sign-det,lem:construction-moments}
compute the second moment of the normalised determinant of a random sign matrix and bound its higher
even moments through order eight, by comparison with Gaussian moments through a five-point quadrature
rule; \cref{lem:norms} turns them into the Frobenius distance between $\DU$ and $\DY$ and the pairing
of $\DW$ with $\DU$. \Cref{lem:construction-rank} bounds the operator Schmidt ranks of $\DY$ and $\DW$
across every cut $\dsum AA$, and \cref{prop:cut-entropy} combines this with \cref{lem:choi} into part
(a)(i) of \cref{thm:cost}; \cref{sec:cost-overlap} uses $\DW$ as a witness for part (a)(ii).

\subsubsection{The unitary}\label{sec:costentropy-unitary}

\begin{definition}\label{def:jordan-wigner}
The \emph{Pauli matrices} are $\PX=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ and
$\PZ=\begin{pmatrix}1&0\\0&-1\end{pmatrix}$ in $\C^{\nset2\times\nset2}$. For $K\in\N$ and
$l,t\in\nset K$ let $\jwf lt=\PZ$ if $t<l$, $\jwf lt=\PX$ if $t=l$ and $\jwf lt=1$ if $t>l$. The
\emph{Jordan--Wigner operator} $\jw l\in\C^{\nset2^K\times\nset2^K}$ is the product operator
$\jw l=\jwf l0\otimes\jwf l1\otimes\dots\otimes\jwf l{K-1}$.
\end{definition}

\begin{definition}\label{def:block-operator}
Let $r,K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $j\in\N$ and $X\colon\nset j\times\nset r\to\nset2$, the \emph{sign matrix}
  $\sgm X\in\R^{\nset j\times\nset r}$ has entries $\sgm X_{ik}=\rv{X(i,k)}$, where the \emph{sign} of
  $b\in\nset2$ is $\rv b$, with $\rv0=1$ and $\rv1=-1$.
\item For $X\colon\nset r\times\nset r\to\nset2$, the \emph{determinant amplitude} is
  $\amp X=\det\sgm X/\sqrt{r!}$.
\item For a family $c=(c_l)_{l\in\nset K}$ of functions $c_l\colon\nset r\times\nset r\to\nset2$,
  \[
  \msq c=\frac1K\sum_{l\in\nset K}\amp{c_l}^2,\qquad
  \blkop c=\sum_{l\in\nset K}\frac{\amp{c_l}}{\sqrt K}\,\jw l\in\C^{\nset2^K\times\nset2^K},
  \]
  and $\blkU c=1$ if $\msq c=0$, $\blkU c=\msq c^{-1/2}\blkop c$ otherwise.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:determinant-unitary}
Let $r,K,n\in\N$ with $Kr^2+K=n$.
\begin{enumerate}[label=(\alph*)]
\item Let $\qe\colon(\nset K\times\nset r\times\nset r)\sqcup\nset K\to\nset n$ be a bijection, fixed
  once and for all for every such $r,K,n$. The qubits $\qe(l,i,j)$ are the \emph{control qubits}
  and the qubits $\qe(t)$, $t\in\nset K$, the \emph{target qubits}. For $x\in\nset2^n$ the control
  part $\ctrl x=(c_l)_{l\in\nset K}$, $c_l(i,j)=x(\qe(l,i,j))$, and the target part
  $\tgt x\in\nset2^K$, $(\tgt x)_t=x(\qe(t))$, determine $x$, and $x\mapsto(\tgt x,\ctrl x)$ is a
  bijection from $\nset2^n$ onto $\nset2^K\times(\nset2^{\nset r\times\nset r})^K$.
\item The matrices $\DU,\DW,\DY\in\C^{\nset2^n\times\nset2^n}$ are, for $y,x\in\nset2^n$,
  \begin{align*}
  \DU(y,x)&=\ind{\ctrl y=\ctrl x}\;\blkU{\ctrl y}(\tgt y,\tgt x),\\
  \DW(y,x)&=\ind{\ctrl y=\ctrl x}\;\blkop{\ctrl y}(\tgt y,\tgt x),\\
  \DY(y,x)&=\ind{\ctrl y=\ctrl x}\;\frac{3-\msq{\ctrl y}}{2}\,\blkop{\ctrl y}(\tgt y,\tgt x).
  \end{align*}
  They are the block-diagonal matrices with the blocks $\blkU c$, $\blkop c$ and
  $((3-\msq c)/2)\blkop c$, indexed by $c\in(\nset2^{\nset r\times\nset r})^K$, transported to
  $\nset2^n$ by the bijection of (a).
\end{enumerate}
In \cref{thm:cost}, $K=r^{10}$ and $n=r^{10}(r^2+1)$.
\end{definition}

\begin{lemma}\label{lem:construction}
Let $K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\PX\PX=1$, $\PZ\PZ=1$, $\PX\PZ=-\PZ\PX$, and $\PX$ and $\PZ$ are Hermitian.
\item Let $q\in\N$ and $V_t\in\C^{\nset q\times\nset q}$ for $t\in\nset K$. If every $V_t$ is
  Hermitian, then $\tens V$ is Hermitian. If $q=2$, $V'_t\in\C^{\nset2\times\nset2}$ for
  $t\in\nset K$, and $t_0\in\nset K$ satisfies $V_{t_0}=-V'_{t_0}$ and $V_t=V'_t$ for all $t\ne t_0$,
  then $\tens V=-\tens{V'}$.
\item For $l,m\in\nset K$: $\jw l$ is Hermitian, $\jw l\jw l=1$, $\jw l\jw m=-\jw m\jw l$ if $l<m$,
  and $\jw l\jw m+\jw m\jw l=2\ind{l=m}\cdot1$.
\item Let $\mu$ be a finite set and $C_l\in\C^{\mu\times\mu}$ for $l\in\nset K$ with
  $C_lC_m+C_mC_l=2\ind{l=m}\cdot1$ for all $l,m\in\nset K$. Then for every $a\in\C^{\nset K}$,
  \[
  \Bigl(\sum_{l\in\nset K}a_lC_l\Bigr)\Bigl(\sum_{l\in\nset K}a_lC_l\Bigr)
  =\Bigl(\sum_{l\in\nset K}a_l^2\Bigr)\cdot1.
  \]
\item Let $r\in\N$ and $c\in\mathcal X_r^{\nset K}$. Then $\msq c\ge0$, $\blkop c$ is Hermitian,
  $\blkop c\blkop c=\msq c\cdot1$ and $\adj{\blkU c}\blkU c=1$.
\item If $r,n\in\N$ and $Kr^2+K=n$, then $\DU\in\Ug{\nset2^n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is checked on the entries, and (b) holds because the entries of $\tens V$ are products of one entry
of each $V_t$ (\cref{sec:defs}). For (c), $\jw l$ is Hermitian by (a) and (b), and products of the $\jw l$
are the product operators of the factorwise products (\cref{sec:defs}). The factors square to $1$ by (a),
which gives $\jw l\jw l=1$. For $l<m$ the factors of $\jw l$ and $\jw m$ at $t<l$ are both $\PZ$, at $t>l$
the factor of $\jw l$ is $1$, and at $t=l$ they are $\PX$ and $\PZ$, which anticommute; so the factorwise
products of $\jw l\jw m$ and of $\jw m\jw l$ agree except for the sign at $t=l$, and the second claim of (b)
gives $\jw l\jw m=-\jw m\jw l$. The last identity of (c) follows by the cases $l<m$, $l=m$, $l>m$. For
(d), expand $T=\sum_la_lC_l$ and symmetrise: $2\,TT=\sum_{l,m}a_la_m(C_lC_m+C_mC_l)=2\sum_la_l^2\cdot1$.
For (e), $\msq c\ge0$ as a mean of squares, $\blkop c$ is a real combination of the Hermitian $\jw l$, and (d)
with $a_l=\amp{c_l}/\sqrt K$, whose hypothesis holds by (c), gives $\blkop c\blkop c=\msq c\cdot1$; hence
$\adj{\blkU c}\blkU c=\msq c^{-1}\blkop c\blkop c=1$ if $\msq c\ne0$, and $\blkU c=1$ otherwise. For (f),
$\DU$ is block-diagonal with the blocks $\blkU c$, transported by the bijection of
\cref{def:determinant-unitary}(a), so $\adj\DU\DU=1$ by (e), and for a square matrix this implies
$\DU\adj\DU=1$.
\end{proof}

\subsubsection{Gaussian comparison and moments of sign determinants}\label{sec:costentropy-moments}

Expectations $\Ex wF$ are those of \cref{lem:sampling}.

\begin{definition}\label{def:costentropy-gram}
Let $r,j\in\N$. For $X\colon\nset j\times\nset r\to\nset2$ the \emph{Gram determinant} is
$G(X)=\det\bigl(\sgm X\sgm X^{\mathsf T}\bigr)$. The \emph{Rademacher weight} is $\rw b=1/2$ for $b\in\nset2$,
and for $x\in\nset2^{\nset r}$ the \emph{row weight} is $\varrho(x)=\prod_{a\in\nset r}\rw{x_a}$. For
$X\colon\nset j\times\nset r\to\nset2$ and $x\in\nset2^{\nset r}$, $X{\frown}x\colon\nset{j+1}\times\nset r\to\nset2$
has the rows of $X$ followed by the row $x$.
\end{definition}

In the next lemma, expectations $\mathbb E_\varrho$ are over $X\in T^{\nset j}$ with
$T=\nset2^{\nset r}$, a tuple of $j$ rows being identified with a function
$\nset j\times\nset r\to\nset2$. For $x\in\nset2^{\nset r}$, $\varepsilon(x)\in\R^{\nset r}$ is the vector with
entries $\rv{x_i}$; for a matrix $Y$ with real entries, $Y^{\mathsf T}$ is its transpose, and for real
vectors $s,t$ on the same finite set, $s^{\mathsf T}t=\sum_is_it_i$. For a finite set $\kappa$ and
$Y\in\R^{\nset j\times\kappa}$ put $Q_Y=1-Y^{\mathsf T}(YY^{\mathsf T})^{-1}Y\in\R^{\kappa\times\kappa}$, the inverse
of a singular matrix being $0$.

\begin{lemma}\label{lem:sign-det}
Let $r,j\in\N$, $X\colon\nset j\times\nset r\to\nset2$ and $x\in\nset2^{\nset r}$.
\begin{enumerate}[label=(\alph*)]
\item $G(X)\ge0$, and $G(X{\frown}x)=G(X)\cdot\varepsilon(x)^{\mathsf T}Q_{\sgm X}\varepsilon(x)$.
\item $\sum_{x}\varrho(x)\,G(X{\frown}x)=G(X)\,(r-j)$, and for $1\le k\le4$,
  $\sum_x\varrho(x)\,G(X{\frown}x)^k\le G(X)^k\prod_{t\in\nset k}(r-j+2t)$; the sums are over
  $x\in\nset2^{\nset r}$ and $r-j$ is a real number.
\item If $j\le r$, then $\Ex\varrho{G(X)}=\prod_{i\in\nset j}(r-i)$, and for $1\le k\le4$,
  $\Ex\varrho{G(X)^k}\le\prod_{i\in\nset j}\prod_{t\in\nset k}(r-i+2t)$.
\item For $m\in\N$: $\bigl(\prod_{i\in\nset r}(i+1+m)\bigr)\,m!=(r+m)!$,
  $(r+m)!\le r!\,(r+1)^m\,m!$ and $\prod_{i\in\nset r}(i+1+m)\le r!\,(r+1)^m$; and for every
  $f\colon\R\to\R$, $\prod_{i\in\nset r}f(r-i)=\prod_{i\in\nset r}f(i+1)$.
\item $\sum_{X\in\mathcal X_r}\det\sgm X^2=2^{r^2}\,r!$, and for $1\le k\le4$,
  $\sum_{X\in\mathcal X_r}\det\sgm X^{2k}\le2^{r^2}\,(r!)^k\,(r+1)^{k(k-1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Three facts are used.

The Gram recursion. Let $\kappa$ be a finite set, $Y\in\R^{\nset j\times\kappa}$, $x\in\R^\kappa$, $X'$ the
matrix $Y$ with the row $x$ appended, and $P=Q_Y$. Then $P^{\mathsf T}=P$. If $\det(YY^{\mathsf T})\ne0$, then
$P^2=P$, $\tr P=\card\kappa-j$ because $\tr(Y^{\mathsf T}(YY^{\mathsf T})^{-1}Y)=\tr((YY^{\mathsf T})^{-1}YY^{\mathsf T})=j$, and
$\det(X'X'^{\mathsf T})=\det(YY^{\mathsf T})\,x^{\mathsf T}Px$, since $X'X'^{\mathsf T}$ has the blocks $YY^{\mathsf T}$, $Yx$,
$x^{\mathsf T}Y^{\mathsf T}$, $x^{\mathsf T}x$ and the Schur complement of $YY^{\mathsf T}$ is
$x^{\mathsf T}x-x^{\mathsf T}Y^{\mathsf T}(YY^{\mathsf T})^{-1}Yx=x^{\mathsf T}Px$. If $\det(YY^{\mathsf T})=0$, the rows of $Y$
are linearly dependent, hence so are those of $X'$, and $\det(X'X'^{\mathsf T})=0$.

Moments of linear forms. Let $\gm js=(j\tm1)!!\,s^{j/2}$ for even $j$ and $\gm js=0$ for odd $j$, with
$j/2$ the quotient in $\N$ and $0!!=1!!=1$. For $j\le8$ and $a,s\in\R$,
$\sum_{i=0}^j\binom ji a^i\gm i1\gm{j-i}s=\gm j{a^2+s}$: for odd $j$ every term has $i$ or $j-i$ odd, and for
$j=2k$ the identity $\binom{2k}{2p}(2p\tm1)!!\,(2k-2p\tm1)!!=(2k\tm1)!!\binom kp$, which follows from
$(2t)!=2^t\,t!\,(2t\tm1)!!$, and the binomial theorem give it. Let $T$ be a finite set and $w,g\colon T\to\R$.
If $\sum_\xi w(\xi)g(\xi)^i=\gm i1$ for all $i\le N$, where $N\le8$, then for every $m\in\N$, $c\in\R^{\nset m}$
and $j\le N$,
\[
\Ex w{\Bigl(\sum_{a\in\nset m}c_ag(\gamma_a)\Bigr)^j}=\gm j{\textstyle\sum_ac_a^2}:
\]
by induction on $m$, splitting off the first entry of $\gamma$, expanding the $j$th power binomially in
$c_0g(\xi)$ and applying the identity. If instead $w\ge0$, $\sum_\xi w(\xi)=1$, and for every $i\le8$ the moment
$\sum_\xi w(\xi)g(\xi)^i$ lies in $[0,\gm i1]$ and vanishes for odd $i$, the same induction gives the
inequality $\le$ for every $j\le8$ and the value $0$ for odd $j$, since the terms with an odd index vanish and
the others are products of nonnegative factors bounded by those of the identity. The Rademacher weight
$w_\pm$ on $\nset2$ with $g=\varepsilon$ has the moments $1$ for even $i$ and $0$ for odd $i$; it satisfies the
second hypothesis, since $(i\tm1)!!\ge1$, and the first with $N=2$. Hence, with $\mathbb E_\pm$ the expectation
for $w_\pm$, $\Ex\pm{(\sum_ac_a\rv{\gamma_a})^{2k}}\le(2k\tm1)!!(\sum_ac_a^2)^k$ for $k\le4$ and
$\Ex\pm{(\sum_ac_a\rv{\gamma_a})^2}=\sum_ac_a^2$.

Quadratic forms. Let $P\in\R^{\nset r\times\nset r}$ with $P^{\mathsf T}=P$ and $PP=P$, and $k\le4$; $x$ runs over
$\nset2^{\nset r}$ and $\varepsilon=\varepsilon(x)$. We show $\Ex\pm{\varepsilon^{\mathsf T}P\varepsilon}=\tr P$
and $\Ex\pm{(\varepsilon^{\mathsf T}P\varepsilon)^k}\le\prod_{t\in\nset k}(\tr P+2t)$. By the spectral theorem
$P=U\diag(\mu)U^{\mathsf T}$ with $U^{\mathsf T}U=UU^{\mathsf T}=1$; then $\mu_a\in\{0,1\}$, $\sum_a\mu_a=\tr P$ and
$\varepsilon^{\mathsf T}P\varepsilon=\sum_a\mu_a((U^{\mathsf T}\varepsilon)_a)^2$, so the first claim is the second
moment above with $\sum_iU_{ia}^2=1$. For the second we use the five-point Gauss--Hermite rule, the nodes
$\nu=(0,\pm\sqrt{5-\sqrt{10}},\pm\sqrt{5+\sqrt{10}})$ with the weights
$\omega=(\frac8{15},\frac{7+2\sqrt{10}}{60},\frac{7+2\sqrt{10}}{60},\frac{7-2\sqrt{10}}{60},\frac{7-2\sqrt{10}}{60})$;
they are nonnegative since $\sqrt{10}<7/2$, and $\sum_i\omega_i\nu_i^k=\gm k1$ for $k\le8$: odd moments cancel
in the pairs $\pm\nu_i$, and for $1\le j\le4$ the moment
$\bigl((7+2s)(5-s)^j+(7-2s)(5+s)^j\bigr)/30$ with $s=\sqrt{10}$ is $1$, $3$, $15$, $105$. For
$\gamma\in\nset5^{\nset r}$ put $h(\gamma)=U(\mu_a\nu_{\gamma_a})_{a\in\nset r}$. Then
$\varepsilon^{\mathsf T}h(\gamma)=\sum_a\mu_a(U^{\mathsf T}\varepsilon)_a\nu_{\gamma_a}$ is a linear form in the nodes with
$\sum_a\mu_a^2(U^{\mathsf T}\varepsilon)_a^2=\varepsilon^{\mathsf T}P\varepsilon$, so the identity for linear forms with
the rule gives $(2k\tm1)!!(\varepsilon^{\mathsf T}P\varepsilon)^k=\Ex\omega{(\varepsilon^{\mathsf T}h(\gamma))^{2k}}$ for
every $x$. For every $\gamma$, the Rademacher bound gives
$\Ex\pm{(\varepsilon^{\mathsf T}h(\gamma))^{2k}}\le(2k\tm1)!!(h(\gamma)^{\mathsf T}h(\gamma))^k
=(2k\tm1)!!(\sum_a\mu_a\nu_{\gamma_a}^2)^k$. Exchanging the two finite expectations and using $\omega\ge0$,
\[
(2k\tm1)!!\,\Ex\pm{(\varepsilon^{\mathsf T}P\varepsilon)^k}\le(2k\tm1)!!\,\Ex\omega{\Bigl(\sum_a\mu_a\nu_{\gamma_a}^2\Bigr)^k},
\]
and the right-hand expectation is $\prod_{t\in\nset k}(\sum_a\mu_a+2t)$: by induction on the number of $a$ with
$\mu_a=1$, splitting one off, with the even moments $1,3,15,105$ of the rule and the identity
$\sum_{i=0}^k\binom ki(2i\tm1)!!\,P_{k-i}(s)=P_k(s+1)$ for $P_l(s)=\prod_{t\in\nset l}(s+2t)$, checked by
expansion for each $k\le4$ (for $k=4$ both sides are $s^4+16s^3+86s^2+176s+105$). Dividing by
$(2k\tm1)!!>0$ gives the claim.

(a) $\sgm X\sgm X^{\mathsf T}$ is positive semidefinite, so $G(X)\ge0$. The first $j$ rows of
$\sgm{X{\frown}x}$ form $\sgm X$ and its last row is $\varepsilon(x)$, so the Gram recursion gives the
identity, both sides vanishing when $G(X)=0$.

(b) If $G(X)=0$ every term vanishes by (a). Otherwise $Q=Q_{\sgm X}$ is symmetric with $QQ=Q$ and
$\tr Q=r-j$ by the Gram recursion. Since $\varrho(x)=\prod_a\rw{x_a}$, a sum $\sum_x\varrho(x)F(x)$ is the
expectation $\Ex\pm{F(x)}$, and by (a)
$\sum_x\varrho(x)G(X{\frown}x)^k=G(X)^k\,\Ex\pm{(\varepsilon(x)^{\mathsf T}Q\varepsilon(x))^k}$; the bounds for
quadratic forms and $G(X)^k\ge0$ give the claims.

(c) Induction on $j$. For $j=0$ the Gram matrix is the empty matrix, $G=1$, and both sides are $1$. For
$j+1\le r$ split off the last row: $\Ex\varrho{G(X')^k}=\Ex\varrho{\sum_x\varrho(x)G(X{\frown}x)^k}$, where $X'$
runs over $j+1$ rows and $X$ over $j$ rows. By (b) and monotonicity this is at most
$\prod_{t\in\nset k}(r-j+2t)\cdot\Ex\varrho{G(X)^k}$, the factor being nonnegative because $j+1\le r$, and the
induction hypothesis completes the step; for $k=1$ the same computation is an equality.

(d) The first identity holds by induction on $r$, since $(r+1+m)\,(r+m)!=(r+1+m)!$. The inequality holds
by induction on $m$: $(r+m+1)!=(r+m+1)(r+m)!$ and $r+m+1\le(r+1)(m+1)$. The third claim follows from the
first two after cancelling $m!>0$, and the last identity is the substitution $i\mapsto r-1-i$.

(e) For $j=r$ the weight of $X$ is $\prod_i\varrho(X_i)=(1/2)^{r^2}$, so
$\Ex\varrho F=(1/2)^{r^2}\sum_XF(X)$, and $G(X)=\det\sgm X\det\sgm X^{\mathsf T}=\det\sgm X^2$. By (c) and (d),
$\Ex\varrho G=\prod_{i\in\nset r}(r-i)=\prod_{i\in\nset r}(i+1)=r!$; multiplying by $2^{r^2}$ gives the
identity. For $1\le k\le4$, (c) and (d) give
\[
\Ex\varrho{G^k}\le\prod_{t\in\nset k}\prod_{i\in\nset r}(i+1+2t)
\le\prod_{t\in\nset k}r!\,(r+1)^{2t}=(r!)^k(r+1)^{k(k-1)},
\]
since $\sum_{t\in\nset k}2t=k(k-1)$, and again we multiply by $2^{r^2}$.
\end{proof}

\begin{definition}\label{def:construction-moments}
Let $r\in\N$. For $X\colon\nset r\times\nset r\to\nset2$ put $\bw rX=(1/2)^{r^2}$ and
$\dev X=\amp X^2-1$, and write
\[
\Mtwo=\sum_X\bw rX\,\dev X^2,\qquad \Mfour=\sum_X\bw rX\,\dev X^4,
\]
the sums over all $X\colon\nset r\times\nset r\to\nset2$. For $s\in\R$ the \emph{approximation
defect} is $\dfc s=\bigl(1-\sqrt s\,(3-s)/2\bigr)^2$.
\end{definition}

\begin{lemma}\label{lem:construction-moments}
\begin{enumerate}[label=(\alph*)]
\item Let $T$ be a finite set and $w,f\colon T\to\R$ with $\sum_{\xi}w(\xi)=1$ and
  $\sum_\xi w(\xi)f(\xi)=0$; put $\mu_i=\sum_\xi w(\xi)f(\xi)^i$, and for $m\in\N$ and
  $\gamma\in T^{\nset m}$ put $S(\gamma)=\sum_{a\in\nset m}f(\gamma_a)$. Then for every $m\in\N$,
  \[
  \Ex wS=0,\quad\Ex w{S^2}=m\mu_2,\quad\Ex w{S^3}=m\mu_3,\quad\Ex w{S^4}=m\mu_4+3m(m-1)\mu_2^2,
  \]
  with $m-1$ computed in $\R$.
\item Let $r\in\N$. Then $\sum_X\bw rX\amp X^2=1$, $\sum_X\bw rX\amp X^{2k}\le(r+1)^{k(k-1)}$ for $1\le k\le4$,
  $\sum_X\bw rX\dev X=0$, $\Mtwo\le(r+1)^2$ and $\Mfour\le(r+1)^{12}+1$.
\item For $s\ge0$: $s(3-s)/2\le\sqrt s$ and $\dfc s\le(s-1)^4$. For $a\ge0$: $(a-1)^4\le a^4+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Splitting off the first entry of $\gamma\in T^{\nset{m+1}}$ and expanding binomially gives, for all $w,f$
and $j\in\N$, $\Ex w{(\sum_{a\in\nset{m+1}}f(\gamma_a))^j}=\sum_{i=0}^j\binom ji\mu_i\,
\Ex w{(\sum_{a\in\nset m}f(\gamma_a))^{j-i}}$. Under the hypotheses, $\mu_0=1$ and $\mu_1=0$, and the four
formulas follow by induction on $m$ from this identity; in the fourth,
$\mathbb E S_{m+1}^4=\mathbb E S_m^4+6\mu_2\,\mathbb E S_m^2+\mu_4$ and $3m(m-1)+6m=3(m+1)m$.

(b) Since $\card{\mathcal X_r}=2^{r\cdot r}$ and $\bw rX=(1/2)^{r^2}$, we have $\sum_X\bw rX=1$ and
$\sum_X\bw rXF(X)=(1/2)^{r^2}\sum_XF(X)$ for every $F\colon\mathcal X_r\to\R$. Since
$\amp X^{2k}=\det\sgm X^{2k}/(r!)^k$, \cref{lem:sign-det}(e) gives the moments of $\amp X^2$, hence
$\sum_X\bw rX\dev X=0$, and with $k=2$, $\Mtwo=\sum_X\bw rX\amp X^4-1\le(r+1)^2$. By (c) with
$a=\amp X^2$, $\dev X^4\le\amp X^8+1$, and $k=4$ gives the bound on $\Mfour$.

(c) Let $v=\sqrt s$, so $s=v^2$ and $v\ge0$. Then
$v-v^2(3-v^2)/2=v(v-1)^2(v+2)/2\ge0$, which is the first claim. Next,
$1-v(3-v^2)/2=(v-1)^2(v+2)/2$, which lies between $0$ and $(v-1)^2(v+1)^2$ because
$v+2\le2(v+1)^2$; squaring, $\dfc s\le((v-1)^2(v+1)^2)^2=(v^2-1)^4=(s-1)^4$. Finally
$a^4+1-(a-1)^4=4a^3-6a^2+4a=2a\bigl(2(a-\tfrac34)^2+\tfrac78\bigr)\ge0$.
\end{proof}

\subsubsection{Norms and Schmidt ranks of the construction}\label{sec:costentropy-norms}

\begin{lemma}\label{lem:norms}
Let $r,K,n\in\N$ with $Kr^2+K=n$.
\begin{enumerate}[label=(\alph*)]
\item For every $c\in\mathcal X_r^{\nset K}$: if $\msq c=0$, then $\blkop c=0$; if $\msq c\ne0$, then
  $\blkop c=\sqrt{\msq c}\,\blkU c$; and, with the sums over $i,j\in\nset2^K$,
  \begin{gather*}
  \sum_{i,j}\Bigl\lvert\blkU c_{ij}-\tfrac{3-\msq c}2\blkop c_{ij}\Bigr\rvert^2=2^K\dfc{\msq c},\\
  \sum_{i,j}\conj{\blkop c_{ij}}\,\blkU c_{ij}=\sqrt{\msq c}\,2^K,\qquad
  \sum_{i,j}\abs{\blkop c_{ij}}^2=\msq c\,2^K.
  \end{gather*}
\item $\fnrm{\DU-\DY}^2=2^K\sum_c\dfc{\msq c}$, $\ip\DW\DU_{\mathrm F}=2^K\sum_c\sqrt{\msq c}$ and
  $\fnrm\DW^2=2^K\sum_c\msq c$.
\item If $K>0$, then for every $c$, $\msq c-1=\bigl(\sum_{l\in\nset K}\dev{c_l}\bigr)/K$, and
  \begin{gather*}
  \sum_c\msq c=(2^{r^2})^K,\qquad
  (2^{r^2})^K\Bigl(1-\frac{\Mtwo}{2K}\Bigr)\le\sum_c\sqrt{\msq c},\\
  \sum_c\dfc{\msq c}\le(2^{r^2})^K\Bigl(\frac{\Mfour}{K^3}+\frac{3\Mtwo^2}{K^2}\Bigr).
  \end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $m=\msq c$, $B=\blkop c$, $U=\blkU c$, and use \cref{lem:construction}(e) and
$\sum_{i,j}\conj{A_{ij}}B'_{ij}=\tr(\adj AB')$. If $m=0$, then $\tr(\adj BB)=\tr(BB)=0$, so $B=0$ and
$U=1$, and the three sums are $2^K=2^K\dfc0$, $0$ and $0$. If $m\ne0$, then $B=\sqrt m\,U$,
$U-\frac{3-m}2B=\bigl(1-\sqrt m(3-m)/2\bigr)U$, $\adj BU=\sqrt m\cdot1$ and $\adj BB=m\cdot1$, and
$\sum_{i,j}\abs{U_{ij}}^2=\tr(\adj UU)=2^K$ gives the three sums.

(b) Each of $\DU,\DW,\DY$ is block-diagonal with the blocks of (a), transported by a bijection, and
the entries outside the blocks vanish; so each sum over $y,x$ is the sum over $c$ of the
corresponding blockwise sum of (a).

(c) The identity for $\msq c-1$ is
$\sum_l\amp{c_l}^2/K-1=\sum_l(\amp{c_l}^2-1)/K$. Apply
\cref{lem:construction-moments}(a) with $T=\mathcal X_r$, $w=\beta_r$, $f=\Delta$ and $m=K$; its
hypotheses hold by \cref{lem:construction-moments}(b), and $\mu_2=\Mtwo$, $\mu_4=\Mfour$. The weight of $c$
is $\prod_{l\in\nset K}\bw r{c_l}=((1/2)^{r^2})^K$, so $\Ex{\beta_r}{F(c)}=((1/2)^{r^2})^K\sum_cF(c)$; with
$((1/2)^{r^2})^K(2^{r^2})^K=1$, writing $D_c=\sum_l\dev{c_l}$ and $N=(2^{r^2})^K$:
\[
\sum_cD_c=0,\qquad\sum_cD_c^2=N\,K\,\Mtwo,\qquad\sum_cD_c^4=N\bigl(K\Mfour+3K(K-1)\Mtwo^2\bigr).
\]
Since $\msq c=1+D_c/K$ and the number of $c$ is $N$, $\sum_c\msq c=N$. By
\cref{lem:construction-moments}(c), $\sqrt{\msq c}\ge\msq c(3-\msq c)/2=1+D_c/(2K)-D_c^2/(2K^2)$, and
summing gives $\sum_c\sqrt{\msq c}\ge N-NK\Mtwo/(2K^2)=N(1-\Mtwo/(2K))$. By
\cref{lem:construction-moments}(c), $\dfc{\msq c}\le(\msq c-1)^4=D_c^4/K^4$, so
\[
\sum_c\dfc{\msq c}\le N\Bigl(\frac{\Mfour}{K^3}+\frac{3\Mtwo^2}{K^2}-\frac{3\Mtwo^2}{K^3}\Bigr)
\le N\Bigl(\frac{\Mfour}{K^3}+\frac{3\Mtwo^2}{K^2}\Bigr).\qedhere
\]
\end{proof}

The Schmidt ranks are computed for functions of the pair configurations $\pc yx$ of
\cref{lem:rank-closure}, with $q=2$. For $w\colon\nset n\to\nset2\times\nset2$ we write
$w_i=(w_i^{(1)},w_i^{(2)})$; thus $\pc yx_i^{(1)}=y_i$ and $\pc yx_i^{(2)}=x_i$.

\begin{lemma}\label{lem:construction-rank}
Let $r\in\N$ and $C=\binom{2r}r$.
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha,\beta$ be sets, $S\subseteq\alpha$ finite, $p\colon\nset r\times\nset r\to\alpha$ and
  $v\colon\beta\to\nset2$, and let $\varphi\colon\beta^\alpha\to\C$ be the function
  $\varphi(w)=\det\sgm{(i,j)\mapsto v(w(p(i,j)))}$. Then $\SR S\varphi C$.
\item Let $K,n\in\N$ with $Kr^2+K=n$. For $w\colon\nset n\to\nset2\times\nset2$ let $\mathrm c(w)\in\mathcal X_r^{\nset K}$
  be the family with $\mathrm c(w)_l(i',j')=w^{(2)}_{\qe(l,i',j')}$, let $\chi(w)=1$ if
  $w^{(1)}_i=w^{(2)}_i$ for every control qubit $i$ and $\chi(w)=0$ otherwise, and put
  \[
  f_{\DW}(w)=\chi(w)\sum_{l\in\nset K}\frac{\amp{\mathrm c(w)_l}}{\sqrt K}\prod_{t\in\nset K}\jwf lt\bigl(w_{\qe(t)}\bigr),\qquad
  f_{\DY}(w)=\frac{3-\msq{\mathrm c(w)}}2\,f_{\DW}(w).
  \]
  Then $\DW(y,x)=f_{\DW}(\pc yx)$ and $\DY(y,x)=f_{\DY}(\pc yx)$ for all $y,x\in\nset2^n$, and for every
  $A\subseteq\nset n$, $\SR A{f_{\DW}}{KC}$ and $\SR A{f_{\DY}}{(1+K(CC))(KC)}$.
\end{enumerate}
\end{lemma}

In tensor notation, $\DW$ is the sum over $l$ of the diagonal matrix of the amplitudes
$\amp{c_l}/\sqrt K$ on the control qubits, which by (a) has Schmidt rank at most $C$ across every cut, times
the product operator $\jw l$ on the target qubits; so (b) bounds the operator Schmidt ranks of $\DW$ and
$\DY$ across every cut $A\mid A^c$ by $KC$ and $(1+KC^2)KC$.

\begin{proof}
(a) This is the splicing argument of the proof of \cref{lem:antisym-rank}, applied to the sign
determinant. By the Leibniz formula, $\det\sgm X=\sum_{\sigma\in\Sym(\nset r)}\sgn\sigma\prod_i\rv{X(i,\sigma(i))}$.
Let $A=\{s\in\nset r\times\nset r:p(s)\in S\}$, and for $w\in\beta^\alpha$ and $\sigma$ put
$t(w,i,\sigma)=\rv{v(w(p(i,\sigma(i))))}$, $a_w(\sigma)=\prod_{i\in\mathrm{row}_A(\sigma)}t(w,i,\sigma)$ and
$b_w(\sigma)=\prod_{i\notin\mathrm{row}_A(\sigma)}t(w,i,\sigma)$, with the row sets, classes and splices of
\cref{def:antisym-rowset,def:antisym-splice} for this $A$. The splice of $\sigma$ with a permutation of the same
class agrees with $\sigma$ on $\mathrm{row}_A(\sigma)$, and the splice in the other order agrees with $\sigma$ off
it (\cref{lem:class}(a)), so $a_w$ and $b_w$ pass to the splices. Hence, by \cref{lem:class}(e), the determinant is
$\sum_{c\in\mathcal P_r}F_c(w)G_c(w)$ with $F_c(w)=\sum_{\tau\in\mathcal L_A(c)}\sgn\tau\,a_w(\tau)$ and
$G_c(w)=\sgn\theta_c\sum_{\tau\in\mathcal R_A(c)}\sgn\tau\,b_w(\tau)$. For $i\in\mathrm{row}_A(\tau)$ the point
$p(i,\tau(i))$ lies in $S$, and otherwise outside $S$; so $F_c$ depends only on $S$ and $G_c$ only on
$\alpha\setminus S$, and \cref{lem:rank-closure}(g) bounds the Schmidt rank by $\card{\mathcal P_r}=C$
(\cref{lem:class}(f)).

(b) Reindexing the products over the qubits by $\qe$ gives $\chi(\pc yx)=\ind{\ctrl y=\ctrl x}$ and
$\prod_t\jwf lt((\pc yx)_{\qe(t)})=\jw l(\tgt y,\tgt x)$ (\cref{def:jordan-wigner}); since
$\mathrm c(\pc yx)=\ctrl x$, the two identities follow from
\cref{def:block-operator,def:determinant-unitary}, both sides vanishing when $\ctrl y\ne\ctrl x$. For the ranks
we use the closure rules of \cref{lem:rank-closure}: constant multiples keep a bound, products multiply bounds,
sums add them, and products of functions of single coordinates have bound $1$. The function
$\amp{\mathrm c(w)_l}$ is $1/\sqrt{r!}$ times the determinant of (a) with $\alpha=\nset n$,
$\beta=\nset2\times\nset2$, $p(i',j')=\qe(l,i',j')$ and $v$ the second projection, so its bound is $C$; hence
$\msq{\mathrm c(w)}=K^{-1}\sum_l\amp{\mathrm c(w)_l}^2$ has bound $K(CC)$ and $(3-\msq{\mathrm c(w)})/2$ has bound
$1+K(CC)$. Each term $\amp{\mathrm c(w)_l}K^{-1/2}\prod_t\jwf lt(w_{\qe(t)})$ has bound $C$, and $\chi$ has bound
$1$, so $f_{\DW}$ has bound $KC$ and $f_{\DY}$ has bound $(1+K(CC))(KC)$.
\end{proof}

\subsubsection{Operator entanglement across the cuts \texorpdfstring{$A\mid A^c$}{A|Ac}}\label{sec:costentropy-entropy}

The bound of the next proposition concerns the cuts $\dsum AA$, which contain the inputs and the
outputs of the same set $A$ of qubits; the entropy of the reduced state of $\choi\DU$ on $\dsum AA$
is the operator entanglement entropy of $\DU$ across $A\mid A^c$. Other cuts $\dsum IJ$ do not
occur in \cref{thm:cost}.

\begin{proposition}\label{prop:cut-entropy}
Let $r\ge2$, $K=r^{10}$ and $n=r^{10}(r^2+1)$, so that $Kr^2+K=n$, and let $\DU,\DY$ be the
matrices of \cref{def:determinant-unitary} for these $r,K,n$. Let $C=\binom{2r}r$.
\begin{enumerate}[label=(\alph*)]
\item For every real $x\ge2$,
  \[
  2(x^2+1)\Bigl(\frac{(x+1)^{12}+1}{x^{20}}+\frac{3((x+1)^2)^2}{x^{10}}\Bigr)\le10.
  \]
\item $\lb\bigl((1+r^{10}(CC))(r^{10}C)\bigr)\le6r+20\lb r+1$.
\item $\bigl(\fnrm{\DU-\DY}/\sqrt{2^n}\bigr)^2\cdot2n\le10$.
\item For every $A\subseteq\nset n$, $\ent{\rs{\dsum AA}{\choi\DU}}\le6r+20\lb r+12$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $x\ge2$, $x+1\le\frac32x$ and $x^2+1\le\frac54x^2$ give $(x+1)^{12}+1\le130\,x^{12}$ and
$((x+1)^2)^2\le\frac{81}{16}x^4$, so the left-hand side is at most
$\frac52\bigl(130x^{-6}+\frac{243}{16}x^{-4}\bigr)\le\frac{3815}{512}<10$.

(b) $1\le C\le4^r$ by the bound $\binom{2r}r\le4^r$ for central binomial coefficients. Since $r^{10}CC\ge1$,
$1+r^{10}CC\le2r^{10}CC$, so $(1+r^{10}CC)(r^{10}C)\le2r^{20}C^3\le2r^{20}4^{3r}$, and
$\lb(2r^{20}2^{6r})=1+20\lb r+6r$.

(c) By \cref{lem:norms}(b),(c) with $K=r^{10}>0$,
$\fnrm{\DU-\DY}^2\le2^K(2^{r^2})^K(\Mfour/K^3+3\Mtwo^2/K^2)$, and $2^n=2^K(2^{r^2})^K$ because
$K+r^2K=n$. Hence the left-hand side of (c) is at most
\[
\Bigl(\frac{\Mfour}{r^{30}}+\frac{3\Mtwo^2}{r^{20}}\Bigr)\cdot2r^{10}(r^2+1)
=2(r^2+1)\Bigl(\frac{\Mfour}{r^{20}}+\frac{3\Mtwo^2}{r^{10}}\Bigr).
\]
By \cref{lem:construction-moments}(b), $\Mfour\le(r+1)^{12}+1$ and $\Mtwo\le(r+1)^2$, and $\Mtwo\ge0$ as a sum of squares with
positive weights. Then (a) with $x=r$ gives the bound $10$.

(d) $\DU$ is unitary (\cref{lem:construction}(f)), so $\ip{\choi\DU}{\choi\DU}=1$ (\cref{lem:choi}(a)). By
\cref{lem:construction-rank}(b), $\DY(y,x)=f_{\DY}(\pc yx)$ and $f_{\DY}$ has operator Schmidt rank
at most $R=(1+KCC)(KC)$ across $A$. By \cref{lem:choi}(c) with $q=2$, $U=\DU$ and $Y=\DY$,
\[
\ent{\rs{\dsum AA}{\choi\DU}}\le1+\lb R+\Bigl(\frac{\fnrm{\DU-\DY}}{\sqrt{2^n}}\Bigr)^2\,2n\lb2.
\]
Since $\lb2=1$, (b) and (c) bound the right-hand side by $1+(6r+20\lb r+1)+10$.
\end{proof}

The proofs of (c) and (d) hold for every number of blocks. For all $r,K,n\in\N$ with $K\ge1$ and
$Kr^2+K=n$, with $\DU$ the matrix of \cref{def:determinant-unitary} for $r,K,n$ and $C=\binom{2r}r$, every
$A\subseteq\nset n$ has
\[
\ent{\rs{\dsum AA}{\choi\DU}}\le1+\lb\bigl((1+KC^2)KC\bigr)
+2(r^2+1)\Bigl(\frac{(r+1)^{12}+1}{K^2}+\frac{3(r+1)^4}{K}\Bigr):
\]
by \cref{lem:norms}(b),(c), $\fnrm{\DU-\DY}^2/2^n\le\Mfour/K^3+3\Mtwo^2/K^2$, and $2n=2K(r^2+1)$; the bounds
on $\Mfour$ and $\Mtwo$ of \cref{lem:construction-moments}(b) and the rank bound of
\cref{lem:construction-rank}(b) enter \cref{lem:choi}(c) as in (d).
If moreover $K^3\le(r+1)^{12}+1$, then $\ent{\rs{\dsum AA}{\choi\DU}}\le2\card A\le2n$, and $2n$ is at most
the last term $2(r^2+1)\bigl(((r+1)^{12}+1)/K^2+3(r+1)^4/K\bigr)$ and hence at most the right-hand side,
so the bound is trivially true for these $K$.

\subsection{Overlaps with permuted products and the coefficient bound}\label{sec:cost-overlap}

This subsection proves part (a)(ii) of \cref{thm:cost}, and at its end parts (b) and (c), with the notation of \cref{sec:cost-entropy}:
$r,K,n\in\N$ with $Kr^2+K=n$ and the pairing $\ip AB_{\mathrm F}$. The matrix $\DW$ serves as a witness:
$\ip\DW\DU_{\mathrm F}\ge2^n(1-\Mtwo/(2K))$ for $K>0$ by \cref{lem:norms}(b),(c), whereas its pairing with every permuted product $\perm\pi\tens V$
is small (\cref{lem:overlap-all}). A permutation that moves $b$ qubits reduces to $2^b$ product
operators, each paired with $\DW$ through one determinant per block of control qubits
(\cref{lem:overlap-product,lem:overlap-few}), and a permutation that moves many qubits gives a
matricisation of the Choi vector of $\perm\pi\tens V$ with a flat nonzero singular-value spectrum
(\cref{lem:overlap-many}).

\begin{definition}\label{def:costoverlap-moved}
Let $n\in\N$ and $\pi\in\Sym(\nset n)$. The \emph{moved set} of $\pi$ is
$\mathrm{mv}(\pi)=\{i\in\nset n:\pi(i)\ne i\}$. A set $S\subseteq\nset n$ is \emph{separated} for $\pi$
if $\pi(i)\notin S$ for every $i\in S$, and then
$\mathrm{fr}(\pi,S)=\{i\in\nset n:i\notin S,\ \pi(i)\notin S\}$ is its \emph{free set}.
\end{definition}

\subsubsection{Product operators}\label{sec:costoverlap-product}

For $Y\in\C^{\nset2\times\nset2}$ put
\[
s(Y)=\conj{Y(0,0)}+\conj{Y(1,1)},\qquad d(Y)=\conj{Y(0,0)}-\conj{Y(1,1)}.
\]

\begin{lemma}\label{lem:overlap-product}
Let $r,K,n\in\N$ with $Kr^2+K=n$, and let $Y_p\in\C^{\nset2\times\nset2}$ for $p\in\nset n$ satisfy
$\abs{Y_p(a,b)}\le1$ for all $p,a,b$. For $l\in\nset K$ let $M_l\in\C^{\nset r\times\nset r}$ be the
matrix with
\[
M_l(i,k)=\prod_{j\in\nset r}\begin{cases}d(Y_{\qe(l,i,j)})&\text{if }j=k,\\ s(Y_{\qe(l,i,j)})&\text{if }j\ne k.\end{cases}
\]
\begin{enumerate}[label=(\alph*)]
\item For every $Y\in\C^{\nset2\times\nset2}$ with $\abs{Y(a,b)}\le1$ for all $a,b$, and all
  $l,t\in\nset K$: $\abs{\ip Y{\jwf lt}_{\mathrm F}}\le2$, $\abs{s(Y)}\le2$ and
  $\abs{d(Y)}^2+\abs{s(Y)}^2\le4$.
\item $\abs{\det M_l}\le2^{r^2}$ for every $l\in\nset K$.
\item If $K>0$, then $\abs{\ip{\tens Y}\DW_{\mathrm F}}\le2^n\sqrt K/\sqrt{r!}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each of $\PZ$, $\PX$, $1$ has two entries of modulus $1$ and two entries $0$; the other two bounds
are the triangle inequality and the parallelogram law
$\abs{d(Y)}^2+\abs{s(Y)}^2=2\abs{Y(0,0)}^2+2\abs{Y(1,1)}^2$.

(b) With $x_j(1)=\abs{d(Y_{\qe(l,i,j)})}^2$ and $x_j(0)=\abs{s(Y_{\qe(l,i,j)})}^2$ we have
$\abs{M_l(i,k)}^2=\prod_jx_j(\ind{k=j})$, so by \cref{lem:antisym-overlap}(a) and (a) every row
satisfies $\sum_k\abs{M_l(i,k)}^2\le\prod_j(x_j(0)+x_j(1))\le4^r$. Hadamard's inequality
(\cref{sec:matrix}) gives $\abs{\det M_l}^2\le(4^r)^r$.

(c) By \cref{def:block-operator,def:determinant-unitary},
$\DW(y,x)=\ind{\ctrl y=\ctrl x}\sum_{l\in\nset K}K^{-1/2}\amp{(\ctrl x)_l}\,\jw l(\tgt y,\tgt x)$, and by the Leibniz
formula $\amp{c_l}=\sum_{\sigma\in\Sym(\nset r)}\frac{\sgn\sigma}{\sqrt{r!}}\prod_{i\in\nset r}\rv{c_l(i,\sigma(i))}$.
Inserting both into $\ip{\tens Y}\DW_{\mathrm F}=\sum_{y,x}\prod_p\conj{Y_p(y_p,x_p)}\,\DW(y,x)$, the summand of
each $l$ and $\sigma$ is a product over the qubits $p$ of a function of $(y_p,x_p)$, so the sum over $(y,x)$
factorises:
\[
\ip{\tens Y}\DW_{\mathrm F}=\sum_{l\in\nset K}\sum_{\sigma\in\Sym(\nset r)}\frac{\sgn\sigma}{\sqrt K\sqrt{r!}}
\Bigl(\prod_{t\in\nset K}\ip{Y_{\qe(t)}}{\jwf lt}_{\mathrm F}\Bigr)
\Bigl(\prod_{l'\ne l}\prod_{i,j\in\nset r}s(Y_{\qe(l',i,j)})\Bigr)\prod_{i\in\nset r}M_l(i,\sigma(i)).
\]
Indeed, a target qubit $p=\qe(t)$ contributes $\sum_{a,b}\conj{Y_p(a,b)}\jwf lt(a,b)$; a control qubit
$p=\qe(l',i,j)$ carries the factor $\ind{y_p=x_p}$, so it contributes $\sum_b\conj{Y_p(b,b)}\rv b=d(Y_p)$ if
$l'=l$ and $j=\sigma(i)$, and $\sum_b\conj{Y_p(b,b)}=s(Y_p)$ otherwise; grouping the control qubits of block
$l$ by rows gives the entries of $M_l$. By the Leibniz formula the sum over $\sigma$ is $\det M_l$. By (a) and
(b), the term of $l$ has modulus at most $2^K(2^{r^2})^{K-1}2^{r^2}/(\sqrt K\sqrt{r!})=2^n/(\sqrt K\sqrt{r!})$,
and there are $K$ terms.
\end{proof}

\subsubsection{Permuted products}\label{sec:costoverlap-relabelled}

\begin{lemma}\label{lem:overlap-few}
Let $n\in\N$, $\pi\in\Sym(\nset n)$ and $V_p\in\C^{\nset2\times\nset2}$ for $p\in\nset n$.
\begin{enumerate}[label=(\alph*)]
\item $(\perm\pi\tens V)(y,x)=\prod_{i\in\nset n}V_i(y_{\pi(i)},x_i)$ for all $y,x\in\nset2^n$.
\item For $z\in\nset2^n$ and $p\in\nset n$ let $\Phi^z_p\in\C^{\nset2\times\nset2}$ be the matrix with
  $\Phi^z_p(a,b)=\ind{a=z_{\pi^{-1}(p)}}\,V_p(z_p,b)$ if $p\in\mathrm{mv}(\pi)$, and $\Phi^z_p=V_p$ if
  $p\notin\mathrm{mv}(\pi)$. Let $Z_\pi$ be the set of $z\in\nset2^n$ with $z_p=0$ for all
  $p\notin\mathrm{mv}(\pi)$. Then $\card{Z_\pi}=2^{\card{\mathrm{mv}(\pi)}}$ and
  $\perm\pi\tens V=\sum_{z\in Z_\pi}\tens{\Phi^z}$.
\item Let $r,K\in\N$ with $Kr^2+K=n$ and $K>0$, and let $V_p\in\Ug{\nset2}$ for every $p$. Then
  \[
  \abs{\ip{\perm\pi\tens V}\DW_{\mathrm F}}\le2^{\card{\mathrm{mv}(\pi)}}\cdot\frac{2^n\sqrt K}{\sqrt{r!}}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $(\perm\pi\tens V)(y,x)=\sum_z\ind{z=y\circ\pi}(\tens V)(z,x)=(\tens V)(y\circ\pi,x)$.

(b) The count is clear. Fix $y,x$ and let $z^0\in Z_\pi$ have $z^0_i=y_{\pi(i)}$ for
$i\in\mathrm{mv}(\pi)$. For $p\in\mathrm{mv}(\pi)$, also $\pi^{-1}(p)\in\mathrm{mv}(\pi)$, and
$z^0_{\pi^{-1}(p)}=y_p$. Thus $\Phi^{z^0}_p(y_p,x_p)=V_p(y_{\pi(p)},x_p)$. For $p\notin\mathrm{mv}(\pi)$, the same
last equality holds because $\Phi^{z^0}_p=V_p$ and $\pi(p)=p$. So
$(\tens{\Phi^{z^0}})(y,x)=(\perm\pi\tens V)(y,x)$ by (a). If $z\in Z_\pi$ differs from $z^0$ at $i$,
then $i\in\mathrm{mv}(\pi)$ and $z_i\ne y_{\pi(i)}$, so the factor
$\Phi^z_{\pi(i)}(y_{\pi(i)},x_{\pi(i)})$ contains $\ind{y_{\pi(i)}=z_i}=0$. Hence only $z^0$ contributes.

(c) By (b) and conjugate linearity the pairing is a sum of $2^{\card{\mathrm{mv}(\pi)}}$ pairings
$\ip{\tens{\Phi^z}}\DW_{\mathrm F}$. The entries of $\Phi^z_p$ are $0$ or entries of the unitary $V_p$,
hence of modulus at most $1$, and \cref{lem:overlap-product}(c)
bounds each term.
\end{proof}

\begin{lemma}\label{lem:overlap-many}
Let $n\in\N$ and $\pi\in\Sym(\nset n)$.
\begin{enumerate}[label=(\alph*)]
\item There is a set $S\subseteq\mathrm{mv}(\pi)$ that is separated for $\pi$ and satisfies
  $\card{\mathrm{mv}(\pi)}\le3\card S$. For every set $S$ that is separated for $\pi$,
  $\card{\mathrm{fr}(\pi,S)}+2\card S\le n$.
\item Let $V_i\in\Ug{\nset2}$ for $i\in\nset n$, let $S$ be separated for $\pi$, and let
  $M=\mtz{\dsum SS}{\choi{\perm\pi\tens V}}$ be the matricisation of the Choi vector (with $q=2$) along
  the inputs and outputs in $S$. Then
  \[
  M\adj M=\frac{2^{\card{\mathrm{fr}(\pi,S)}}}{2^n}\cdot1.
  \]
\item Let $\lambda,\kappa$ be finite sets, $A,B\in\C^{\lambda\times\kappa}$, $t\in\R$ with
  $B\adj B=t\cdot1$, and $R\in\N$ with $\rank A\le R$. Then
  \[
  \Bigl\lvert\sum_{u\in\lambda}\sum_{v\in\kappa}\conj{B_{uv}}A_{uv}\Bigr\rvert\le\sqrt R\,\sqrt t\,\fnrm A.
  \]
\item For vectors $\psi,\varphi$ on the $2n$ sites $\nset n\sqcup\nset n$ of dimension $2$ and every
  $A\subseteq\nset n\sqcup\nset n$,
  $\ip\psi\varphi=\sum_u\sum_v\conj{\mtz A\psi_{uv}}\,\mtz A\varphi_{uv}$.
\item Let $r,K\in\N$ with $Kr^2+K=n$, $C=\binom{2r}r$, let $V_i\in\Ug{\nset2}$ for $i\in\nset n$, and
  let $S$ be separated for $\pi$. Then
  \[
  \abs{\ip{\perm\pi\tens V}\DW_{\mathrm F}}\le2^n\Bigl(\sqrt{KC}\,\sqrt{\frac{2^{\card{\mathrm{fr}(\pi,S)}}}{2^n}}\,
  \frac{\fnrm\DW}{\sqrt{2^n}}\Bigr).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Among the subsets of $\mathrm{mv}(\pi)$ that are separated for $\pi$ (the empty set is one) choose
$S$ of largest cardinality. Then $\mathrm{mv}(\pi)\subseteq S\cup\pi^{-1}(S)\cup\pi(S)$, which gives
$\card{\mathrm{mv}(\pi)}\le3\card S$: a moved $j$ outside the three sets could be added to $S$, since
$\pi(j)\ne j$, $\pi(j)\notin S$ and $\pi(i)\ne j$ for $i\in S$. For the second claim, a separated $S$
is disjoint from $\pi^{-1}(S)$, and $\mathrm{fr}(\pi,S)$ lies in the complement of
$S\cup\pi^{-1}(S)$, which has $n-2\card S$ elements.

(b) By the definition of the Choi vector (\cref{sec:defs}) and \cref{lem:overlap-few}(a),
$\choi{\perm\pi\tens V}(w)=g(w)/\sqrt{2^n}$ with $g(w)=\prod_{i\in\nset n}V_i\bigl(w(\mathrm{inr}(\pi(i))),w(\mathrm{inl}(i))\bigr)$.
For configurations $u,u'$ on $\dsum SS$ and $v$ on its complement, $(M\adj M)(u,u')=2^{-n}\sum_vg(\glue uv)\conj{g(\glue{u'}v)}$.
Write the sum over $v$ as a sum over all configurations $w$ on $\nset n\sqcup\nset n$ that agree with
$u$ on $\dsum SS$, and reindex $w$ by $\zeta\colon\nset n\to\nset2\times\nset2$,
$\zeta_i=(w(\mathrm{inl}(i)),w(\mathrm{inr}(\pi(i))))$, which is a bijection. The constraint and the
summand factor over $i$: the summand is $\prod_iT_i(\zeta_i)$, where for $(a_1,a_2)\in\nset2\times\nset2$
the factor $T_i(a_1,a_2)$ is $0$ unless $a_1=u(\mathrm{inl}(i))$ when $i\in S$ and
$a_2=u(\mathrm{inr}(\pi(i)))$ when $\pi(i)\in S$, and otherwise equals
$V_i(a_2,a_1)\,\conj{V_i(a'_2,a'_1)}$, with $a'_1=u'(\mathrm{inl}(i))$ if $i\in S$ and $a'_1=a_1$
otherwise, $a'_2=u'(\mathrm{inr}(\pi(i)))$ if $\pi(i)\in S$ and $a'_2=a_2$ otherwise. Hence
\[
\sum_vg(\glue uv)\conj{g(\glue{u'}v)}=\prod_{i\in\nset n}\sum_{a\in\nset2\times\nset2}T_i(a).
\]
Since $S$ is separated, every $i$ falls in exactly one of three cases. If $i\in S$ (so
$\pi(i)\notin S$), the sum is
$\sum_dV_i(d,u(\mathrm{inl}(i)))\conj{V_i(d,u'(\mathrm{inl}(i)))}=\ind{u'(\mathrm{inl}(i))=u(\mathrm{inl}(i))}$
because the columns of $V_i$ are orthonormal. If $i\notin S$ and $\pi(i)\in S$, the sum is
$\sum_cV_i(u(\mathrm{inr}(\pi(i))),c)\conj{V_i(u'(\mathrm{inr}(\pi(i))),c)}=\ind{u(\mathrm{inr}(\pi(i)))=u'(\mathrm{inr}(\pi(i)))}$
because the rows of $V_i$ are orthonormal. If $i\in\mathrm{fr}(\pi,S)$, the sum is
$\sum_{c,d}\abs{V_i(d,c)}^2=2$. So the product is $2^{\card{\mathrm{fr}(\pi,S)}}$ if $u=u'$, and $0$
otherwise, because $u\ne u'$ differ at some $\mathrm{inl}(i)$ with $i\in S$ or some
$\mathrm{inr}(\pi(i))$ with $\pi(i)\in S$.

(c) If $\lambda$ is empty, the assertion is immediate. Otherwise $B\adj B=t\cdot1$ implies $t\ge0$. Write
$\adj U(A\adj A)U=\diag(\mu)$ with $U\in\Ug\lambda$ and $\mu\ge0$ (\cref{sec:matrix}), and put
$P=\adj AU$, $Q=\adj BU$. Then $\sum_{u,v}\conj{B_{uv}}A_{uv}=\tr(A\adj B)=\sum_k\ip{P_{\cdot k}}{Q_{\cdot k}}$,
where the columns satisfy $\nrm{P_{\cdot k}}^2=\mu_k$ and $\nrm{Q_{\cdot k}}^2=t$, so the
Cauchy--Schwarz inequality bounds the modulus by $\sqrt t\sum_k\sqrt{\mu_k}$.
At most $\rank A\le R$ of the $\mu_k$ are nonzero and $\sum_k\mu_k=\fnrm A^2$, so the Cauchy--Schwarz
inequality on the nonzero $\mu_k$ gives $\sum_k\sqrt{\mu_k}\le\sqrt R\,\fnrm A$.

(d) This is the reindexing $w=\glue uv$ of the matricisation (\cref{sec:defs}).

(e) Put $B=\mtz{\dsum SS}{\choi{\perm\pi\tens V}}$ and $G=\mtz{\dsum SS}{\choi\DW}$. By \cref{lem:choi}(a)
with $q=2$ and (d),
\[
\ip{\perm\pi\tens V}\DW_{\mathrm F}=2^n\sum_u\sum_v\conj{B_{uv}}\,G_{uv}.
\]
By (b), $B\adj B=t\cdot1$ with $t=2^{\card{\mathrm{fr}(\pi,S)}}/2^n$. By
\cref{lem:construction-rank}(b), $\DW(y,x)=f_{\DW}(\pc yx)$ and $\SR S{f_{\DW}}{KC}$, so $G$ has
rank at most $KC$ by \cref{lem:choi}(b) (with $q=2$ and $S$ in place of $A$). Now (c) with $G$ in
place of $A$ bounds the double sum by $\sqrt{KC}\sqrt t\,\fnrm G$, and
$\fnrm G=\nrm{\choi\DW}=\fnrm\DW/\sqrt{2^n}$ by (d) and \cref{lem:choi}(a).
\end{proof}

\subsubsection{The coefficient bound}\label{sec:costoverlap-bound}

\begin{lemma}\label{lem:overlap-all}
Let $r\ge2$, $K=r^{10}$ and $n=r^{10}(r^2+1)$, and let $\DW$ be the matrix of
\cref{def:determinant-unitary} for these $r,K,n$. Then $\fnrm\DW=\sqrt{2^n}$,
\[
\frac56\le1-\frac{\Mtwo}{2r^{10}},
\]
and for every $\pi\in\Sym(\nset n)$ and all $V_i\in\Ug{\nset2}$ ($i\in\nset n$),
\[
\abs{\ip{\perm\pi\tens V}\DW_{\mathrm F}}\le2^n\cdot r^5\,2^r\,(r!)^{-1/16}.
\]
\end{lemma}

\begin{proof}
By \cref{lem:norms}(b),(c), $\fnrm\DW^2=2^K(2^{r^2})^K=2^n$. By \cref{lem:construction-moments}(b),
$\Mtwo\le(r+1)^2\le4r^2$, and $12r^2\le r^{10}$ for $r\ge2$, which gives the second claim.

For the last claim put $F=r!\ge1$ and $b=\card{\mathrm{mv}(\pi)}$. If $2^b\le F^{1/4}$,
\cref{lem:overlap-few}(c) with $\sqrt K=r^5$ gives the bound $2^nr^5F^{-1/4}$. Otherwise take $S$ from
\cref{lem:overlap-many}(a), so that $2^{3\card S}\ge2^b>F^{1/4}$; then \cref{lem:overlap-many}(e) with
$\fnrm\DW=\sqrt{2^n}$, $C=\binom{2r}r\le4^r$ and $2^{\card{\mathrm{fr}(\pi,S)}}\le2^{n-2\card S}$ gives
the bound $2^nr^52^r2^{-\card S}\le2^nr^52^rF^{-1/12}$. Since $F\ge1$, both bounds are at most
$2^nr^52^rF^{-1/16}$.
\end{proof}

The two bounds in the proof of \cref{lem:overlap-all} can be combined without the case distinction.
With $C=\binom{2r}r$, $F=r!$ and $b=\card{\mathrm{mv}(\pi)}$, \cref{lem:overlap-few}(c) gives
$x=2^nr^52^bF^{-1/2}$ and \cref{lem:overlap-many}(a),(e) give $y=2^nr^5\sqrt C\,2^{-b/3}$ as bounds for
the same pairing, and $\min(x,y)\le x^{1/4}y^{3/4}$, in which the powers of $2^b$ cancel. Hence
\[
\abs{\ip{\perm\pi\tens V}\DW_{\mathrm F}}\le2^n\cdot r^5\,C^{3/8}\,F^{-1/8}
\]
for every $\pi\in\Sym(\nset n)$ and all $V_i\in\Ug{\nset2}$.

\begin{proof}[Proof of \cref{thm:cost}(a)]
Let $r\ge2$, $K=r^{10}$ and $n=r^{10}(r^2+1)$, so that $Kr^2+K=n$, and take the matrix $\DU$ of
\cref{def:determinant-unitary}. It is unitary by \cref{lem:construction}(f), and part (i) is
\cref{prop:cut-entropy}(d).

For part (ii) let $m\in\N$, $\pi_j\in\Sym(\nset n)$, $c_j\in\C$ and $V_{j,i}\in\Ug{\nset2}$ for
$j\in\nset m$ and $i\in\nset n$, let $\Phi=\sum_{j\in\nset m}c_j\perm{\pi_j}\tens{V_j}$, and assume
$\fnrm{\DU-\Phi}/\sqrt{2^n}\le1/3$. Put $F=r!$, $C=\binom{2r}r$ and $\delta=r^5C^{3/8}F^{-1/8}$.

By \cref{lem:norms}(b),(c) and \cref{lem:overlap-all}, $\ip\DW\DU_{\mathrm F}=2^K\sum_c\sqrt{\msq c}$ is
real and at least $2^n(1-\Mtwo/(2r^{10}))\ge\frac56\,2^n$. On the other hand
$\ip\DW\DU_{\mathrm F}=\ip\DW{\DU-\Phi}_{\mathrm F}+\sum_jc_j\ip\DW{\perm{\pi_j}\tens{V_j}}_{\mathrm F}$.
The Cauchy--Schwarz inequality $\abs{\ip AB_{\mathrm F}}\le\fnrm A\fnrm B$ and $\fnrm\DW=\sqrt{2^n}$ bound the first term by $2^n/3$, and
the bound $2^nr^5C^{3/8}F^{-1/8}$ after \cref{lem:overlap-all}, with
$\abs{\ip BA_{\mathrm F}}=\abs{\ip AB_{\mathrm F}}$, bounds each pairing in the sum by $2^n\delta$. Hence
$\frac56\le\frac13+\delta\lone c$, that is, $F^{1/8}/(2r^5C^{3/8})\le\lone c$. Finally $C\le4^r$ gives
$C^{3/8}\le2^r$, and $F\ge1$ gives $F^{1/16}\le F^{1/8}$, so
$L(r)=F^{1/16}/(2r^5\,2^r)\le F^{1/8}/(2r^5C^{3/8})$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cost}(b)]
Let $r$ and $n$ be as in (a), let $U\in\Ug{\nset2^n}$ satisfy (i) of (a), and put $e=\eU U$.
Then $e\ge0$ (\cref{sec:unitary-bounds}). Taking $J=I$ in the minimum for each $I$ and using
(i) of (a) gives $e\le6r+20\lb r+12$. Since $r\le2^r$ we have $\lb r\le r$, and $12\le6r$; hence
$e\le32r$.

Put $E_0=6r+20\lb r+12$, so that $0\le e\le E_0$. The function $t\mapsto t\lb(2+x/t)$, with the value $0$
at $t=0$, is nondecreasing on $[0,\infty)$ for every $x\ge0$: its derivative at $t>0$ is
$\bigl(\ln(2+y)-y/(2+y)\bigr)/\ln2$ with $y=x/t$, and $\ln(2+y)\ge(1+y)/(2+y)$ by $\ln(1+z)\ge z/(1+z)$.
Hence $\Lambda=e\lb(2+n/e)\le E_0\lb(2+n/E_0)$, with $\Lambda$ as in \cref{thm:coefficient-cost}. Now
\cref{thm:coefficient-cost} with $q=2$ and $\varepsilon=1/3$ gives $\pi\in\Sym(\nset n)$, $M\in\N$,
$c\colon\nset M\to\C$ with $\abs{c_a}=\abs{c_b}$ for all $a,b$, and $V_{a,i}\in\Ug{\nset2}$ with normalised
error at most $1/3$ and
\[
\lb\Bigl(1+M+\sum_a\abs{c_a}\Bigr)\le258000000\bigl(1+9\Lambda+\lb3\bigr)
\le258000000\bigl(9E_0\lb(2+n/E_0)+3\bigr),
\]
since $\lb3\le2$. It remains to show $9E_0\lb(2+n/E_0)+3\le1655\,r\lb r$; then the right side is at
most $258000000\cdot1655\,r\lb r\le\Cr\,r\lb r$. For $2\le r\le7$ this follows from
$2+n/E_0\le2^k$ with $k=7,14,18,22,25,28$ respectively and lower bounds for $\lb r$. For $r\ge8$ write
$l=\lb r$; then $r^5\le4^r$ gives $5l\le2r$, $E_0\ge6r$ and $n=r^{12}+r^{10}$ give
$2+n/E_0\le2+(r^{11}+r^9)/6\le r^{11}/4$, so $\lb(2+n/E_0)\le11l-2$, and
\[
9E_0(11l-2)+3\le594\,rl+1980\,l^2+828\,l\le594\,rl+792\,rl+104\,rl\le1655\,rl,
\]
using $l^2\le\frac25rl$ and $l\le rl/8$. The argument uses only (i) of (a) and the unitarity of $U$.
\end{proof}

\begin{proof}[Proof of \cref{thm:cost}(c)]
Suppose that some $K\in\R$ has the property that for every $n\in\N$ and every $U\in\Ug{\nset2^n}$ there are
$m$, $\pi_j$, $c_j$ and $V_{j,i}\in\Ug{\nset2}$ as in (a)(ii), with normalised distance at most $1/3$ from $U$ and
$\lb(1+\sum_j\abs{c_j})\le K(1+\eU U)$; in this proof $K$ denotes this real number, not a number of blocks.
Choose $k\in\N$ with $K\le k$, put $m_0=1664k+200$, $r=2^{m_0}\ge2$ and $n=r^{10}(r^2+1)$, and let $U$ be a
unitary as in (a) for this $r$. By the first paragraph of the proof of (b), $0\le\eU U\le32r$, so
$X=\sum_j\abs{c_j}$ satisfies $\lb(1+X)\le k(1+32r)\le k(1+52r)$, hence $X\le2^{k(1+52r)}$, and (a)(ii) gives
$L(r)\le X$, that is $(r!)^{1/16}\le2^{r+1}r^5\,2^{k(1+52r)}$. This contradicts
$\bigl(2^{r+1}r^5\,2^{k(1+52r)}\bigr)^{16}<r!$: with $j=m_0-1$ and $b=2^j$, so that $r=2b$ and $k\le j<b$,
the last $b$ factors of $r!$ give $r!\ge b^b=2^{jb}$, while the left side is $2^g$ with
$g=16\bigl(r+1+5m_0+k(1+52r)\bigr)=1664kb+32b+80j+16k+96$, and $g<1664kb+199b=jb$ because $80j+16k<96b$ and
$96<71b$. The form with one permutation and the cost $\lb(1+M+\sum_a\abs{c_a})$ is a special case, since
$\perm\pi\sum_ac_a\tens{V_a}=\sum_ac_a\perm\pi\tens{V_a}$ and $\lb(1+X)\le\lb(1+M+X)$.
\end{proof}

We prove the sentence on $r\ge2^{40}$ after \cref{thm:cost}. Since $\lb(r!)\ge r\lb r-r\lb3$, we have
\[
\lb L(r)\ge\frac{r\lb r}{16}-\Bigl(1+\frac{\lb3}{16}\Bigr)r-1-5\lb r .
\]
For $r\ge2^{40}$ the last three subtracted terms together are at most $(r\lb r)/32$, since $\lb3<2$,
$\lb r\ge40$ and $1+5\lb r\le r/8$; so $L(r)\ge2^{(r\lb r)/32}$. Now let $r\ge2^{40}$ and $n=r^{10}(r^2+1)$,
and let $U$ be the unitary of \cref{thm:cost}(a). For a combination as in (ii) of (a), with a permutation
in each term, $\lone c\ge L(r)\ge2^{(r\lb r)/32}>0$, and both lower bounds $\lb\lone c\ge(r\lb r)/32$ and
$\lb(1+m+\lone c)\ge(r\lb r)/32$ follow because $\lb$ is increasing and $1+m+\lone c\ge\lone c$.

For $e=\eU U$, $e\le32r$ is the first paragraph of the proof of (b). If $e\ge1$, then
$\lb(2+n/e)\le\lb(2+n)$; if $0<e<1$, then $2+n/e\le(2+n)/e$ and $-e\lb e\le2$ by
$\ln(1/e)\le1/e-1$ and $\ln2>1/2$. So $\Lambda=e\lb(2+n/e)\le e\lb(2+n)+2$, also at $e=0$, and
$\lb(2+n)\le14\lb r$ because $r^{14}-(2+n)=r^{10}(r^4-r^2-1)-2>0$. The approximation that
\cref{thm:coefficient-cost} gives at $q=2$ and $\varepsilon=1/3$ is a combination as in (ii) of (a), so
with $l=\lb r$
\[
\frac{rl}{32}\le\lb\Bigl(1+M+\sum_a\abs{c_a}\Bigr)\le258000000\,(1+9\Lambda+2)\le258000000\,(21+126\,el).
\]
As $rl\ge2^{40}\cdot40$, we have $258000000\cdot21\le rl/6400$, hence
$\frac{199}{6400}\,rl\le258000000\cdot126\,el$ and $r\le6400\cdot258000000\cdot126\,e/199\le2^{40}e$.

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item What is the infimum of the real numbers $c>0$ for which the statement of \cref{thm:basis}
  holds with the constant $500$ replaced by $c$?
\item What is the infimum of the real numbers $c>0$ such that for every $q\ge2$, every $n\in\N$ and
  every unitary $U\in\Ug{\nset q^n}$ there is a permutation $\sigma$ of $\nset n$ with
  $\ent{\rs{\dsum K{\sigma(K)}}{\choi U}}\le c\,\eU U$ for every $K\subseteq\nset n$, where
  $\eU U=2^{-n}\sum_{I\subseteq\nset n}\min_{J\subseteq\nset n}\ent{\rs{\dsum IJ}{\choi U}}$?
  \Cref{cor:relabelling-choi} shows that $c=312$ is admissible.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Every numbered definition, lemma, proposition, theorem and corollary has a row, which lists the
corresponding declarations and the files that contain them. A row may give a collection of declarations: where the printed statement combines several
facts, the row lists all of them together with the definitions and auxiliary declarations they use,
and a printed definition may correspond to a predicate or construction that appears inside the
statements of other declarations rather than to a named definition. The declarations are those
of batch \texttt{B0077} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, of batch
\texttt{B0150} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}}, of the Lake projects
\texttt{papers/P0019/lean} and \texttt{papers/P0019/lean-cost} of \cite{li2026math}, and, in the rows
that name a file of Mathlib, of Mathlib.

A path such as \texttt{B0077/Statements/Main.lean} denotes the file
\path{batches/B0077/B0077/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0077}, and the names in it are relative to the namespace \texttt{B0077}. A path such as
\texttt{P0019/Theorems.lean} denotes the file \path{papers/P0019/lean/P0019/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0019}. A path such as
\texttt{B0150/Statements/Main.lean} denotes the file \path{batches/B0150/B0150/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag
\texttt{B0150}, and the names in it are relative to the namespace \texttt{B0150}. A path such as
\texttt{P0019Cost/Theorems.lean} denotes the file \path{papers/P0019/lean-cost/P0019Cost/Theorems.lean}
of \cite{li2026math}, and the names in it are relative to the namespace \texttt{P0019Cost}; this
project depends on batch \texttt{B0150}, which contains unchanged the modules of \texttt{B0077} that it
uses. A path such as \path{Mathlib/Data/Finset/Sum.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0019/lean/lake-manifest.json} and in
\path{papers/P0019/lean-cost/lake-manifest.json}, and the names in it are full names.

\input{leanmap}

\end{document}